\documentclass[11pt,reqno]{amsart}
\IfFileExists{lmodern.sty}{\usepackage[T1]{fontenc}\usepackage{lmodern}}{}
\usepackage[english]{babel}
\usepackage[a4paper,hmargin=26mm,vmargin=25mm]{geometry}
\usepackage{amssymb,xcolor}
\IfFileExists{microtype.sty}{\usepackage{microtype}}{}
\definecolor{ink}{RGB}{22,65,106}
\usepackage[unicode,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={A sharp cubic estimate for Weyl curvature operators and the second-best Einstein metric},
  pdfauthor={Yiyan Xu},
  pdfsubject={Weyl curvature, Einstein metrics, and Ricci flow invariant curvature cones},
  pdfkeywords={Weyl curvature, Einstein metric, Ricci flow, invariant curvature cones, rigidity},
  bookmarksopen=true,bookmarksopenlevel=0,bookmarksdepth=2,
  colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{conj}{Conjecture}
\newtheorem{result}{Theorem}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[thm]{Remark}
\numberwithin{equation}{section}
\newcommand{\N}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\id}{\mathrm{Id}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\W}{\mathcal W}
\newcommand{\Alt}{\operatorname{Alt}}
\allowdisplaybreaks[2]
\title[A sharp cubic estimate and the second-best Einstein metric]%
{A sharp cubic estimate for Weyl curvature operators\\
and the second-best Einstein metric}
\author{Yiyan Xu}
\address{School of Mathematics, Nanjing University, 22 Hankou Road, Nanjing, China}
\email{xuyiyan@nju.edu.cn}
\thanks{The author was supported by the National Natural Science Foundation of China (Grant Nos. 11501285 and 12571218).}
\date{\today}

\begin{document}
\begin{abstract}
We study the conjectures of B\"ohm and Wilking on the second-best Einstein
metric and on Ricci flow invariant curvature cones. In dimensions twelve
and higher, the proofs of both conjectures reduce to a sharp estimate for
the cubic form on Weyl curvature operators.
Let $n\ge12$, $p=\lfloor n/2\rfloor$, and $q=\lceil n/2\rceil$.
For every algebraic Weyl curvature operator $W$ on $\mathbb R^n$, we prove
\[
 \big|\ip{W^2+W^\#}W\big|
 \le \sqrt{\frac{2(n-1)(p-1)(q-1)}{(n-2)pq}}\,\N W^3 .
\]
For $W\ne0$, equality holds precisely when, up to an orthogonal change of
basis, $W$ is a nonzero multiple of the Weyl curvature operator of the
Einstein product of round spheres $S^p\times S^q$.
The proof starts from the equation satisfied by a maximizer on the unit
sphere and uses orthogonal projections in the space of third-order tensors
to reduce the spectral estimates on symmetric matrices and two-forms to
estimates for two quadratic polynomials independent of the dimension.
Starting from this estimate, we prove the invariance of the B\"ohm--Wilking
family of curvature cones under the Ricci flow and, using pinching and
convergence to a round metric under the Ricci flow, establish the second-best
Einstein metric conjecture in dimensions twelve and higher.
\end{abstract}

\maketitle

\section{Introduction and main results}\label{sec:start}

Christoph B\"ohm and Burkhard Wilking proposed a program to identify
the second-best Einstein metric and to classify manifolds with small
Weyl curvature by Ricci flow. In 2007, Wilking presented their joint work
at Oberwolfach in his report \emph{New Ricci flow invariant curvature
conditions in large dimensions} \cite{Wilking2007}.
We begin with the second-best Einstein metric problem and explain how
two geometric conjectures in this program lead to a single algebraic
problem, that of finding the sharp upper bound for the Weyl cubic form
on the unit sphere and determining when equality holds.

\subsection{The second-best Einstein metric}

On a round sphere and on each of its quotients, the curvature operator is
everywhere a positive multiple of the identity. Even a single sphere can carry
infinitely many positive Einstein metrics. For example, B\"ohm \cite{Bohm1998}
constructed infinitely many pairwise nonisometric inhomogeneous positive
Einstein metrics on each of the spheres $S^5,\ldots,S^9$.
Among closed positive Einstein manifolds of a fixed dimension, which ones,
apart from the space forms, have curvature closest to that of the round sphere?
Following Poljsak \cite{Poljsak}, we measure the deviation from roundness
by the maximum angle between the curvature operator and the ray of
constant positive curvature, taken over all points of the manifold.

Let $n\ge4$ and let $(M^n,g)$ be a closed connected Einstein manifold with
$\mathrm{Ric}=\lambda g$, $\lambda>0$. Choose an orthonormal frame $(e_i)$
at $x$. The vectors $e_i\wedge e_j$ with $i<j$ form an orthonormal basis
of $\Lambda^2 T_xM$. Write $I$ for the identity on this space and $R_x$ and $W_x$
for the curvature operator and its Weyl component, respectively.
We measure angles using the Hilbert--Schmidt inner product $\ip AB=\tr(A^{\mathsf T}B)$.
By orthogonality and $\N I^2=n(n-1)/2$,
\begin{equation}\label{intro:angle}
 R_x=\frac{\lambda}{n-1}I+W_x,\qquad
 \tan\angle(R_x,I)=\sqrt{\frac{2(n-1)}n}\,\frac{\N{W_x}}{\lambda}.
\end{equation}
Thus it suffices to compare the maxima of $\N{W_x}/\lambda$ on these
manifolds. Let $\mathcal E_n$ be the class of such manifolds with
$W\not\equiv0$, and set
\begin{equation}\label{intro:minimax}
 \mathcal A(g)=\max_{x\in M}\angle(R_x,I),\qquad
 \alpha_n^*=\inf_{(M,g)\in\mathcal E_n}\mathcal A(g).
\end{equation}
We call $g$ a \emph{second-best Einstein metric} if $\mathcal A(g)=\alpha_n^*$.
Since $\mathcal A$ is unchanged by rescaling and passing to the universal cover,
it is natural to classify the universal covers of minimizers up to homothety.

For manifolds with reducible universal cover, we can compute the minimum
of $\mathcal A$ in \eqref{intro:minimax} directly.
For products of spheres, see Poljsak \cite{Poljsak}.
By the de Rham decomposition theorem, we may split the universal
cover into two factors of dimensions $k,l$, with $k+l=n$.
Both factors have Einstein constant $\lambda>0$, so $k,l\ge2$.
Let $Z_1,Z_2$ be the curvature operators of the factors with their scalar
parts removed. The curvature operator of the product vanishes on mixed
two-forms. By orthogonality,
\begin{equation}\label{intro:product}
 \begin{aligned}
 \frac{\N W^2}{\lambda^2}
 &=\frac{n-2}{2(n-1)}\,\frac{kl}{kl-(n-1)}
       +\frac{\N{Z_1}^2+\N{Z_2}^2}{\lambda^2}.
 \end{aligned}
\end{equation}
For fixed $n$, the first term on the right is strictly decreasing in $kl$.
Thus among manifolds with reducible universal cover, $\mathcal A$ attains
its minimum precisely when $|k-l|\le1$ and $Z_1=Z_2=0$ everywhere.
Both factors are then round spheres, and the resulting Einstein product is
\begin{equation}\label{intro:balanced}
 S^p\times S^q,\qquad p=\lfloor n/2\rfloor,\qquad q=\lceil n/2\rceil .
\end{equation}
We call this the \emph{balanced product} and denote its metric by $g_{\rm prod}$.
The factors have sectional curvatures $\lambda/(p-1)$ and $\lambda/(q-1)$,
respectively. Denote the value of $\lambda/\N W$ on the balanced product by
$\theta_n$. By \eqref{intro:product},
\begin{equation}\label{intro:theta}
 \theta_n^2=\frac{2(p-1)(q-1)(n-1)}{pq(n-2)},\qquad
 \tan\mathcal A(g_{\rm prod})=\sqrt{\frac{2(n-1)}n}\,\frac1{\theta_n}.
\end{equation}
To identify all minimizers in $\mathcal E_n$, it remains to decide whether
$\mathcal A(g)>\mathcal A(g_{\rm prod})$ for every $(M,g)\in\mathcal E_n$
with irreducible universal cover.
Poljsak \cite[Conjecture~B]{Poljsak} credits Wilking with bringing the
following conjecture to his attention.

\begin{conj}[B\"ohm--Wilking, second-best Einstein metric]\label{bw:ein-conj}
Let $n\ge7$. The balanced product \eqref{intro:balanced} attains the infimum
in \eqref{intro:minimax}, and the universal cover of every minimizer is
isometric to this product after rescaling.
\end{conj}

Comparing the balanced product with complex projective space explains why
Conjecture~\ref{bw:ein-conj} starts in dimension seven (see \cite{Poljsak}).
Let $n=2m$, $m\ge2$, and equip $\mathbb{CP}^m$ with the Fubini--Study
metric of holomorphic sectional curvature $4$. Bourguignon and Karcher
\cite{BK1978} computed the spectrum of its curvature operator. In our
normalization the eigenvalues are $0,2,2m+2$, with multiplicities
$m(m-1),m^2-1,1$, respectively.
Using $\cos^2\angle(R,I)=(\tr R)^2/(\N R^2\N I^2)$ and \eqref{intro:theta},
we obtain
\begin{equation}\label{intro:FS}
 \cos^2\mathcal A(\mathbb{CP}^m)=\frac{m+1}{2(2m-1)},\qquad
 \cos^2\mathcal A(S^m\times S^m)=\frac{m-1}{2m-1}.
\end{equation}
The difference between the two quantities in \eqref{intro:FS} is $(3-m)/(2(2m-1))$.
In dimension four the angle is smaller for $\mathbb{CP}^2$, whereas in
even dimensions at least eight it is smaller for the balanced product.
In dimension six the squared cosines for $\mathbb{CP}^3$ and $S^3\times S^3$
are both $2/5$, but the ranks of the curvature operators are $9$ and $6$.
These two simply connected models cannot be isometric even after rescaling.
Whatever the infimum in dimension six, the assertions on the minimum and
uniqueness in Conjecture~\ref{bw:ein-conj} therefore cannot both extend to
that dimension.

\subsection{Convergence to round metrics and invariant curvature cones}

The Ricci flow offers a way to prove the desired angle gap. To rule out
closed positive Einstein metrics with
$0<\mathcal A(g)<\mathcal A(g_{\rm prod})$, it suffices to prove convergence
to a metric of constant positive sectional curvature under the
volume-normalized Ricci flow in this range of angles. Indeed, a positive
Einstein metric evolves by homotheties under the unnormalized flow,
$g(t)=(1-2\lambda t)g$, and is stationary under the normalized flow.
If the limit has constant positive sectional curvature, the initial metric
must have that property as well.

B\"ohm and Wilking \cite[Theorem~1]{BW2008} used a pinching family to prove
convergence to a round metric on closed manifolds with $2$-positive curvature
operator. See also Wilking's survey \cite{WilkingSurvey} for the construction.
This suggests looking for a family of invariant convex cones shrinking to
the ray of constant positive curvature. The initial cone should have the
curvature operator of the balanced product on its boundary and contain in
its interior every algebraic Einstein curvature operator with positive scalar
curvature and strictly smaller angle. Then $\mathcal A(g)<\mathcal A(g_{\rm prod})$ places $R_x$
in the interior of the initial cone at every point. Once convergence is
established, stationarity rules out all closed positive Einstein metrics of
nonconstant sectional curvature in this range. Rigidity at the critical
angle requires a separate argument. In odd dimensions one must enlarge the
original initial cone, as explained in \eqref{intro:odd-angle} and \eqref{intro:Cd}.

In the Oberwolfach report \cite{Wilking2007}, Wilking described how he and
B\"ohm chose the initial cone. They sought a Ricci flow invariant curvature
condition independent of the trace-free Ricci component. Write
$R_I=\mathrm{scal}(R)I/(n(n-1))$ for the scalar component. The report
considers the conditions $\N W^2\le b\N{R_I}^2$ and $\mathrm{scal}\ge0$,
and observes that the balanced product in even dimensions realizes equality
when $b=n/(n-2)$. For this value of $b$, the conditions are equivalent to
\begin{equation}\label{intro:endpoint}
 \mathrm{scal}(R)\ge nL_n\N{W(R)},\qquad
 L_n=\frac{\sqrt{2(n-1)(n-2)}}{n}.
\end{equation}
Wilking announced that, in sufficiently large even dimensions, this is
the only positive coefficient for which the cone is invariant under
Hamilton's ODE $\dot R=R^2+R^\#$. He also announced the corresponding
classification of Einstein manifolds \cite[Theorem~1(a) and Corollary~2]{Wilking2007}.
Knopf \cite{Knopf}
also records their announcement of an invariant cone and an Einstein
classification in sufficiently high dimensions, including the odd-dimensional
balanced product. In the abstract of his 2009 talk
\href{https://www.math.ucsd.edu/seminar/ricci-flow-high-dimensions}{\emph{Ricci flow in high dimensions}}
at the University of California, San Diego, Wilking further noted that
in sufficiently large even dimensions the only positive coefficient $c$
for which $\mathrm{scal}\ge c\N W$ is preserved by the Ricci flow is $c=nL_n$.

For an Einstein curvature operator of positive scalar curvature,
\eqref{intro:angle} gives
\begin{equation}\label{intro:ratio}
 \frac{\N R^2}{\N{\mathrm{Ric}(R)}^2}
   =\frac{1+\tan^2\angle(R,I)}{2(n-1)}.
\end{equation}
This suggests bounding the same ratio on all curvature operators of
positive scalar curvature to interpolate between \eqref{intro:endpoint}
and the ray of constant positive curvature.
Let $\mathcal R_n$ be the space of algebraic curvature operators.
For the family proposed by B\"ohm and Wilking and recorded by Beitz
\cite[Remark~6.3.15]{Beitz}, we use the notation of \cite{Xu} and set
\begin{equation}\label{bw:family}
 \Omega(a)=\{R\in\mathcal R_n:\ \mathrm{scal}(R)>0,\quad
 (n-2+4a)\N R^2\le\N{\mathrm{Ric}(R)}^2\},\qquad 0\le a\le n/4 .
\end{equation}
As $a$ increases from $0$ to $n/4$, the closed cones $\overline{\Omega(a)}$
shrink from the cone in \eqref{intro:endpoint} to the ray of nonnegative
constant curvature. This follows from the orthogonal decomposition in
\eqref{bw:closed}. For Einstein curvature operators of positive scalar
curvature, we can use \eqref{intro:ratio} to rewrite \eqref{bw:family} as
\begin{equation}\label{intro:aperture}
 R\in\Omega(a)\quad\Longleftrightarrow\quad
 \tan^2\angle(R,I)\le\frac{n-4a}{n-2+4a}.
\end{equation}
In even dimensions, $\tan^2\mathcal A(g_{\rm prod})=n/(n-2)$ is precisely
the upper bound in \eqref{intro:aperture} at $a=0$. Thus every such Einstein
curvature operator of strictly smaller angle lies in the interior of $\Omega(0)$.
As $a$ increases, the upper bound on the angle in \eqref{intro:aperture} decreases
to zero. B\"ohm and Wilking conjectured invariance of the entire family
under Hamilton's ODE. The Ricci flow assertion then follows from
Hamilton's maximum principle \cite{Hamilton}.

\begin{conj}[B\"ohm--Wilking, Ricci flow invariant curvature cones]\label{bw:cone-conj}
Let $n\ge12$. For every $a\in[0,n/4]$, the cone $\Omega(a)$ is invariant
under Hamilton's ODE $\dot R=Q(R)=R^2+R^\#$, and the corresponding
pointwise curvature condition is preserved by the Ricci flow on closed manifolds.
\end{conj}

Around 2020, while reading Beitz's doctoral thesis \cite{Beitz}, the author
became aware of the above conjecture of Christoph B\"ohm and Burkhard Wilking
and began studying the invariance of this family of cones under the Ricci flow.
Beitz \cite[Lemma~6.3.16]{Beitz} had proved the existence of an $\varepsilon>0$
such that $\Omega(a)$ is invariant under Hamilton's ODE for every
$a\in[n/4-\varepsilon,n/4]$.

In earlier work \cite[Theorems~1.1 and~1.2]{Xu}, the author obtained
quantitative evidence for this conjecture. For $n\ge11$ one can take
$\varepsilon=1/n$, so the Ricci flow preserves the corresponding curvature
condition for every $a\in[n/4-1/n,n/4]$. Moreover, if the initial curvature
operator of a closed manifold lies everywhere in the interior of
$\Omega(n/4-1/n)$, the normalized Ricci flow converges to a metric of
constant positive sectional curvature. Thus, under the strict angle
inequality, to prove convergence to a round metric it suffices to show that
the curvature operator enters the interior of this cone in finite time.

To pass from invariance to convergence, we must understand where
Hamilton's vector field is tangent to the boundary. This happens at
round cylinders for certain parameter values (Corollary~\ref{bw:cylinder}).
As Ludewig \cite{Ludewig} observed, the cones therefore fail the strict
inward-pointing condition for a pinching family. In Section~\ref{sec:flow-proof} we use the
positive Einstein condition to exclude cylindrical tangencies and apply the
strong maximum principle at the critical angle.

Conjecture~\ref{bw:cone-conj} imposes a stronger dimension restriction than
Conjecture~\ref{bw:ein-conj}. The reason can already be seen at the initial
cone. In his report on joint work with B\"ohm, Wilking \cite{Wilking2007}
conjectured that the threshold dimension for \eqref{intro:endpoint} is $12$.
This lower limit comes from extending a four-dimensional Weyl operator by
zero (see \cite{Poljsak,Ludewig}).
Let $U_0$ be the Weyl curvature operator of $\mathbb{CP}^2$, normalized to have unit norm.
In the Hodge decomposition of two-forms its blocks are
$\operatorname{diag}(2,-1,-1)/\sqrt6$ and zero. Its extension by zero
is still a unit Weyl operator and satisfies $Q(U_0)=\sqrt{3/2}\,U_0$
\cite{Poljsak}.

Set $\lambda=\mathrm{scal}/n$ and consider the boundary point
$R=L_n I/(n-1)+U_0$ of the endpoint cone $\Omega(0)$. Here $\lambda=L_n$
and the trace-free Ricci component vanishes. Along Hamilton's ODE we have
$\dot\lambda=\lambda^2$ and $\dot W=Q(W)$ by \eqref{bw:ode}. Thus
\begin{equation}\label{intro:cutoff}
 \left.\frac{d}{dt}\right|_{t=0}\bigl(\lambda-L_n\N W\bigr)
 =L_n\bigl(L_n-\sqrt{3/2}\bigr),\qquad
 L_n^2-\frac32=\frac{n^2-12n+8}{2n^2}.
\end{equation}
The larger root $6+2\sqrt7$ of $n^2-12n+8$ in \eqref{intro:cutoff} lies
between $11$ and $12$. For $4\le n\le11$ Hamilton's vector field therefore
points strictly out of the cone at this point. The case $a=0$ alone rules
out invariance of the entire family. In dimension eleven this is consistent
with the invariance result of \cite{Xu} for $a$ close to $n/4$.
In dimensions four through eleven, could the Ricci flow preserve
\eqref{intro:endpoint} with some other positive constant in place of $nL_n$?
Theorem~\ref{bw:cone-thm} rules out this possibility.

For $n\ge12$, whether the original family of cones covers the full range of
angles in Conjecture~\ref{bw:ein-conj} depends on whether $n$ is even or odd.
Subtracting the bound at $a=0$ in \eqref{intro:aperture} from the squared
tangent in \eqref{intro:theta}, we find
\begin{equation}\label{intro:odd-angle}
 \tan^2\mathcal A(g_{\rm prod})-\frac n{n-2}
 =\begin{cases}
 0,& n\text{ even},\\[2pt]
 \dfrac{4}{n(n-2)(n-3)},& n\text{ odd}.
 \end{cases}
\end{equation}
In odd dimensions the balanced product therefore lies outside $\Omega(0)$.
Even a complete classification of boundary tangencies for the original
family leaves a range of angles beyond the original endpoint to be treated
before one reaches the threshold in Conjecture~\ref{bw:ein-conj}.

\subsection{The Weyl cubic form and the main theorems}

Let $\W_n\subset\mathcal R_n$ denote the space of algebraic Weyl curvature
operators. As in \cite{Poljsak,Ludewig}, we use the Hilbert--Schmidt norm on
endomorphisms of $\Lambda^2\mathbb R^n$, so that
$\N W^2=\tfrac14\sum_{i,j,k,l}W_{ijkl}^2$. Repeated indices in the following
contractions are summed over an orthonormal frame. Define
\begin{equation}\label{def:Q}
 \begin{aligned}
 Q(W)_{ijkl}&=\tfrac12 W_{ijab}W_{klab}
     +W_{iakb}W_{jalb}-W_{ialb}W_{jakb},\\
 \Phi(W)&=\ip{Q(W)}W.
 \end{aligned}
\end{equation}
The first term in $Q(W)$ is the square of $W$ as an operator on two-forms.
The last two terms form Hamilton's $\#$-product $W^\#=W\mathbin{\#}W$
\cite{Hamilton,BW2008}. The cubic form $\Phi$ is the restriction of
Poljsak's potential $P$ \cite[Definition~2.15]{Poljsak} to $\W_n$.
The link between the two geometric problems lies in the expression
$\Phi(W)-\lambda\N W^2$. It controls the Weyl curvature energy of an
Einstein metric and, on Einstein curvature operators, determines the normal
component of Hamilton's vector field at the boundary of the endpoint cone.

On a closed positive Einstein manifold, the contracted second Bianchi
identity implies $\operatorname{div}W=0$. Integrating the Bochner formula
for harmonic Weyl tensors \cite{Tran,BCDM}, we obtain
\begin{equation}\label{intro:energy}
 \frac12\int_M\N{\nabla W}^2\,dV_g
 =\int_M\big(\Phi(W)-\lambda\N W^2\big)\,dV_g .
\end{equation}
Poljsak \cite[Theorem~A]{Poljsak} used the integrated Einstein equation to
reduce the angle problem to a bound for the Weyl cubic form. Indeed, suppose
that $\Phi(W)\le K\N W^3$ for all $W\in\W_n$ and some $K>0$. Since the
left-hand side of \eqref{intro:energy} is nonnegative,
\begin{equation}\label{intro:ein-gap}
 \frac{\max_M\N W}{\lambda}\ge\frac1K\qquad ((M,g)\in\mathcal E_n).
\end{equation}
When $K=\theta_n$, the balanced product attains this bound by
\eqref{intro:theta}. We return to this integral proof of
Theorem~\ref{bw:ein-thm} in Remark~\ref{rem:ein-integral}.

The same integrand occurs in the tangency condition for the endpoint cone.
Suppose first that an algebraic curvature operator $R$ satisfies
$\mathrm{Ric}(R)=\lambda\id$ with $\lambda>0$. Along $\dot R=Q(R)$ we have
$\dot\lambda=\lambda^2$ and $\dot W=Q(W)$, so
\begin{equation}\label{intro:reaction}
 \frac{\lambda^2}{2}\frac{d}{dt}\left(\frac{\N W^2}{\lambda^2}\right)
 =\Phi(W)-\lambda\N W^2 .
\end{equation}
For any nonzero $W\in\W_n$, take $\lambda=L_n\N W$. Then $R=\lambda I/(n-1)+W$
lies on the boundary of the cone in \eqref{intro:endpoint}. If the cone is
invariant, the right-hand side of \eqref{intro:reaction} is nonpositive,
so $\Phi(W)\le L_n\N W^3$.

Conversely, suppose that this cubic inequality holds for all $W\in\W_n$
and allow $S=\mathrm{Ric}(R)-\lambda\id$ to be nonzero. For $\lambda>0$,
equation~\eqref{bw:ode} shows that the correction to the right-hand side of
\eqref{intro:reaction} is
\begin{equation}\label{intro:extra}
 \frac{\ip W{V_S}}{n-2}-\frac{\N W^2}{n\lambda}\N S^2 ,
\end{equation}
where $V_S$ is the Weyl projection of the diagonal curvature operator
with eigenvalue $s_i s_j$ on $e_i\wedge e_j$ in an orthonormal basis
$(e_i)$ satisfying $Se_i=s_i e_i$. By \eqref{bw:projection}, $\N{V_S}/(n-2)\le\N S^2/(nL_n)$, so
\eqref{intro:extra} is nonpositive when $\lambda=L_n\N W$.
At the remaining boundary points, where $\lambda=0$ and $W=0$, the same estimate
implies $\dot\lambda\ge L_n\N{\dot W}$. We can now apply Nagumo's tangency
criterion in the form used by Hamilton \cite[Lemma~4.1]{Hamilton} to conclude that
\begin{equation}\label{intro:endpoint-iff}
 \overline{\Omega(0)}\text{ is invariant under }\dot R=Q(R)
 \quad\Longleftrightarrow\quad \Phi(W)\le L_n\N W^3\quad(W\in\W_n).
\end{equation}
For interior parameter values, the tangency condition also involves mixed
terms in $S$ and $W$. In Section~\ref{sec:cones} we estimate them for $0<4a<1$
using the coupled critical point equations \eqref{bw:stat} on the product of two unit spheres.
We then handle the remaining parameters by extension by zero as in
\eqref{bw:shift}. The only cubic bound required in this step is the one on
the right of \eqref{intro:endpoint-iff} in each dimension $N\ge12$.

Equations~\eqref{intro:ein-gap} and \eqref{intro:endpoint-iff} identify the
upper bounds for the cubic form needed in the two geometric problems.
To see how sharp these bounds can be, consider the lower bound furnished
by the balanced product. Let $P_*$ be its curvature operator with the
Einstein constant normalized to one, and set
\begin{equation}\label{intro:unit}
 W_*=P_*-\frac{I}{n-1},\qquad U_*=\theta_n W_* .
\end{equation}
By the product formula \eqref{a:model} of J\"ager \cite{Jaeger} for equal
factors and Poljsak \cite{Poljsak} for general factors, $\N{U_*}=1$ and
$Q(U_*)=\theta_n U_*$. Thus the constant in the cubic bound used in
\eqref{intro:ein-gap} must satisfy $K\ge\theta_n$. For even and odd $n$,
\eqref{intro:theta} takes the form
\begin{equation}\label{intro:threshold}
 \theta_n^2=
 \begin{cases}
 L_n^2,& n\text{ even},\\[2pt]
 \dfrac{2(n-1)(n-3)}{(n-2)(n+1)}<L_n^2,& n\text{ odd}.
 \end{cases}
\end{equation}
Both geometric problems thus lead to the question of whether the balanced
product is extremal. B\"ohm and Wilking also proposed the conjecture on the
critical values of the Weyl cubic form. J\"ager \cite{Jaeger} recorded the
even-dimensional conjecture, including the equality case. Poljsak
\cite[Conjecture~A]{Poljsak} stated the bound for both parities.
Ludewig \cite[Theorem~2.2]{Ludewig} stated the even-dimensional case
of the following theorem, including the equality case, and wrote down
the odd-dimensional constant in \cite[eq.~(2.5)]{Ludewig}.
Our proof treats both cases together, can be checked by hand, and
determines all equality cases.

\begin{result}[Sharp estimate for the Weyl cubic form and equality cases]\label{thm:main}
Let $n\ge12$, $p=\lfloor n/2\rfloor$, $q=\lceil n/2\rceil$, and $W\in\W_n$.
Then
\begin{equation}\label{intro:sharp}
 |\Phi(W)|\le\theta_n\N W^3,\qquad
 \theta_n=\sqrt{\frac{2(p-1)(q-1)(n-1)}{pq(n-2)}}\, .
\end{equation}
The set of maximizers of $\Phi$ on the unit sphere is $O(n)\cdot U_*$.
For $W\ne0$, equality holds in \eqref{intro:sharp} if and only if
$W=t(g\cdot U_*)$ for some $t\in\mathbb R\setminus\{0\}$ and $g\in O(n)$.
\end{result}

Since $\theta_n\le L_n$, the bound in \eqref{intro:endpoint-iff} follows
from Theorem~\ref{thm:main}. We first state the resulting invariant cone
theorem and then explain how to use it to prove Conjecture~\ref{bw:ein-conj}.
Ludewig \cite[Theorem~2.1]{Ludewig} states the invariance of the original
family. For cones defined solely in terms of the scalar curvature and the
Weyl norm, the 2007 report \cite{Wilking2007} and Wilking's 2009 talk
cited above announce uniqueness of the coefficient in sufficiently large
even dimensions for the ODE and the Ricci flow, respectively.
The report also mentions an interval of coefficients, although both
parts of its Theorem~1 refer to even dimensions as printed.
Ludewig \cite{Ludewig} pointed out that the odd-dimensional bound would
allow us to enlarge the endpoint cone. We determine the full range of
coefficients for which the cone is invariant.

\begin{result}[B\"ohm--Wilking curvature cones and endpoint coefficients]\label{bw:cone-thm}
For $n\ge12$, Conjecture~\ref{bw:cone-conj} holds for $0\le a\le n/4$,
and the closures of the cones are invariant as well.

For any $n\ge4$ and $d>0$, define the closed cone
\begin{equation}\label{intro:Cd}
 \mathcal C_d=\{R\in\mathcal R_n:\mathrm{scal}(R)\ge nd\N{W(R)}\}.
\end{equation}
The following conditions are equivalent.
\begin{enumerate}
\item[$\mathrm{(i)}$] $\mathcal C_d$ is invariant under Hamilton's ODE $\dot R=Q(R)$.
\item[$\mathrm{(ii)}$] The Ricci flow on every closed $n$-manifold preserves
the pointwise condition $R\in\mathcal C_d$.
\item[$\mathrm{(iii)}$] $n\ge12$ and $\theta_n\le d\le L_n^2/\theta_n$.
\end{enumerate}
If $\mathrm{(iii)}$ fails, there is a smooth metric on $S^n$ for which
$\mathrm{scal}>nd\N W$ everywhere initially, but $\mathrm{scal}<nd\N W$
at some point at a positive time under the Ricci flow.
\end{result}

By \eqref{intro:threshold}, the interval reduces to the single point $L_n$
for even $n\ge12$. For odd $n\ge13$, $\mathcal C_{\theta_n}$ strictly
contains $\mathcal C_{L_n}=\overline{\Omega(0)}$, and the balanced
product lies on $\partial\mathcal C_{\theta_n}$.

Thus for both even and odd $n$, the balanced product lies on the boundary
of the invariant cone $\mathcal C_{\theta_n}$ of Theorem~\ref{bw:cone-thm}.
By \eqref{intro:angle} and
\eqref{intro:theta}, every Einstein curvature operator with positive scalar
curvature and strictly smaller angle lies in the interior of $\mathcal C_{\theta_n}$. In
Section~\ref{sec:flow-proof} we start from this cone and use pinching and
convergence to a round metric under the Ricci flow to rule out positive
angles below the critical value. We then treat equality by classifying
boundary tangencies. In even dimensions we recover by Ricci flow the
classification that Ludewig \cite[Theorem~2.3]{Ludewig} deduced from his
Weyl theorem. In odd dimensions the same argument reaches the angle of
the balanced product.

\begin{result}[Rigidity of the second-best Einstein metric]\label{bw:ein-thm}
Conjecture~\ref{bw:ein-conj} holds for $n\ge12$. For every $(M,g)\in\mathcal E_n$,
\begin{equation}\label{bw:angle}
 \mathcal A(g)\ge\mathcal A(g_{\rm prod}),
 \qquad\text{or equivalently}\qquad
 \frac{\max_M\N W}{\lambda}\ge\frac1{\theta_n}.
\end{equation}
Equality holds if and only if the universal cover of $(M,g)$ is isometric
to a product $S^p\times S^q$ of round spheres, both with Einstein constant
$\lambda$.
\end{result}

To our knowledge, Conjecture~\ref{bw:ein-conj} remains open in dimensions
seven through eleven. Assuming the algebraic Conjecture~A, Poljsak
\cite{Poljsak} studied the angle gap in dimensions ten and eleven. The
threshold in his main theorem is still smaller than the angle of the
balanced product. By Theorem~\ref{bw:cone-thm}, in dimensions seven through
eleven no $d>0$ makes $\mathcal C_d$ invariant under the Ricci flow in
general. It remains open whether the additional constraints on positive
Einstein metrics suffice to prove rigidity.

\subsection{Critical points in low dimensions and geometric realization}

The zero extension $U_0$ that rules out invariance of the original
endpoint cone in low dimensions is itself a critical point of the
cubic form on the unit sphere. Its critical value and that of the balanced
product are $\sqrt{3/2}$ and $\theta_n$, respectively (see \cite{Poljsak}).
Their order reverses between dimensions eleven and twelve. Indeed, $\theta_n$
is strictly increasing by \eqref{a:theta-growth}, and
\begin{equation}\label{intro:transition}
 \theta_{11}^2=\frac{40}{27}<\frac32<\frac{55}{36}=\theta_{12}^2 .
\end{equation}
Thus by \eqref{intro:transition}, twelve is the first dimension in which the
balanced product has a larger value than the four-dimensional model.
Conjecture~A of B\"ohm and Wilking, as stated by Poljsak \cite{Poljsak},
predicts that all critical values are at most $\theta_n$ for $n\ge12$,
whereas for $8\le n\le11$ one must exclude the orbit $\mathrm{SO}(n)\cdot U_0$.
Theorem~\ref{thm:main} proves the sharp bound for $n\ge12$ and identifies
all critical points attaining it.

The low-dimensional part of Conjecture~A begins in dimension eight. Let $E$
be the four-dimensional support of $U_0$. In dimension seven, $\dim E^\perp=3$,
so $E^\perp$ supports no nonzero Weyl operator. Starting in dimension eight,
$E^\perp$ can support a second, independent four-dimensional Weyl operator
\cite{Poljsak}. This difference alone does not determine the upper bound for
the critical values in dimension seven once the exceptional orbit is removed.

Although the four-dimensional model obstructs invariance, it cannot
occur at this scale at every point of a closed positive Einstein manifold
of higher dimension. Indeed, suppose that such a manifold of dimension
$n>4$ satisfies
$W\in(\lambda/\sqrt{3/2})\,O(n)\cdot U_0$ everywhere. Then $Q(W)=\lambda W$,
so the right-hand side of \eqref{intro:energy} vanishes. Hence $\nabla W=0$ and
$K=\{z:W(z,\cdot,\cdot,\cdot)=0\}$ is a parallel subbundle. It contains the
orthogonal complement of the four-dimensional support and is proper since
$W\ne0$. Choose unit vectors $z,x$ in $K$ and $K^\perp$, respectively.
The curvature endomorphisms preserve $K$, so the sectional curvature of
$x\wedge z$ vanishes. But by \eqref{intro:angle} this plane has sectional
curvature $\lambda/(n-1)>0$, a contradiction.

\subsection{Relation to Ludewig's work and method of proof}\label{intro:comparison}

J\"ager \cite[Theorem~A]{Jaeger} proved the following result for even $n\ge16$.
Suppose that a unit Weyl operator $U$ is diagonal in the basis
$(e_i\wedge e_j)_{i<j}$ induced by some orthonormal frame and satisfies
$Q(U)=cU$ with $c\ge L_n$. Then $c=L_n$ and $U$ comes from the balanced product.
J\"ager's hypothesis concerns a basis induced by a frame of the underlying
space. Theorem~\ref{thm:main} removes this diagonality assumption.

In odd dimensions one must also distinguish the two constants in
\eqref{intro:threshold}. In his October 2026 talk in M\"unster,
\href{https://matthias-ludewig.eu/index.php?page=projects}{\emph{The B\"ohm--Wilking conjectures in fall 2026. A case study}},
Ludewig distinguished the upper bound \eqref{intro:endpoint-iff} required
for the original family of cones from the sharp estimate in odd dimensions.
Ludewig \cite[Theorems~2.1 and~2.2]{Ludewig} states for all $n\ge12$
that the closed cones $\overline{\Omega(a)}$ are invariant and that
$\Phi(W)\le L_n\N W^3$. For $W\ne0$, equality in this upper bound occurs
only in even dimensions, when $W/\N W$ lies in the orbit of $U_*$.
The manuscript dated December~4, 2026, defers both proofs to subsequent work.

The manuscript proves the corresponding geometric applications.
In Theorem~2.3 the cubic bound controls $\Delta\N W^2$, compactness implies
that $W$ is parallel, and the equality cases determine the universal cover.
Theorem~2.4 derives conformal rigidity from the integral inequality of Branca,
Catino, Dameno, and Mastrolia \cite[Theorem~1.1]{BCDM}. In his introduction,
Ludewig \cite{Ludewig} explains that most of the proofs in the series were
obtained in collaboration with ChatGPT. He also describes the role of ChatGPT
in finding a proof of a classification theorem for gradient shrinking Ricci
solitons.

In even dimensions $L_n=\theta_n$, so the above bound reaches the threshold
of the balanced product. In odd dimensions, even knowing that every unit
Weyl operator satisfies $\Phi(W)<L_n$ leaves the sharp bound undetermined.
By \eqref{intro:threshold}, for odd $n\ge13$ we have
\begin{equation}\label{intro:gain}
 L_n^2-\theta_n^2=\frac{8(n-1)}{n^2(n-2)(n+1)}>0 .
\end{equation}
Equation~\eqref{intro:gain} explains algebraically the difference in angles
in \eqref{intro:odd-angle}. Theorem~\ref{thm:main} proves the sharp
odd-dimensional bound in the B\"ohm--Wilking conjecture as recorded by
Poljsak \cite[Conjecture~A]{Poljsak} and written explicitly by Ludewig
\cite[eq.~(2.5)]{Ludewig}. It also shows that the maximizers form a single
orbit. In odd dimensions the lower bound
in \eqref{intro:ein-gap} thus improves from $1/L_n$ to $1/\theta_n$, while
the coefficient in the conformal estimate \eqref{bw:conformal} decreases
from $nL_n$ to $n\theta_n$. The balanced product realizes both constants.
Theorem~\ref{bw:ein-thm} consequently determines the minimum in
\eqref{bw:min-angle} and the universal covers of all minimizers for every
$n\ge12$.

For curvature cones, Theorem~\ref{bw:cone-thm} determines the range of
coefficients for which Hamilton's ODE and the Ricci flow preserve
\eqref{intro:Cd}. In particular, in odd dimensions it enlarges the endpoint
cone to $\mathcal C_{\theta_n}$. Sufficiency follows from invariance under
Hamilton's ODE by the maximum principle. For necessity, we realize at a point
of the sphere a curvature operator at which Hamilton's vector field points
strictly outward. We then make a quartic conformal correction so that the
diffusion term has zero normal component at that point
(Lemma~\ref{bw:sphere-realization}). Lemma~\ref{bw:endpoint-contact} and
Corollary~\ref{bw:cylinder} recover Ludewig's classification of boundary
tangencies at positive scalar curvature \cite[Theorem~2.5]{Ludewig}.

To prove the cubic bound needed for the original endpoint, Ludewig
\cite{Ludewig} uses a sum-of-squares decomposition on the entire Weyl
space. According to his talk and his publicly available
\href{https://matthias-ludewig.eu/Stuff/weyl-tensor-verification.tar.gz}{verification archive},
he first groups equivariant cubic maps $f_{\alpha i}\colon\W_n\to V_\alpha$
according to the irreducible representations $V_\alpha$ of $O(n)$.
To certify the bound, he seeks positive semidefinite matrices $G^\alpha(n)$
satisfying the identity
\begin{equation}\label{intro:sos}
 L_n^2\N W^6-\Phi(W)^2
 =\sum_\alpha\sum_{i,j}G^\alpha_{ij}(n)
   \ip{f_{\alpha i}(W)}{f_{\alpha j}(W)}
 \qquad(W\in\W_n).
\end{equation}
Factoring $G^\alpha$ as $(B^\alpha)^{\mathsf T}B^\alpha$ expresses the
right-hand side as a sum of squared norms of cubic maps. The verification
archive uses the full tensor inner product, which is four times ours,
and twice the quadratic map in \eqref{def:Q}. Its cubic form is therefore
$8\Phi$, and its target polynomial is $64$ times the left-hand side
of \eqref{intro:sos}.

The computation first expresses pairwise inner products of the cubic maps
as linear combinations of invariants of degree six. Polynomial arithmetic
over the rationals, Chebyshev expansions, and matrices of Bernstein
coefficients are then used to verify positive semidefiniteness of the Gram
matrices and the corresponding polynomial identity for all $n\ge12$.
A separate \href{https://matthias-ludewig.eu/Stuff/cadabra-lowest-rank-certificates.zip}{Cadabra worksheet}
provided by Ludewig allows independent verification of the certificates
in specified dimensions. The cubic bound follows from \eqref{intro:sos}.
Classifying equality requires determining the common zeros of the terms
in the sum of squares.

Ludewig \cite{Ludewig} has announced that, for $n\ge12$, the least $C$ for
which $C\N W^6-\Phi(W)^2$ is a sum of squares of cubic polynomials on all
of $\W_n$ is $C=L_n^2$. By \eqref{intro:gain}, the coefficient $\theta_n^2$
required in odd dimensions is strictly smaller.

To obtain the sharp bound in odd dimensions, we need only consider a global
maximizer $U$ of $\Phi$ on the unit sphere. The critical point equation
\eqref{a:station} reads $Q(U)=cU$, where $c=\Phi(U)$. Four-dimensional
projections and rotation energies restrict the spectra on symmetric
matrices and two-forms. Separate estimates would lose the information
that both spectra come from the same curvature operator.

To retain this constraint we consider slices of $U$ in the space of
third-order tensors and use orthogonal projections to assign a weight
$\mu(H)\ge0$ to each member $H$ of an orthonormal eigenbasis.
Let $r$ be the dimension of the support.
By \eqref{b:mu-sum}, the spectra on symmetric matrices and on two-forms each have
total weight $r$, and their first moments sum to $2rc/3$. Thus if the
squares of two test polynomials admit affine lower bounds of the same
slope on the respective spectral intervals, the contribution of the linear
terms after summation depends only on $r,c$. The two quadratic polynomials
with integer coefficients in \eqref{hand:pair} meet this condition with
common slope $904$. The resulting estimate \eqref{hand:sum} applies
to both ranges A and B in \eqref{m:cases}. A single argument then rules
out both a maximum above the model value and equality outside the model orbit.

We include all the polynomials, completions of squares, and coefficient
comparisons needed to check this argument by hand. Theorems~\ref{thm:main}
and \ref{bw:ein-thm} apply to every $n\ge12$, and the classification of
\eqref{intro:Cd} in Theorem~\ref{bw:cone-thm} covers all $n\ge4$.

\subsection{Organization of the paper}\label{intro:organization}

Sections~\ref{a:extremal}--\ref{sec:end} prove Theorem~\ref{thm:main}.
We argue by contradiction, assuming that a global maximizer $U$ on the unit
sphere satisfies $U\notin O(n)\cdot U_*$ and $\Phi(U)\ge\theta_n$.
We always use maximality in the ambient dimension and restrict to the support
only for algebraic computations.

In Sections~\ref{a:extremal}--\ref{a:rotation}, we derive from the critical
point equation \eqref{a:station} a four-dimensional projection estimate, a spectral
gap on symmetric matrices, and a rotation energy identity.
Sections~\ref{c:section} and \ref{sec:mix} control the upper endpoints of
the two spectra, respectively. In dimensions twelve and thirteen,
Section~\ref{sec:extra} also estimates the sums of the largest two and the
largest three eigenvalues on two-forms. In Subsection~\ref{d:mass} we use
\eqref{r:bounds} to prove the two upper bounds for the fourth moments in
Proposition~\ref{d:moments}.

In Sections~\ref{b:partial}--\ref{b:trace-section} we rewrite the critical
point equation as an eigenvalue equation on third-order tensors. We combine
the slice projections \eqref{b:projectors}, the spectral weights \eqref{b:weights},
and the fourth-order trace formulas \eqref{b:word-sums} to prove the quadratic
form estimate \eqref{b:quad}. In Section~\ref{sec:weight} we complete the square
in \eqref{hand:square} to construct affine lower bounds with a common slope
and use \eqref{hand:support} and \eqref{hand:sum} to derive \eqref{hand:main}.
In Section~\ref{sec:end} we eliminate the moments one at a time to reach
the affine lower bound \eqref{hand:last} in $m=\tr M^2$. The strict
inequalities at both endpoints in \eqref{hand:minor} then lead to a contradiction.

Section~\ref{sec:cones} proves Theorem~\ref{bw:cone-thm}. We first use
Theorem~\ref{thm:main} to prove invariance and classify boundary tangencies.
In Subsection~\ref{bw:necessity} we then construct counterexamples on the
sphere under the Ricci flow to prove the necessity of the coefficient range.
In Section~\ref{sec:flow-proof}, starting from Theorem~\ref{bw:cone-thm},
we use pinching and convergence to a round metric under the Ricci flow to
prove Theorem~\ref{bw:ein-thm}. In odd dimensions the enlarged cone
$\mathcal C_{\theta_n}$ in \eqref{intro:Cd} covers the gap in angles in
\eqref{intro:odd-angle}. To classify equality in these dimensions, we
also use the description of the maximizers in Theorem~\ref{thm:main}.
Finally, Remark~\ref{rem:ein-integral} contains the integral proof and the
corresponding conformal inequality.

\subsection{Acknowledgments}\label{intro:acknowledgments}
The author warmly thanks Professor Xiaodong Cao for enlightening discussions
of the problems studied here and for generously sharing his research notes.

\subsection{Use of artificial intelligence and computational tools}\label{intro:ai}

The author chose the proof strategy and refined it through a series of
discussions with \href{https://chatgpt.com/}{\mbox{ChatGPT}} (\mbox{OpenAI}).
At each stage, the author identified the questions to address and suggested
changes to the arguments. Most of the proof details were generated with
the help of ChatGPT, which also proposed several key estimates and helped
derive the corresponding lemmas.

For example, early arguments for Theorem~\ref{thm:main} required separate
choices of parameters according to the ambient dimension and the dimension
of the support. The author proposed using low-degree polynomials to treat
these cases uniformly. ChatGPT then supplied the two quadratic polynomials
with integer coefficients in Section~\ref{sec:weight}, given in
\eqref{hand:pair}, and constructed affine lower bounds for their squares
with the same slope $904$.
In the geometric part, the author proposed starting from the classification
of boundary tangencies of the invariant cones and using convergence to a
round metric under the Ricci flow to prove Conjecture~\ref{bw:ein-conj},
with particular attention to the angle restriction in odd dimensions.
ChatGPT also contributed to the construction of the metric on the sphere
and the derivation of the quartic conformal correction in
Lemma~\ref{bw:sphere-realization}.

The author also used \href{https://openai.com/codex/}{Codex} (\mbox{OpenAI})
to assist in deriving and reviewing proofs, writing verification programs,
checking references, and drafting and revising the manuscript.
Python was used to search for counterexamples in dimensions twelve and
thirteen and to recheck some polynomial identities and coefficient comparisons
using rational arithmetic. The arguments in the text can be checked by hand
without running these programs or consulting the conversations. The proofs
have not been formally verified.

The author is still checking the details of the proofs independently
and will need more time to complete this work. The author takes
responsibility for the mathematical arguments, citations, and attribution
of results in this paper.

\section{The equation at a maximizer and four-dimensional Weyl projections}\label{a:extremal}

In this section, we start from the critical point equation on the unit sphere and estimate the orthogonal projection of a maximizer onto the Weyl subspace associated with a four-plane.
We use this estimate in two ways. First, averaging over the four-planes in a five-dimensional subspace rules out support of dimension at most five.
Second, in Section~\ref{a:rotation} we use the self-dual or anti-self-dual
part of this projection to bound the off-diagonal entry corresponding to a
conjugate pair of directions of maximal frequency. This leads to a spectral
estimate on two-forms.

\subsection{Notation and curvature conventions}

For a Weyl curvature operator $W$, we write $W_{ij,kl}=W_{ijkl}$ for its
matrix entries in the induced basis of two-forms. We sum over repeated
dummy indices in contractions, keeping the indices of a specified entry fixed.
The algebraic symmetries, first Bianchi identity, and trace-free condition are
\begin{equation}\label{intro:bianchi}
 \begin{gathered}
 W_{ijkl}=-W_{jikl}=-W_{ijlk}=W_{klij},\\
 W_{ijkl}+W_{iklj}+W_{iljk}=0,\qquad
 \mathrm{Ric}(W)_{jl}=\sum_iW_{ijil}=0 .
 \end{gathered}
\end{equation}
Theorem~\ref{thm:main} is a pointwise algebraic statement. It requires no
use of the second Bianchi identity involving covariant derivatives.

Let $R$ be an algebraic curvature operator in dimension $n\ge3$.
Write $S$ for its trace-free Ricci tensor and choose an orthonormal
basis $(e_i)$ such that $Se_i=s_i e_i$.
By the standard orthogonal decomposition of the curvature operator
\cite{BK1978,BW2008}, the sectional curvatures of the scalar and trace-free
Ricci components on the plane spanned by $e_i,e_j$ are
$\mathrm{scal}(R)/(n(n-1))$ and $(s_i+s_j)/(n-2)$, respectively, and
\begin{equation}\label{intro:decomp}
 \N R^2=\frac{\mathrm{scal}(R)^2}{2n(n-1)}+\frac{\N S^2}{n-2}+\N{W(R)}^2 .
\end{equation}

All terminating decimals below represent exact rational numbers.

\subsection{Polarization of Hamilton's quadratic map and the balanced product}

Different index contractions of the same Weyl tensor define self-adjoint operators on two-forms and on symmetric matrices.
We first specify the inner products on these two spaces.
Using the Euclidean metric, we identify two-forms with bivectors. As in
\cite[Lemma~2.2]{Poljsak}, we identify $x\wedge y$ with the skew-symmetric
matrix $xy^{\mathsf T}-yx^{\mathsf T}$ and use the inner product
$\ip BD=-\tr(BD)/2$ on two-forms.
On matrices we use the Frobenius inner product, so for a two-form
$B$ the corresponding matrix norm satisfies $\N B_{\rm F}^2=2\N B^2$.
We write $\id$ for the identity on the space in question and retain $I$
for the identity curvature operator.
Let $n\ge4$ and $U\in\W_n$ with $\N U=1$, and choose an orthonormal basis $(B_i)$ of its eigenforms.
Writing $w_i$ for the corresponding eigenvalues, we have $U=\sum_i w_iB_i\otimes B_i$ and $\sum_i w_i^2=1$.
Here $B_i\otimes B_i$ projects orthogonally onto $\mathbb R B_i$ in the space of two-forms.
Define the positive semidefinite matrix $M$ and three trace invariants by
\begin{equation}\label{a:momentdef}
 M_{ij}=\tfrac12 U_{iabd}U_{jabd},\qquad
 M=-\sum_i w_i^2 B_i^2,\qquad m=\tr M^2,\quad u=\tr U^4,\quad z=\tr U^3 .
\end{equation}
The second identity follows by substituting the spectral decomposition into the component formula for $M$ and using $\tr(B_iB_j)=-2\delta_{ij}$.
In particular, $\tr M=2$, and $\mathrm{Ric}(U)=0$ is equivalent to $\sum_i w_iB_i^2=0$.

Changing the order of contraction as in Bourguignon and Karcher \cite{BK1978},
we define a self-adjoint operator $T$ on the full matrix space and its
restriction $A$ to symmetric matrices by
\begin{equation}\label{a:Tdef}
 T(H)_{ij}=U_{iajb}H_{ab},\qquad T(H)=-\sum_i w_i B_i H B_i,\qquad
 A=T|_{\mathrm{Sym}^2}.
\end{equation}
The curvature symmetries imply that $T$ commutes with transposition. For a skew-symmetric matrix $B$, the first Bianchi identity gives
$T(B)_{ij}=\tfrac12U_{ijab}B_{ab}$, so the restriction of $T$ to skew-symmetric matrices is precisely $U$.
On trace-free symmetric matrices, $-A$ is the curvature operator of the second kind in the convention of Dai--Fu \cite{DaiFu}. On the scalar subspace we have $A(\id)=0$.
Thus $T=A\oplus U$ with respect to the orthogonal decomposition into
symmetric and skew-symmetric matrices. We shall study the spectra of
these two restrictions together.

To express the critical point equation for the cubic form as a relation among the eigenvalues on two-forms, we expand the Lie bracket in the eigenbasis above.
The structure constants $b_{ijk}=\ip{[B_i,B_j]}{B_k}=-\tr(B_iB_jB_k)$ of the Lie bracket are alternating in all three indices.
Denote the sum of the last two terms in \eqref{def:Q} by $U^\#$.
In the chosen eigenbasis, Hamilton's $\#$-product \cite{Hamilton}
takes the following form (see B\"ohm and Wilking \cite{BW2008}).
\begin{equation}\label{a:bracket}
 Q(U)=U^2+U^\#,\qquad
 U^\#=\tfrac12\sum_{i,j}w_iw_j[B_i,B_j]\otimes[B_i,B_j].
\end{equation}
The bracket formula \eqref{a:bracket} holds for any self-adjoint operator on two-forms.
As Huisken observed, the trilinear form $\ip{\mathrm D Q(X)[Y]}Z$ is symmetric
in all three arguments (see B\"ohm and Wilking \cite[eq.~(5)]{BW2008}).
Thus
\begin{equation}\label{a:polar}
 \ip{\mathrm D Q(X)[Y]}Z=\ip{\mathrm D Q(Y)[Z]}X,\qquad
 \mathrm D\Phi(U)[H]=3\ip{Q(U)}H .
\end{equation}

The first identity below is Hamilton's Ricci contraction formula
\cite{Hamilton82,Hamilton} in the normalization of \cite[eq.~(6)]{BW2008}.
The invariance of the Weyl subspace follows immediately, as noted in
\cite{BW2008}. See also \cite[Theorem~5.4 and Lemma~5.7]{Fox}.
\begin{equation}\label{a:ricci-cancel}
 \mathrm{Ric}(Q(R))_{ij}=\sum_{k,l}R_{ikjl}\mathrm{Ric}(R)_{kl},
 \qquad Q(\W_n)\subset\W_n .
\end{equation}

By compactness, $\Phi$ attains its global maximum on the unit sphere of $\W_n$ at some $U$. Write $c=\Phi(U)$.
By \eqref{a:polar} and \eqref{a:ricci-cancel}, the first identity below is the critical point equation on the unit sphere
(see \cite[Remark~2.16~(ii)]{Poljsak}). For the second, pair the first with $B_i\otimes B_i$ and use \eqref{a:bracket}.
\begin{equation}\label{a:station}
 Q(U)=cU,\qquad
 w_i(c-w_i)=\sum_{j<k}w_j w_k b_{ijk}^2.
\end{equation}

The normalized Weyl operator of the balanced product solves \eqref{a:station} in each dimension. Its critical value is a lower bound for the maximum.
Take $p,q$ as in Theorem~\ref{thm:main} and use the notation of \eqref{intro:unit}.
J\"ager \cite{Jaeger} computed the following quantities for equal factors,
and Poljsak \cite[Proposition~2.25]{Poljsak} treated general products of two spheres.
With both Einstein constants normalized to one, their formulas read
\begin{equation}\label{a:model}
 Q(W_*)=W_*,\qquad \N{W_*}^2=\frac{p}{2(p-1)}+\frac{q}{2(q-1)}-\frac{n}{2(n-1)}
 =\theta_n^{-2}.
\end{equation}
Thus $U_*=\theta_n W_*$ is a unit Weyl curvature operator. By \eqref{a:model},
$\Phi(U_*)=\theta_n$, so $c\ge\theta_n$. The sequence $\theta_n$ is strictly increasing, since
\begin{equation}\label{a:theta-growth}
 \frac{\theta_{2k+1}^2}{\theta_{2k}^2}
 =\frac{4k^3}{(k+1)(2k-1)^2}>1,\qquad
 \frac{\theta_{2k+2}^2}{\theta_{2k+1}^2}=\frac{4k^2-1}{4k^2-4}>1\quad(k\ge2).
\end{equation}
Extension by zero preserves the Weyl condition, the norm, and the cubic form. Hence the maximum on the unit sphere is nondecreasing in the dimension.

Since $\Phi(U_*)=\theta_n$, to prove Theorem~\ref{thm:main} it suffices to rule out unit maximizers outside the orbit of the balanced product.
Fix $n\ge12$ and suppose for contradiction that such a maximizer $U\notin O(n)\cdot U_*$ exists. We first estimate its four-dimensional Weyl projections.
For each subspace $E\subset\mathbb R^n$, let $\Pi_E$ denote the orthogonal projection onto the space of Weyl curvature operators supported on $E$.
Explicitly, to obtain $\Pi_E U$, compress $U$ to $\Lambda^2E$, take the Weyl part of the compression, and extend it by zero.

For an oriented four-plane $P$, write $L_\pm=\Lambda_\pm^2P$ and let $W_\pm$ be the trace-free parts of the compressions of $U$ to $L_\pm$.
The four-dimensional curvature decomposition of Singer and Thorpe
\cite{SingerThorpe} gives $\Pi_P U=W_+\oplus W_-$.

\begin{prop}\label{a:bounds}
Let $c_0=1.236$.
For every oriented four-plane $P$, every unit simple two-form $E$, and every eigenvalue $w_i$ on two-forms, we have
\begin{equation}\label{a:basic-bounds}
 \begin{gathered}
 c>c_0,\qquad \N{W_\pm}<0.487,\qquad \N{\Pi_P U}^2<0.301,\\
 -0.253<\ip{UE}E<0.51,\qquad w_i>-0.37 .
 \end{gathered}
\end{equation}
\end{prop}

Since $\theta_{12}^2=55/36$, it follows from \eqref{a:theta-growth} that $c>c_0$.
We first prove the two projection estimates in Proposition~\ref{a:bounds}.
For a unit simple two-form $E$, the quantity $\ip{UE}E$ is the sectional
curvature of $U$ on the plane represented by $E$. We prove the bounds for
these sectional curvatures and the spectrum on two-forms in Section~\ref{a:rotation}.
Set $\gamma=\sqrt{3/2}$.

\subsection{Linearization in self-dual directions and a joint projection estimate}

Poljsak \cite[Theorems~4.14 and~4.17]{Poljsak} computed the spectrum of
the polarized operator $\tfrac12\mathrm D Q(U_0)$ at the
$\mathbb{CP}^2$ model and, in dimensions ten and eleven, studied variations
normal to its orbit in the unit sphere.
We consider any unit trace-free direction in the self-dual block and at the same time bound the projection onto the other block.
Reversing the orientation of $P$ interchanges the two blocks, so we begin with $L=L_+$.
Let $Z$ be a unit trace-free symmetric operator supported on $L$, and choose an oriented orthonormal eigenbasis $(E_i)_{i=1}^3$ of $L$
with corresponding eigenvalues $\lambda_i$. Write $\lambda=(\lambda_1,\lambda_2,\lambda_3)^{\mathsf T}$. Viewing self-adjoint operators as elements of the symmetric tensor square of the space of two-forms, we differentiate \eqref{a:bracket} to obtain
\begin{equation}\label{a:linear}
 \mathrm D Q(Z)=Z\otimes I+I\otimes Z+\sum_{i=1}^3\lambda_i\ad_{E_i}\otimes\ad_{E_i},
\end{equation}
and to compute the spectrum on each invariant subspace we use the orthogonal decomposition
$\Lambda^2\mathbb R^n=L\oplus D_0\oplus Y_0$,
where $D_0=L_-\oplus\Lambda^2P^\perp$ and $Y_0=P\wedge P^\perp$.
Choose the orientation of $L$ so that the operators $J_i=\sqrt2 E_i$ on $P$ satisfy
$J_iJ_j=-\delta_{ij}\id+\sum_l\epsilon_{ijl}J_l$.
Indeed, in the basis $1,\mathrm i,\mathrm j,\mathrm k$, left multiplication by the three imaginary quaternionic units satisfies these relations. Right multiplication by the same units spans the other summand and commutes with left multiplication.
Orientation-preserving orthogonal transformations of $L$ preserve these relations.
Identifying $L$ with oriented Euclidean three-space via the basis $(E_i)$, we see that $\ad_{E_i}$ acts as $\sqrt2\,e_i\times$ on $L$, as zero on $D_0$,
and as $J_i/\sqrt2$ on each copy of $P$ in $Y_0$.

Let $\odot$ denote the symmetric tensor product. By \eqref{a:linear}, $\mathrm D Q(Z)$ vanishes on $\mathrm{Sym}^2D_0$ and $D_0\odot Y_0$,
has eigenvalues $\lambda_i$ on $L\odot D_0$, and has operator norm on $\mathrm{Sym}^2Y_0$ at most
$\sum_i|\lambda_i|/2=\max_i|\lambda_i|\le 2\gamma/3$.
Here we used the fact that the three eigenvalues sum to zero, so $\lambda_i^2\le2(1-\lambda_i^2)$.

On $L\odot Y_0$, fix a copy of $P$ in $Y_0$ and write the component corresponding to $E_i$ as $J_iv_i$.
For distinct $i,j,k$ we have $\epsilon_{kij}J_kJ_i=J_j$, so the matrix of $\mathrm D Q(Z)$ acting on $(v_1,v_2,v_3)$ is
\begin{equation}\label{a:Clambda}
 C_\lambda=\begin{pmatrix}
 \lambda_1&\lambda_3&\lambda_2\\
 \lambda_3&\lambda_2&\lambda_1\\
 \lambda_2&\lambda_1&\lambda_3
 \end{pmatrix}.
\end{equation}
Since the row sums and the trace vanish and $\tr C_\lambda^2=3$, the eigenvalues of this matrix are precisely $0,\pm\gamma$.

Finally, consider $\mathrm{Sym}^2L$. By Hamilton's four-dimensional block formula
\cite{Hamilton}, the reaction term in our time normalization is $Z^2+2\operatorname{adj}Z$.
Thus the differential is $2C_\lambda$ on the diagonal subspace and acts on the off-diagonal $ij$ direction by
$\lambda_i+\lambda_j-2\lambda_k=-3\lambda_k$.
Extending $\id_L$ by zero on $L^\perp$, we have $\mathrm D Q(Z)[\id_L]=0$. Also, $Q(Z)$ is trace-free.
Moreover, $\Phi(Z)=\lambda^{\mathsf T}C_\lambda\lambda$, so $|\Phi(Z)|\le\gamma$.

We now apply this spectral calculation first to a single self-dual block and then to both blocks jointly.
The joint estimate retains the squared norm of the mixed component, which is essential for averaging in dimension five.

\begin{lem}\label{a:four}
Let $v$ be the maximum of $\N{W_+}$ over all oriented four-planes. If $0<\kappa_0\le c/\gamma$, then
\begin{equation}\label{a:single}
 \kappa_0v\le\max\{(1+2v^2)/3,(1-3v^2)/2\}.
\end{equation}
For any four-plane, choose the orientation so that $a_1=\N{W_+}\ge a_2=\N{W_-}$ and set $R_P=a_1^2+a_2^2$.
Let $e_P$ denote the squared norm of the orthogonal projection of $U$ onto $(L_+\oplus L_-)\odot Y_0$, counting both a block and its transpose. Then
\begin{equation}\label{a:joint}
 \kappa_0(a_1+a_2)\le\tfrac23+\tfrac13R_P-\tfrac16 e_P,\qquad
 \kappa_0(2a_1+a_2)\le1+a_1^2.
\end{equation}
\end{lem}
\begin{proof}
If $v=0$, \eqref{a:single} is immediate. Suppose $v>0$. By compactness, choose an oriented four-plane attaining $v$
and set $Z=W_+/v$ and $H=U-vZ$. The compression of $H$ to $L$ is scalar, so $H\perp Q(Z)$.
For all $g\in O(n)$ we have $\ip U{gZ}\le v=\ip UZ$.
Differentiating at the identity shows that $U$ is orthogonal to the tangent space of the orbit $O(n)\cdot Z$ at its base point, and hence so is $H$.
In one summand of $Y_0$, let the mixed two-form $B$ correspond to $b\in P$.
Then $[\ad_B,Z]E_i=\lambda_i[B,E_i]$ corresponds to $-\lambda_iJ_ib/\sqrt2$.
Thus, if the corresponding mixed components of $H$ are $J_iv_i$, orthogonality to these tangent vectors for every $b\in P$ forces $\sum_i\lambda_i v_i=0$.
By \eqref{a:Clambda}, the orthogonal compression of $C_\lambda$ to $\lambda^\perp$ still has $(1,1,1)$ in its kernel.
Its other eigenvalue is the trace of the compression, namely $-\lambda^{\mathsf T}C_\lambda\lambda=-\Phi(Z)$.

Set $\nu=\Phi(Z)/\gamma$. Pair \eqref{a:station} with $Z$ and apply
\eqref{a:polar} and the block bounds above to obtain
\[
 \kappa_0v\le\frac{cv}{\gamma}
 =\nu v^2+\frac1{2\gamma}\ip{\mathrm D Q(Z)[H]}H
 \le \nu v^2+\tfrac12\max\{2/3,-\nu\}(1-v^2).
\]
The right-hand side is convex in $\nu$, so its maximum on $[-1,1]$ occurs at an endpoint. The two endpoint values are precisely the bounds in \eqref{a:single}.

To prove \eqref{a:joint}, we consider the two trace-free blocks on the same four-plane simultaneously.
For an arbitrary four-plane with the orientation chosen as in the lemma, write $U=a_1Z_++a_2Z_-+H$, where $Z_\pm$ are the unit directions of the respective trace-free blocks.
If a block vanishes, choose any unit trace-free direction in that block. The two blocks have zero product, and $L_+$ and $L_-$ commute.
For $0\le s\le1$, test \eqref{a:station} against $Z=Z_++s Z_-$.
Since $Q(Z_\pm)$ are trace-free, the terms linear in $H$ vanish in the expansion. We are left with
\[
 c(a_1+s a_2)\le\gamma(a_1^2+s a_2^2)+\tfrac12\ip{\mathrm D Q(Z)[H]}H .
\]
On unit vectors in $L_+\odot Y_0$ and $L_-\odot Y_0$, the quadratic form of $\mathrm D Q(Z)/\gamma$ is bounded above by $1$ and $s$, respectively,
since the differential from the other summand vanishes. On $L_+\odot L_-$ only operator multiplication on the two sides remains,
and on $\mathrm{Sym}^2Y_0$ only the bracket actions on the two sides remain. In both cases the upper bound is $2(1+s)/3$.
On $L_\pm\odot\Lambda^2P^\perp$ only one-sided operator multiplication remains, with upper bounds $2/3,2s/3$, respectively.
The differential annihilates all remaining components of $H$, including the two scalar directions.
For $s=1$, the bound on the mixed component is $1$, which is $1/3$ below the uniform bound $4/3$ available for the other components.
For $s=1/2$, the uniform bound is $1$. Substituting these bounds in turn and using $\N H^2=1-R_P$ proves \eqref{a:joint}.
\end{proof}

Take $\kappa_0=1.0092$. Since $54\kappa_0^2<55$, we have
$\kappa_0<\theta_{12}/\gamma\le c/\gamma$.
Set $a=0.48691<0.487$ and $b=0.252$.
On $v\in[a,1]$, the first branch of \eqref{a:single} minus $\kappa_0v$ is convex
and negative at both endpoints ($2a^2-3\kappa_0a+1=-0.0000060198$). The second branch minus $\kappa_0v$ is decreasing and negative at the left endpoint. Hence $v<a$.
By \eqref{a:joint}, $a_2\le\min(a_1,g(a_1))$, where $g(t)=(1+t^2)/\kappa_0-2t$.

We use the next inequality twice, first to bound the sum of the squared block norms and then to estimate the average in the next subsection. Every nondecreasing convex function $\psi$ on $[0,a]$ satisfies
\begin{equation}\label{a:convex-pair}
 \psi(a_1)+\psi(a_2)\le\max\{2\psi(0.38),\,\psi(a)+\psi(b)\}.
\end{equation}
Indeed, if $a_1\le0.38$, the claim follows from monotonicity. Otherwise, observe that $g$ is decreasing and convex on $[0.38,a]$,
with $0<g(a)<b$ and $g(0.38)<0.38$. The function $\psi(t)+\psi(g(t))$ is convex on this interval, so it attains its maximum at an endpoint.
In particular, for $\psi(t)=t^2$ we have $R_P\le\max\{2(0.38)^2,a^2+b^2\}<0.301$. This completes the projection estimates in \eqref{a:basic-bounds}.

\subsection{Averaging in a five-dimensional subspace and the dimension of the support}

By \eqref{a:momentdef}, $v\in\ker M$ if and only if the tensor obtained by inserting $v$ in the first slot of $U$ vanishes.
By the curvature symmetries, the same holds for each of the other three slots. Thus the smallest subspace $V$ supporting $U$ and its dimension $r$ are determined by
\begin{equation}\label{a:support}
 \ip{Mv}v=\tfrac12\sum_{i,j,k}U_{vijk}^2,\qquad
 V=(\ker M)^\perp,\qquad r=\dim V .
\end{equation}

\begin{lem}\label{a:five}
Every five-plane $E$ satisfies $\N{\Pi_E U}^2<0.9997$. In particular, $r\ge6$.
\end{lem}
\begin{proof}
In \eqref{a:convex-pair}, take the nondecreasing convex function $\psi(t)=t(t-b)_+$. Since $t^2-bt\le\psi(t)$,
$2\psi(0.38)=0.09728<a(a-b)$, and $\psi(b)=0$, we obtain
\begin{equation}\label{a:affine}
 R_P\le a^2-ab+b(a_1+a_2).
\end{equation}
We use the first inequality in \eqref{a:joint} to eliminate $a_1+a_2$ from the right-hand side of \eqref{a:affine}. The result is
\begin{equation}\label{a:local}
 \left(1-\frac b{3\kappa_0}\right)R_P+\frac b{6\kappa_0}e_P
 \le a^2-ab+\frac{2b}{3\kappa_0}=:C .
\end{equation}

Fix a five-dimensional subspace $E$ and set $W=\Pi_E U$ and $A_E=\N W^2$.
Choose $v$ uniformly on the unit sphere of $E$ and set $P=E\cap v^\perp$.
Since the ranges of the two projections are nested, $R_P=\N{\Pi_P W}^2$.
In an orthonormal basis of $E$, the Jacobi operator of $W$ in the
direction $v$ has entries $J_{ij}=W_{vivj}$. Set $j=\N J_{\rm F}^2$
and $m_v=\frac12\sum_{i,l,t}W_{vilt}^2$, with all indices ranging over this basis.
The matrix $J$ is symmetric and trace-free and annihilates $v$. In the block decomposition relative to $\Lambda^2P\oplus(v\wedge P)$,
the lower right block has squared Hilbert--Schmidt norm $j$, and the
squared norms of the two off-diagonal blocks sum to $e_W(v)=2(m_v-j)$.
The upper left block has Ricci tensor $-J$ and zero scalar curvature.
In dimension four its trace-free Ricci component has squared norm $j/2$,
as follows by summing the squares of the sectional curvatures
$-(J_{ii}+J_{ll})/2$ on the coordinate planes in an eigenbasis of $J$ on $P$. Thus
\begin{equation}\label{a:split}
 A_E=R_P+e_W(v)+\tfrac32j .
\end{equation}

To average \eqref{a:local}, we also need to compare $e_P$ with $e_W(v)$.
The compression of $U$ to $\Lambda^2 E$ differs from $W$ by an operator of Ricci type whose $vi,lt$ component is
$\delta_{it}B_{vl}-\delta_{il}B_{vt}$, where $i,l,t$ index an orthonormal basis of $P$ and $B$ is symmetric.
The contraction of this expression with $W_{vilt}$ vanishes. Indeed, including $i=v$ does not change the sum, and both traces vanish by the Ricci condition on $W$.
Thus $W$ and the operator of Ricci type remain orthogonal on these two off-diagonal blocks. The contributions from directions in $P^\perp$ orthogonal to $v$ are nonnegative, so $e_P\ge e_W(v)$.

By spherical symmetry,
$\mathbb E v_i v_j=\delta_{ij}/5$ and
$\mathbb E v_i v_jv_lv_t=(\delta_{ij}\delta_{lt}+\delta_{il}\delta_{jt}+\delta_{it}\delta_{jl})/35$.
These identities follow directly from coordinate reflections and rotations. Moments in which any index occurs an odd number of times vanish. A rotation by $45^\circ$ in the first two coordinates gives
$\mathbb E v_1^4=3\mathbb E v_1^2v_2^2$, and we then use $\N v^4=1$. It follows that
\begin{equation}\label{a:averages}
 \mathbb E m_v=2A_E/5,\qquad
 \mathbb E j=(0+4A_E+2A_E)/35=6A_E/35.
\end{equation}
Of the three terms in $\mathbb E j$, the first vanishes because the Ricci contraction is zero, and the second is the sum of the squares of the components of $W$.
The third, a cross term, equals $2A_E$. To see this, square the identity
$W_{aibj}-W_{biaj}=W_{abij}$ and sum over all indices. The squares of the entries of each of the three tensors sum to $4A_E$.
Combining \eqref{a:split} with \eqref{a:averages}, we find
$\mathbb E e_W(v)=16A_E/35$ and $\mathbb E R_P=2A_E/7$.
Now take expectations in \eqref{a:local} and use $e_P\ge e_W(v)$. Substituting these values, we obtain
\[
 \left(\frac27-\frac{2b}{105\kappa_0}\right)A_E\le C,\qquad
 A_E\le\frac{105\kappa_0(a^2-ab)+70b}{30\kappa_0-2b}
  <0.9997 .
\]
The last step is equivalent to $30\kappa_0-72b-105\kappa_0a(a-b)>0.0003(30\kappa_0-2b)$, which follows by substituting the constants.
If $r\le5$ in \eqref{a:support}, we can choose a five-dimensional subspace $E$ containing $V$. Then $W=U$, so $A_E=1$, a contradiction.
\end{proof}

\section{A spectral gap on symmetric matrices and four-index estimates}\label{a:symmetric}

We study the operator $A$ in \eqref{a:Tdef} on symmetric matrices over the original space $\mathbb R^n$.
Suppose $AH=tH$, where $t\ne0$ and $\N H_{\rm F}=1$. Since $A$ is self-adjoint and $A(\id)=0$, $H$ is trace-free.
In an orthonormal eigenbasis of $H$, pairing $AH=tH$ with $H$ gives
\begin{equation}\label{a:diag}
 H=\operatorname{diag}(h_i),\quad \sum h_i=0,\quad \sum h_i^2=1,\quad
 a_{ij}=U_{ijij},\quad t=2\sum_{i<j}a_{ij}h_ih_j .
\end{equation}
Write $h=(h_i)$ and $x=t/c$. Let $U_{\rm off}$ be the off-diagonal part of $U$ in the induced basis of two-forms. Set
\begin{equation}\label{a:energy}
 E_h=\sum_{i<j}(h_i-h_j)^2a_{ij}^2,\qquad
 \N{U_{\rm off}}^2=1-\sum_{i<j}a_{ij}^2 .
\end{equation}
For four distinct indices, consider the unit vector $\zeta=(e_i+e_j-e_k-e_l)/2$, which we call a four-index direction.
In a sum over $\zeta$, the pairs $ij,kl$ refer to its positive and negative entries, respectively.
Count each direction once, choosing the sign so that $\ip h\zeta\ge0$. Write $u_\zeta=\ip h\zeta^2$ and $\Delta=\max_\zeta u_\zeta$.
The maximum is attained by the two largest and two smallest entries of $h$, so $0<\Delta\le1$ and $|h_i-h_j|\le2\sqrt\Delta$.
We first derive a constraint on $t$ and $\Delta$ from the critical point equation and then examine the product structure in the equality case.

\subsection{A weighted contraction of the critical point equation}

In the frame chosen in \eqref{a:diag}, multiply $Q(U)_{ijij}=cU_{ijij}$ by $h_i h_j$ and sum.
The first two terms of $Q(U)$ contribute $\tfrac12\sum h_i h_j U_{ijkl}^2$ and $\N{AH}_{\rm F}^2=t^2$, respectively.
In the third term, use the first Bianchi identity $U_{ikjl}-U_{jkil}=U_{ijkl}$ to write the product as a difference of sums of squares.
Averaging over interchanges within each pair of indices and between the two pairs gives
\begin{equation}\label{a:coef}
\begin{aligned}
 t^2-ct&=\sum h_i(h_k-h_j)U_{ijkl}^2
 =\sum_{i<j,\,k<l} C_{ij,kl} U_{ijkl}^2,\\
 C_{ij,kl}
 &=\tfrac12\big((h_i-h_j)^2+(h_k-h_l)^2-(h_i+h_j-h_k-h_l)^2\big).
\end{aligned}
\end{equation}
We will use the same contraction in \eqref{bw:retained} without assuming
that $Q(U)=cU$ or $AH=tH$.
Since $(h_i-h_j)^2\le 2$, we have $C_{ij,kl}\le2$, hence $t^2-ct\le2$.
This already rules out $t\le-0.8c$, since the left-hand side would then be at least $1.44(1.236)^2>2$.

We now group the terms according to the number of indices common to the two pairs. This grouping and the Bianchi constraint for four distinct indices
also appear in Li--Petersen \cite{LiPetersen}.
For the reader's convenience, we explain how these observations lead to a lower bound in terms of $\Delta$ for the weighted average of the coefficients in \eqref{a:coef} in each group.
A diagonal term has coefficient $(h_i-h_j)^2$.
If the pairs have exactly one index in common, let $a$ be the entry at that index and $b,d$ the other two entries.
The coefficient is then $(a-b)(a-d)\ge-(b-d)^2/4\ge-\min(\Delta,1/2)$.
For four distinct indices, denote the three pairings of the quadruple by $\zeta_1,\zeta_2,\zeta_3$ and the corresponding curvature components by $U_1,U_2,U_3$.
Set $S_0=\sum_jU_j^2$. We need only consider $S_0>0$, in which case we set $p_j=U_j^2/S_0$.
By \eqref{a:coef}, the three coefficients are $\sum_i u_{\zeta_i}-3u_{\zeta_j}$,
so their average with weights $p_j$ is $\sum_j(1-3p_j)u_{\zeta_j}$.
By the first Bianchi identity, the three components sum to zero after a choice of signs. In particular, $U_j^2\le2(S_0-U_j^2)$, or equivalently $p_j\le2/3$.
It follows that $\sum_j(3p_j-1)_+\le1$. Indeed, if only one term is positive, use $p_j\le2/3$.
If two terms are positive, the corresponding two $p_j$ sum to at most one. Thus the average coefficient in each group is at least $-\Delta$. By \eqref{a:energy},
\begin{equation}\label{a:basecost}
 t^2-ct\ge E_h-\Delta \N{U_{\rm off}}^2 .
\end{equation}

In Section~\ref{c:section} we shall also need to track the four-index directions with large weights separately. Take $0<\delta\le\Delta$
and assume that either $\delta=\Delta$ or $\delta\ge1/2$. Write $\mathcal I_\delta=\{\zeta:u_\zeta>\delta\}$ and define
\begin{equation}\label{a:weights}
 W_{ij}=1+(h_i-h_j)^2/\delta,\qquad
 K_\delta=4\sum_{i<j}h_i^2h_j^2/W_{ij}.
\end{equation}
These assumptions ensure that the coefficient is at least $-\delta$ when the pairs have exactly one index in common. For the four-index directions, truncate $u_{\zeta_j}$ at $\delta$.
For the truncated weights, the same lower bound $-\delta$ holds. Since $(3p_j-1)_+\le1.5p_j$, the shortfall of the original weighted average below $-\delta$, multiplied by $2S_0$, is at most
$3\sum_{j:\,\zeta_j\in\mathcal I_\delta}(u_{\zeta_j}-\delta)U_j^2$, where the factor of two accounts for the two mutually transposed entries.
We thus refine \eqref{a:basecost} to
\begin{equation}\label{a:cost}
 t(c-t)+\delta\sum_{i<j}W_{ij}a_{ij}^2
 \le\delta+3\sum_{\zeta\in\mathcal I_\delta}(u_\zeta-\delta)U_{ij,kl}^2 .
\end{equation}

\subsection{Four-index directions and the weighted Cauchy--Schwarz inequality}

Applying the weighted Cauchy--Schwarz inequality in \eqref{a:diag}, we find $t^2\le K_\delta\sum_{i<j}W_{ij}a_{ij}^2$.
An upper bound for $K_\delta$ thus leads to a lower bound for the left-hand side of \eqref{a:cost}.
The following estimate uses only the four indices at which $u_\zeta$ attains its maximum and their interactions with the remaining indices.

\begin{lem}\label{a:kd}
If $0.59\le\rho=\delta/\Delta\le1$, then
\[
 K_\delta\le2-0.8\Delta-0.2\Delta^2-\frac{\Delta^2(\Delta-\delta)}{2(\Delta+\delta)}
 -0.64(\Delta-\delta)(1-\Delta)-\varepsilon(1-\Delta)^2 .
\]
Here we may always take $\varepsilon=0$. If $n=12$, $\Delta\ge0.59$, and
$\delta\ge\min(5/8,\Delta)$, we may take $\varepsilon=1/16$.
\end{lem}
\begin{proof}
Set $x_i=h_i/\sqrt\Delta$ and choose a quadruple $I$ attaining $u_\zeta=\Delta$.
Denote the four corresponding $x_i$ by $a,b,-d,-e$ in order, with the first two positions corresponding to the positive signs of $\zeta$. Thus $a+b+d+e=2$.
Set $E_0=\sum_{u=a,b,d,e}(u-1/2)^2$, counting equal values with multiplicity. Then $\sum_I x_i^2=1+E_0$.
By \eqref{a:weights} and $\sum h_i^2=1$,
\begin{equation}\label{a:complement}
 \frac{2-K_\delta}{\Delta^2}
 =2\sum_i x_i^4+
 4\sum_{i<j}x_i^2x_j^2\frac{(x_i-x_j)^2}{\rho+(x_i-x_j)^2}.
\end{equation}
Every term on the right-hand side of \eqref{a:complement} is nonnegative. We first estimate the fourth powers in $I$ and the four cross terms between the two groups.
Consider the four choices $u\in(a,b),v\in(d,e)$, where the parentheses denote lists and we count repetitions. For each choice set $s=u+v$, $y=u-v$, and $D_0=s^2+y^2$.
Define $G(z)=z^3/(4(\rho+z))$ and $F_\rho(s)=s^4/8+G(s^2)$. With $u,v=(s\pm y)/2$, we have
\begin{equation}\label{a:pairlower}
\begin{aligned}
 u^4+v^4+4u^2v^2\frac{s^2}{\rho+s^2}
 &\ge \frac{D_0^2}{8}+G(s^2)+\frac{\rho s^2y^2}{2(\rho+s^2)}\\
 &\ge F_\rho(1)+F_\rho'(1)(s-1)+\tfrac5{16}\big((s-1)^2+y^2\big).
\end{aligned}
\end{equation}
The first step only drops $s^2y^4/(4(\rho+s^2))$. For $z\ge0$ we have
$G''(z)=(1-\rho^3/(\rho+z)^3)/2\ge0$, and $G'(1)=(3\rho+2)/(4(1+\rho)^2)\ge5/16$.
Using the tangent line to $G$ at $1$, we see that the difference between the two sides in the second step is at least
\[
 \frac{(D_0-1)^2}{8}+\frac{(s-1)^2}{4}
 +\left(\frac{\rho s^2}{2(\rho+s^2)}-\frac1{16}\right)y^2 .
\]
If $s^2\ge1/6$, the expression in parentheses is nonnegative since $\rho\ge1/2$.
Otherwise $|s|<3/7$, the second term is greater than $4/49$, and the other two terms sum to at least
$(D_0-1)^2/8-D_0/16\ge-9/128$.
Sum \eqref{a:pairlower} over the four pairings. Each fourth power occurs exactly twice, the linear terms sum to zero,
and the sum of $(s-1)^2+y^2$ is $4E_0$. Hence this contribution is at least
$4F_\rho(1)+5E_0/4=1+(\Delta-\delta)/(2(\Delta+\delta))+5E_0/4$.

Of the remaining terms, we need only retain the fourth power for each $k\notin I$ and its cross terms with the four indices in $I$.
Write $v=x_k^2$, $b_0=\sum_I x_i$, and $\Lambda=0.8+0.64(1-\rho)$.
Substituting $X=x_i(x_i-x_k)$ and $Y=\rho+(x_i-x_k)^2$ into $X^2/Y\ge 2X/5-Y/25$ gives
\begin{equation}\label{a:outer}
 \begin{aligned}
 2v^2+4v\sum_{i\in I}\frac{x_i^2(x_i-x_k)^2}{\rho+(x_i-x_k)^2}
 &\ge\Lambda v+1.36v^2+1.44vE_0-1.28vx_k b_0\\
 &\ge\Lambda v .
 \end{aligned}
\end{equation}
In the last step we used $|b_0|\le2\sqrt{E_0}$ and $1.36\cdot1.44>1.28^2$.
Write $Q=\sum_{k\notin I}x_k^2,\ R=\sum_{k\notin I}x_k^4$, and
$D=Q+E_0=(1-\Delta)/\Delta$.
Since $5/4>\Lambda$, the right-hand side of \eqref{a:complement} is at least $4F_\rho(1)+\Lambda D$.
Multiplying by $\Delta^2$ proves the claim with $\varepsilon=0$.

When $n=12$, exactly eight indices lie outside $I$. Retaining the remainder terms for these indices in \eqref{a:outer} improves the estimate.
Under the additional hypotheses of the lemma, $5/4-\Lambda\ge5D/8$.
Indeed, if $\rho=1$, then $D<0.7$. Otherwise, $\delta\ge5/8$, so $D\le1.6\rho-1$,
and substitution of the expression for $\Lambda$ proves the inequality in each case. Retaining the remainder terms in the first line of \eqref{a:outer}
and using $\sum_{k\notin I}|x_k|^3\le\sqrt{QR}$, we can increase the original lower bound by
\[
 1.36R+(5D/8+1.44Q)E_0-2.56\sqrt{QE_0R}
 \ge R/2+DE_0/8\ge D^2/16 .
\]
Here we first used $2.56\sqrt{QE_0R}\le0.86R+1.92QE_0$ and $Q\le D$.
Since exactly eight indices lie outside $I$, we have $R\ge Q^2/8$. Together with $Q^2+2DE_0=D^2+E_0^2$ this proves the last inequality.
Multiplying the resulting $D^2/16$ by $\Delta^2$ proves the desired improvement.
\end{proof}

\subsection{Positive eigenvalues and product directions}

\begin{lem}\label{a:gap}
Every eigenvalue $t$ of $A$ satisfies $t/c>-0.8$.
For $t>0$, the ratio $x=t/c$ and the value of $\Delta$ associated with any unit eigenvector $H$ for $t$ also satisfy
\begin{equation}\label{a:disp}
 0<x<\frac n{n-1},\qquad
 \Delta\ge \frac{c^2x}{1+(1-1/n)x}.
\end{equation}
\end{lem}
\begin{proof}
We have already obtained the lower bound for negative eigenvalues from \eqref{a:coef}. Suppose now that $t>0$ and write $L=n\theta_n/(n-1)$.
Let $V_H$ be the Weyl projection of the diagonal curvature operator
with eigenvalue $h_i h_j$ on $e_i\wedge e_j$.
We use the projection identity of Huisken \cite{Huisken}, also given by Catino \cite{Catino}.
With the normalization $\N H_{\rm F}=1$, the identity reads
\begin{equation}\label{a:Vnorm}
 \N{V_H}^2=\tfrac12(1-\sum h_i^4)-\frac1{2n(n-1)}
 -\frac{\sum h_i^4-1/n}{n-2}.
\end{equation}
For the fourth moment we use the symmetric quartic of Goel, Kuhlmann,
and Reznick \cite[Proposition~2.5]{GKR}, which is nonnegative.
Under the constraints in \eqref{a:diag}, the quartic takes the form
\[
 pq\sum_{i<j}(h_i-h_j)^4-\left(\sum_{i<j}(h_i-h_j)^2\right)^2
   =pq\left(n\sum_i h_i^4+3\right)-n^2\ge0 .
\]
Equality holds when the $h_i$ take only two values with multiplicities $p,q$, respectively. Hence
\begin{equation}\label{a:fourth-min}
 \min_{\sum h_i=0,\ \sum h_i^2=1}\sum_i h_i^4=\frac n{pq}-\frac3n .
\end{equation}
Pycke \cite[proof of Theorem~1]{Pycke} had already obtained the sharp
bound and this multiplicity condition in his study of the extrema of
the sample kurtosis $n\sum_i h_i^4$.

For completeness, we show directly that at most two distinct values can occur at equality.
If three entries are distinct, fix their sum $s$ and their sum of squares and vary them along the resulting circle.
By Newton's identities, the sum of their fourth powers minus $4s/3$ times the sum of their cubes is constant.
At the chosen triple the sum of the cubes has nonzero derivative along the circle, since the Vandermonde determinant with rows $1,h,h^2$ evaluated at these entries is nonzero.
Minimality forces $s=0$. Thus every triple of distinct entries sums to zero, and there are at most three distinct values.

If there are exactly three values, at least one is repeated. Vary one entry of each value as above. Since $s=0$, the sum of the fourth powers is constant along the circle.
The three cyclic differences form a tangent vector to the circle with all three coordinates nonzero. A sufficiently small nonzero displacement along the circle preserves minimality
but produces three distinct values in addition to the unchanged repeated value, a contradiction.
Equality therefore requires exactly two distinct values. If their multiplicities are $j,n-j$, the equality condition for the quartic above is $j(n-j)=pq$,
so the multiplicities are $p,q$.
By \eqref{a:fourth-min} and \eqref{a:Vnorm}, $4\N{V_H}^2\le n^2\theta_n^2/(n-1)^2=L^2$.
Since $V_H$ is diagonal, only the diagonal part of $U$ contributes to the pairing, so $t=2\ip U{V_H}\le L\sqrt{1-\N{U_{\rm off}}^2}$.
If $t=L$, then $U$ is a positive multiple of $V_H$ and $H$ has two eigenvalues of multiplicities $p,q$.
Use these two eigenspaces as the tangent spaces of the factors of the
balanced product with curvature operator $P_*$. The sectional curvatures
of $V_H$ on the coordinate planes fall into three classes, one for each
factor and one for mixed planes. The three values satisfy the same two
independent row-sum conditions as those of $W_*$, since both operators
have zero Ricci contraction.
Thus $V_H$ is proportional to $W_*$. Since $H$ is scalar on each factor
and $\sum_{j\ne i}(P_*)_{ijij}=1$ for every $i$, we have
\[
 2\ip{W_*}{V_H}=\sum_i h_i^2-\frac{\sum_{i\ne j}h_ih_j}{n-1}
 =\frac n{n-1}>0 .
\]
This shows that $V_H$ and $W_*$ point in the same direction, so $U$ must lie in the excluded orbit of the balanced product. Hence $t<L$.

Since the Ricci contraction vanishes, $\sum_{i<j}a_{ij}(h_i-h_j)^2=-t$. Also, $\sum_{i<j}(h_i-h_j)^2=n$,
so \eqref{a:energy} and the Cauchy--Schwarz inequality give $E_h\ge t^2/n$. By \eqref{a:basecost},
\[
 \Delta(1-(t/L)^2)\ge ct-(1-1/n)t^2
 =c^2x\big(1-(1-1/n)x\big).
\]
Since $c\ge\theta_n$, we have $(1-1/n)x\le t/L<1$. Replacing $t/L$ on the left by $(1-1/n)x$ can only increase the left-hand side.
After canceling the positive factor $1-(1-1/n)x$ on both sides, we arrive at \eqref{a:disp}.

\end{proof}

\section{Rotation energy and the spectrum on two-forms}\label{a:rotation}

We combine variations along the $O(n)$ orbit with the critical point equation. We first use the Lie bracket to bound individual eigenvalues and the maximum sectional curvature,
then compare the second and fourth moments of the rotation orbit to complete the lower bounds in Proposition~\ref{a:bounds}.

\subsection{Individual eigenvalue estimates and the maximum sectional curvature}

Fix a unit eigenform $B=B_d$ and write $w=w_d$. By \eqref{a:station}, the total antisymmetry of $b_{abd}$, and
$2|w_aw_b|\le w_a^2+w_b^2$, we obtain
\begin{equation}\label{a:root-row}
 |cw-w^2|=\left|\sum_{a<b}w_aw_b b_{abd}^2\right|
 \le\tfrac12\sum_{a\ne d}w_a^2\N{[B,B_a]}^2
 \le\tfrac12(1-w^2)(1+\eta),\quad
 \eta=\min\{1,\N{B\wedge B}\}.
\end{equation}
To verify the last inequality, write $B$ in orthogonal normal form $\sum_i \sigma_i e_{2i-1}\wedge e_{2i}$,
where $\sigma_1\ge\sigma_2\ge\cdots\ge0$ and $\sum_i\sigma_i^2=1$.
The sharp uniform bound for the commutator appears in Bourguignon and
Lawson \cite[Lemma~2.30]{BL1981}. More precisely, by the spectral formula
for the adjoint action, $\N{\ad_B}_{\rm op}=\sigma_1+\sigma_2$
\cite{BI2005}. In terms of the exterior product, we have
\begin{equation}\label{a:ad-bound}
 \N{\ad_B}_{\rm op}^2\le(\sigma_1+\sigma_2)^2
 \le1+2\sigma_1\sigma_2\le1+\min\{1,\N{B\wedge B}\}\le2 ,
\end{equation}
where $\N{B\wedge B}^2=4\sum_{i<j}\sigma_i^2\sigma_j^2$.
In particular, \eqref{a:root-row} implies $cw\le1$. If $|w|=1$, then $cw=1$, contradicting $c>1$.

For any two-form $B$, the trace formula for Hamilton's $\#$-product
\cite{BW2008,Jaeger} and the critical point equation \eqref{a:station} give
\begin{equation}\label{a:row}
 \ip{J_B U J_B^*}U=2\ip{U^\#B}B=2\big(c\ip{UB}B-\N{UB}^2\big),
 \qquad J_B=\ad_B .
\end{equation}

Let $\kappa$ be the maximum sectional curvature of $U$. Then $\kappa>0$.
Otherwise, since $\tr U=0$, the sectional curvatures of all coordinate planes in every orthonormal frame would vanish.
By polarization and the first Bianchi identity, we would have $U=0$, a contradiction.

Choose an orthonormal frame in which the plane represented by $e_{12}=e_1\wedge e_2$ attains $\kappa$. Vary each basis vector separately.
At the maximum both first derivatives vanish, so $U_{12,1j}=U_{12,2j}=0$ for $j>2$. Set $E=\sum_{2<i<j}U_{12,ij}^2$.
The operator $J=\ad_{e_{12}}$ acts isometrically on the subspace spanned by $e_{1j},e_{2j}$ for $j>2$ and vanishes on its orthogonal complement.
Let $R$ denote orthogonal projection onto this subspace. By \eqref{a:row},
\[
 2\ip{U^\#e_{12}}{e_{12}}=\ip{J(RUR)J^*}{RUR}
 \le\N{RUR}^2\le 1-\kappa^2-2E .
\]
Combining this with $\N{Ue_{12}}^2=\kappa^2+E$, we obtain
$c\kappa\le \kappa^2+E+(1-\kappa^2-2E)/2$. The function $2c_0s-1-s^2$ is strictly increasing on $[0,1]$,
and $\kappa\le1$. Since $2c_0(0.51)>1+0.51^2$, we conclude that $\kappa<0.51$.

\subsection{The fourth moment of the rotation orbit}

\begin{lem}\label{a:rot}
Every unit two-form $B$ satisfies
\begin{equation}\label{a:rotbound}
 8(\N{UB}^2-c\ip{UB}B)\le D_B:=\N{[J_B,U]}^2<19/4.
\end{equation}
If $B$ is simple, then $D_B\le3$.
\end{lem}
\begin{proof}
We first derive the lower bound for $D_B$ from the critical point equation.
Set $C=\ip{J_B U J_B^*}U=\ip{J_B U}{U J_B}$. Since $J_B$ is skew-symmetric and $U$ is self-adjoint,
$\N{J_BU}=\N{UJ_B}$. By Cauchy--Schwarz, $D_B=2\N{J_B U}^2-2C\ge-4C$. The lower bound now follows from the expression for $C$ in \eqref{a:row}.

For the upper bound, consider the second variation of $\Phi$ on the unit sphere. Define a self-adjoint operator $P=c\id-\mathrm D Q(U)+c\,U\otimes U$ on $\W_n$.
Since $\mathrm D Q(U)[U]=2cU$, we have $PU=0$. On $U^\perp$ the Hessian of the restriction of $\Phi$ to the unit sphere is $-3P$,
so the maximality of $U$ implies $P\ge0$. To bound $P$ from above, take any unit vector $H$ in $U^\perp\cap\W_n$.
Set $X_\pm=(U\pm\sqrt3\,H)/2$. Then $\N{X_\pm}=1$.
Since $\Phi$ is odd and $U$ is a global maximizer, $\Phi(X_\pm)\ge-c$.
Expand by \eqref{a:polar} and take the average. The terms of odd degree in $H$ cancel, leaving
\[
 -c\le\frac{\Phi(X_+)+\Phi(X_-)}2
   =\frac{c+9\ip{Q(H)}U}{8}.
\]
Thus $\ip{Q(H)}U\ge-c$, so $\ip{\mathrm D Q(U)[H]}H=2\ip{Q(H)}U\ge-2c$.
Hence $\ip{PH}H\le3c$. Since $P$ is self-adjoint and $PU=0$, we conclude that
\begin{equation}\label{a:hessian}
 0\le P\le3c(\id-U\otimes U).
\end{equation}

To convert \eqref{a:hessian} into a moment estimate along the rotation orbit, fix a unit two-form $B$
and set $J=\ad_B$, so $\ad_J(X)=[J,X]$.
Write $Y=\ad_J U$, $Z=\ad_J^2 U$, and $D=D_B=\N Y^2$. Since $\ad_J$ is skew-adjoint, $\ip UZ=-D$.
By orthogonal equivariance, $e^{t\ad_J}U$ satisfies the same operator equation as in \eqref{a:station}.
Differentiating twice gives $\mathrm D Q(U)[Z]+2Q(Y)=cZ$, or equivalently $PZ=2Q(Y)-cD\,U$.
On the other hand, $\Phi(e^{t\ad_J}Y)$ is constant, so $\ip{Q(Y)}Z=0$.
Thus $\ip{PZ}Z=cD^2$. Applying \eqref{a:hessian} to the component orthogonal to the maximizer, we find
\begin{equation}\label{a:rotmoment}
 D^2\le3(\N Z^2-D^2),\qquad \N Z^2\ge\tfrac43D^2 .
\end{equation}
To complement \eqref{a:rotmoment}, we next bound the fourth moment of the rotation in terms of the second.
In the orthogonal normal form of $B$, we have $\sigma_1\ge\sigma_2\ge\cdots\ge0$ and $\sum_i\sigma_i^2=1$.
We write the eigenvalues of a skew-adjoint operator as $\mathrm i\alpha$ and call $\alpha$ the corresponding frequency.
Since $x\wedge y$ corresponds to $xy^{\mathsf T}-yx^{\mathsf T}$ and $B^{\mathsf T}=-B$,
\[
 J(x\wedge y)=[B,x\wedge y]=Bx\wedge y+x\wedge By .
\]
On the complexification, choose a unitary eigenbasis of $B$ with frequencies occurring in pairs $\pm\sigma_i$ and one additional zero in odd dimension.
The exterior products of pairs of distinct basis vectors form a unitary basis of the space of two-forms. The corresponding frequencies of $J$ are the pairwise sums of the original frequencies.
In an orthonormal frame in which $B$ is in normal form, take
$X=(e_1+\mathrm i e_2)\wedge(e_3+\mathrm i e_4)/2$ and $\bar X$
as a conjugate pair of basis vectors with frequencies $\pm p=\pm(\sigma_1+\sigma_2)$.
The remaining frequencies have absolute value at most $q=\sigma_1+\sigma_3$, where $p=q$ is allowed. In the unitary eigenbasis of $J$,
$\ad_J$ acts on the matrix entry corresponding to frequencies $\alpha,\beta$ by multiplication by $\mathrm i(\alpha-\beta)$.
Thus $D$ and $\N Z^2$ are the second and fourth moments, respectively, of the frequency differences, weighted by the squared moduli of the corresponding entries of $U$ in this basis.
Set $s=(p+q)^2$ and $t=4p^2$. Then $0\le s\le t\le8$.
Except for the two off-diagonal entries between the specified directions, all matrix entries have squared frequency differences at most $s$.

Let $E$ be the sum of the squared moduli of the two exceptional entries. Under the complex bilinear identification of operators with tensors, the corresponding matrix units are
$X\otimes X,\bar X\otimes\bar X$. For the orientation determined by the four-frame $e_1,e_2,e_3,e_4$,
direct expansion shows that $X$ is a complex self-dual two-form with zero complex bilinear inner product with itself.
Thus both tensors lie in the trace-free self-dual block on this four-plane. They are orthonormal for the Hermitian inner product,
so by the single-block bound in \eqref{a:basic-bounds}, $E<0.487^2$.
Applying $(\alpha-\beta)^4\le s(\alpha-\beta)^2$ to each nonexceptional term gives
\begin{equation}\label{a:freq}
 \N Z^2\le sD+(t-s)tE .
\end{equation}

If $B$ is simple, the frequencies of $J$ have absolute value at most one, so $\N Z^2\le4D$.
By \eqref{a:rotmoment}, $D\le3$.

For a general unit two-form $B$, we must include the contribution of the two exceptional entries in \eqref{a:freq}.
Suppose for contradiction that $D\ge19/4$ and set $\rho=tE/D\le4t(0.487)^2/19$.
By \eqref{a:rotmoment} and \eqref{a:freq},
\[
 19/3\le4D/3\le(1-\rho)s+\rho t .
\]
Set $v=(2,1,1),\,v'=(2,2,0)$. Then $s,t$ are the squared inner products of these two vectors with
$(\sigma_1,\sigma_2,\sigma_3)$, respectively.
Since $80(0.487)^2<19$, we have $\rho<t/20\le2/5$.
For $a,b>0$, since $\sum_{i=1}^3\sigma_i^2\le1$,
$as+bt$ is at most the largest eigenvalue of $avv^{\mathsf T}+bv'v'^{\mathsf T}$.
The Gram matrix of $\sqrt a\,v,\sqrt b\,v'$ shows that the two nonzero eigenvalues of this operator have sum $6a+8b$ and product $12ab$.
If $t\le70/9$, then $\rho<7/18$. Take $(a,b)=(11/18,7/18)$.
The two roots now have sum $61/9$ and product $77/27$. The corresponding monic quadratic has value $1/27>0$ at $19/3$,
which lies to the right of its axis of symmetry. Hence $(1-\rho)s+\rho t\le as+bt<19/3$.
If $t\ge70/9$, take $a=b=1$. Then $s+t\le7+\sqrt{37}<118/9$,
so $(1-\rho)s+\rho t\le3(s+t)/5-t/5<284/45<19/3$. In either case we reach a contradiction.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{a:bounds} (continued)]
Only the last two lower bounds remain. If $B$ is a unit eigenform with eigenvalue $-y<0$,
then \eqref{a:rotbound} of Lemma~\ref{a:rot} gives $8y(c+y)<19/4$. Since $8(0.37)(c_0+0.37)>19/4$, we have $y<0.37$.
If a unit simple two-form $E$ satisfies $\ip{UE}E=-b<0$, then $\N{UE}^2\ge b^2$, so $8b(c+b)\le3$.
Since $8(0.253)(c_0+0.253)>3$, we have $b<0.253$.
\end{proof}

\subsection{Traces of cubes and exterior products of two-forms}

We now restrict $U$ to the two-forms on its support $V$ defined in \eqref{a:support}. On $V$ the matrix $M$ is positive definite. The restriction preserves the norm, reaction term, and nonzero spectrum of $U$.
Whenever multiplicities are counted in the dimension of the support, we take $(B_i)$ to be an orthonormal eigenbasis of $\Lambda^2V$
and restrict $T,A$ to the corresponding matrix spaces over $V$. Since all eigenvectors with nonzero eigenvalues are supported on $V$,
the spectral estimates above still apply.

For the reader's convenience, we check the coefficients in the trace formulas
of Dai and Fu \cite[Lemma~3.3]{DaiFu} for the curvature operator of the
second kind in our conventions. Identify the matrix space with $V\otimes V$.
In this notation \eqref{a:Tdef} reads
$T=\sum_i w_i(B_i\otimes B_i)$, where $B_i\otimes B_i$ now acts by $x\otimes y\mapsto B_ix\otimes B_iy$.
Using $\tr B_i=0$, $\tr(B_iB_j)=-2\delta_{ij}$, and \eqref{a:bracket}, we obtain
\[
 \tr T=0,\qquad \tr T^2=4,\qquad
 \tr T^3=\sum_{i,j,k}w_iw_jw_k\big(\tr(B_iB_jB_k)\big)^2
         =2\ip{U^\#}U=2(c-z).
\]
Since $T=A\oplus U$, we can subtract the contribution of the block on skew-symmetric matrices to find
\begin{equation}\label{a:traces}
 \tr A=0,\qquad \tr A^2=3,\qquad \tr A^3=2c-3z .
\end{equation}

To relate the moments $m,u$ in \eqref{a:momentdef} more closely, we first show that arbitrary two-forms $B,E$ satisfy
\begin{equation}\label{a:mixed-wedge}
 \N{B\wedge E}^2=\N B^2\N E^2+\ip BE^2-\tr(B^2 E^2).
\end{equation}
Indeed, take $B=\sum_i\sigma_i e_{2i-1}\wedge e_{2i}$. On the left, the coefficient of each $E_{ab}^2$ for $a<b$
is the sum of the weights $\sigma_i^2$ over the normal form blocks avoiding $a,b$. Cross terms arise only from pairs of complete blocks and have coefficient $2\sigma_i\sigma_j$.
On the right, the last term subtracts one block weight for each of the indices $a,b$, with zero weight for a kernel direction.
If the two indices belong to the same block, the middle term adds back one copy of the weight counted twice. It also produces the same cross terms as on the left.
The same normal form also gives
\begin{equation}\label{a:pair}
 \ip{B\wedge B}{E\wedge E}_{\Lambda^4}
   =2\ip BE^2-\tr(BEBE),\qquad
 \N{[B,E]}^2=\tr(B^2E^2)-\tr(BEBE).
\end{equation}
To see the coefficient in the first identity, write $B$ in normal form. For the blocks
$(i,j)=(2a-1,2a)$ and $(k,l)=(2b-1,2b)$ with $a<b$,
the corresponding terms on both sides expand to
$4\sigma_a\sigma_b(E_{ij}E_{kl}-E_{ik}E_{jl}+E_{il}E_{jk})$,
and the terms involving the square of a single block cancel. The second identity follows by expanding the bracket.
Set $\eta_i=\min(1,\N{B_i\wedge B_i})$. Apply \eqref{a:mixed-wedge} to $B_i,B_j$ and
sum with weights $w_i^2w_j^2$. By the formula for $M$ in \eqref{a:momentdef},
\begin{equation}\label{a:wedge}
 m=1+u-\sum_{i,j}w_i^2w_j^2\N{B_i\wedge B_j}^2
 \le 1+u-\sum_i w_i^4\eta_i^2 .
\end{equation}

\begin{lem}\label{a:envelope}
Suppose every eigenvalue of $U$ satisfies $w_i\le 0.667$ and take $Y=0.37$. Then
\begin{equation}\label{a:envelope-bound}
 m<1.271,\qquad u\le 0.667Y+(0.667-Y)z .
\end{equation}
\end{lem}
\begin{proof}
By the hypothesis of the lemma and the lower bound in Proposition~\ref{a:bounds}, $(0.667-w_i)(w_i+Y)\ge0$. Multiplying by $w_i^2$ and summing proves the estimate for $u$.
To control $m$, by \eqref{a:wedge} it suffices to prove $(1-\eta_i^2)w_i^2\le0.52^2$ for each eigenvalue.
This is immediate for $|w_i|\le Y$. In the remaining case we must have $w=w_i>Y$.

Take the orthogonal normal form of $B_i$ and set $\ell=\sigma_1^2$. The projection of the unit simple two-form of the first coordinate plane onto $B_i$ has squared norm $\ell$.
We compute the sectional curvature of this plane by spectral decomposition. By \eqref{a:basic-bounds}, $K\ge\ell w-Y(1-\ell)$, where $K=0.51$.
If $\ell\le1/2$, then $\sum_j\sigma_j^4\le\ell$, so $\N{B_i\wedge B_i}^2=2(1-\sum_j\sigma_j^4)\ge1$ and $\eta_i=1$.
If $\ell>1/2$, then $\sum_j\sigma_j^4\le\ell^2+(1-\ell)^2$.
Since $4\ell(1-\ell)\le1$, after truncation we still have $\eta_i^2\ge4\ell(1-\ell)$, so
\[
 \sqrt{1-\eta_i^2}\,w
 \le (2\ell-1)w\le w(2K+Y-w)/(w+Y)<0.52 .
\]
The last step is equivalent to $w^2-0.87w+0.1924>0$, which follows from the negative discriminant.
Hence $m\le1+0.52^2<1.271$.
\end{proof}

\section{An upper bound for the largest eigenvalue on symmetric matrices}\label{c:section}

Section~\ref{a:symmetric} reduced the spectral estimate on symmetric matrices to bounding the weights of the four-index directions.
We now take the relative positions of these directions into account to obtain upper bounds in two parameter ranges.

\begin{prop}\label{c:bounds}
Let $n\ge12$, and let $U$ be a global maximizer of $\Phi$ on the unit sphere of $\W_n$ with $U\notin O(n)\cdot U_*$.
Let $c=\Phi(U)$ and let $A$ act on symmetric matrices as in \eqref{a:Tdef}.
For each row of the following table, $c\ge c_{\min}$ implies $\lambda_{\max}(A)<\alpha c$.
\begin{equation}\label{c:parameters}
\begin{array}{c|cc}
 &c_{\min}&\alpha\\ \hline
 \mathrm I&1.236&0.634\\
 \mathrm {II}&1.244&0.622
\end{array}
\end{equation}
\end{prop}

The key to the proof is an estimate for $K_d$ in \eqref{a:weights}. We first choose a threshold $d$ so that the directions of weight greater than $d$ share a pair of indices.
A single orthogonal transformation combines all the corresponding curvature components into a component of one four-dimensional Weyl projection.
Retaining a diagonal direction in this projection also allows us to control the remainder in the weighted Cauchy--Schwarz inequality.
If $d>5/8$, the two directions determining the threshold have exactly two indices in common.
We can then estimate $K_d$ simultaneously on the six indices involved, improving the upper bound from a single quadruple.

\subsection{The weight threshold and the choice of four-dimensional projection}

We work in $\mathbb R^n$ throughout this section. Restricting to the support preserves the nonzero spectrum of $A$. The corresponding eigenmatrices extend by zero to the full space.
We therefore use the original dimension $n$ in \eqref{a:disp}.
Consider first the second row of \eqref{c:parameters}. By \eqref{a:model} and \eqref{a:theta-growth},
for $n\ge13$ we have $c\ge\theta_n\ge\theta_{13}$, where $\theta_{13}^2=120/77>1.244^2$.
Once we prove the second row, only $n=12$ remains for the first.

Fix a row of parameters and assume $c\ge c_{\min}$. Suppose for contradiction that $x=\lambda_{\max}(A)/c\ge\alpha$.
Choose a unit eigenmatrix $H$ of $A$ with eigenvalue $t=cx$. In a frame diagonalizing this matrix, let $h$ be the vector of its diagonal entries.
Since $A(\id)=0$ and $t\ne0$, the trace of $H$ vanishes, so $\sum_i h_i=0$. By normalization, $\sum_i h_i^2=1$.
Write $a_{ij}=U_{ij,ij}$. For four distinct indices, set
\[
 \zeta=(e_i+e_j-e_k-e_l)/2,\qquad
 u_\zeta=\ip h\zeta^2,\qquad \Delta=\max_\zeta u_\zeta .
\]
Count each direction once, choosing the sign so that $\ip h\zeta\ge0$.
By \eqref{a:disp},
\begin{equation}\label{c:delta}
 x\le\frac{n}{n-1}\le\frac{12}{11},\qquad
 1\ge\Delta\ge\frac{c^2x}{1+(1-1/n)x}
 \ge \frac{c_{\min}^2\alpha}{1+\alpha}>0.59 .
\end{equation}
To choose the threshold, observe first that there are always two
directions with $\ip\zeta{\zeta'}=1/2$.
Take four disjoint pairs of indices and combine the first pair with each
of the other three to form three directions. After the signs are chosen
as above, two of these directions have the same sign on the first pair.
They have no other common indices, so their inner product is $1/2$.

If $\Delta\le5/8$, set $d=\Delta$. Otherwise let $d$ be the larger of
$5/8$ and the maximum of
$\min(u_\zeta,u_{\zeta'})$ over the pairs with $\ip\zeta{\zeta'}=1/2$.
If $u_\zeta,u_{\zeta'}>b$ for $0<b<1$, orthogonal decomposition along $h$ gives
\[
 \ip\zeta{\zeta'}\ge\sqrt{u_\zeta u_{\zeta'}}
 -\sqrt{(1-u_\zeta)(1-u_{\zeta'})}>2b-1 .
\]
Taking $b=3/4$ shows that $d\le3/4$.

Write $\mathcal I_d=\{\zeta:u_\zeta>d\}$. If this set is nonempty, then $d\ge5/8$, so any two distinct directions in it have inner product strictly greater than $1/4$.
By the choice of $d$, this inner product cannot equal $1/2$. Since it is an integer multiple of $1/4$, it must be $3/4$.
Thus the two directions have exactly three common indices, with matching signs at each of them.

Take $\delta=d$ in \eqref{a:weights} and write
\begin{equation}\label{c:weights}
 W_{ij}=1+(h_i-h_j)^2/d,\qquad
 f_{ij}=2h_i h_j/W_{ij},\qquad K_d=\sum_{i<j}W_{ij}f_{ij}^2 .
\end{equation}
By \eqref{a:diag} and \eqref{c:weights}, $t=\sum_{i<j}W_{ij}f_{ij}a_{ij}$.
We repeat the argument for \eqref{a:cost}, this time keeping the remainder for pairs with exactly one common index. We find
\begin{equation}\label{c:cost}
 t(c-t)+d\sum_{i<j}W_{ij}a_{ij}^2+
 2\sum_i\sum_{\substack{j<k\\j,k\ne i}}
 \left(d-\frac{(h_j-h_k)^2}{4}\right)U_{ij,ik}^2
 \le d+3\sum_{\zeta\in\mathcal I_d}(u_\zeta-d)U_{ij,kl}^2 .
\end{equation}
Indeed, for exactly one common index, the coefficient in \eqref{a:coef} is
$(h_i-h_j)(h_i-h_k)\ge-(h_j-h_k)^2/4\ge-1/2$. This accounts for the nonnegative remainder on the left.
For four distinct indices we may omit the case in which all three components vanish. Otherwise, let $p_j$ be the proportions of the sum of squares contributed by the three pairings. As proved above,
$\sum(3p_j-1)_+\le1$ and $(3p_j-1)_+\le3p_j/2$.
Counting each component twice to include its transpose, we see that the truncation error at $d$ is at most the sum on the right.

To control the truncation error on the right of \eqref{c:cost}, we incorporate all components above the threshold into the Weyl projection on a single four-plane.
Take $J_4=0.301$ in this section. By Proposition~\ref{a:bounds}, the squared norm of the Weyl projection of $U$ on any four-plane is less than $J_4$.
Temporarily denote the two pairs of like-signed indices of $\zeta$ by $12,34$ and introduce the linear functional
\begin{equation}\label{c:eta}
 \eta_\zeta(X)=\frac1{\sqrt3}
 \left(X_{12,12}+X_{34,34}-
 \frac{X_{13,13}+X_{14,14}+X_{23,23}+X_{24,24}}2\right).
\end{equation}
Its Riesz representative is diagonal. The squares of the coefficients in \eqref{c:eta} sum to one, and the Ricci contraction vanishes in each row. Thus the representative is a unit Weyl curvature operator.
Components with four distinct indices are unchanged by the Weyl projection and are orthogonal to this representative.
By the first Bianchi identity, the sum of squares for the three pairings is at least $3U_{12,34}^2/2$. Including the transposed components gives
\begin{equation}\label{c:one-plane}
 3U_{12,34}^2+\eta_\zeta(U)^2\le J_4 .
\end{equation}

Set $S=\sum_{\mathcal I_d}U_{ij,kl}^2$. If $S>0$, write
$\omega_\zeta=U_{ij,kl}^2/S$ and $u=\sum_{\mathcal I_d}\omega_\zeta u_\zeta$.
We claim that for $S>0$ we can choose an orthonormal four-frame in which the functional $\eta$ in \eqref{c:eta} satisfies
\begin{equation}\label{c:rotate}
 3S+\eta(U)^2\le J_4,\qquad
 \eta(F)=\sum_{\mathcal I_d}\omega_\zeta\eta_\zeta(F)
 \quad\text{for all diagonal }F\text{ in the original frame}.
\end{equation}

If $\mathcal I_d$ contains just one direction, take the corresponding coordinate frame.
In general, each direction is determined by a positive and a negative pair of indices. Any two distinct directions in $\mathcal I_d$ have exactly three common indices with matching signs,
so one pair is the same and the other pair shares just one index.
It follows that the whole family has a common pair. Indeed, if two directions have the same positive pair and different negative pairs,
a third direction with a different positive pair would have to contain both negative pairs, a contradiction.
The case of a common negative pair is analogous.

Relabel the indices so that the common pair is $12$, and write $jk$ for the other pairs. Set
\[
 B=\frac1{\sqrt S}\sum_{\mathcal I_d}U_{12,jk}\,e_j\wedge e_k\qquad(j<k).
\]
Since the variable pairs intersect pairwise, $B\wedge B=0$. As $\N B=1$, the normal form of $B$ has only one nonzero block.
Thus $B=v\wedge w$ for orthonormal vectors $v,w$, both orthogonal to $e_1,e_2$.
In the frame $e_1,e_2,v,w$, we have $U_{12,vw}=\sqrt S$, so \eqref{c:one-plane} proves the first inequality in \eqref{c:rotate}.
If $F$ is diagonal in the original frame, its sectional curvature on
$v\wedge w$ is the weighted average of its sectional curvatures on the
coordinate planes, with weights $B_{jk}^2$.
Since $v_j^2+w_j^2=\sum_k B_{jk}^2$, the sum of the mixed sectional curvatures uses the same weights.
The second identity follows on substitution into \eqref{c:eta}.

Equation~\eqref{c:rotate} determines the values of $\eta$ on diagonal operators.
Its off-diagonal part involves only components with exactly one common index and is therefore controlled by the remainder on the left of \eqref{c:cost}.
Indeed, the off-diagonal terms in the sectional curvature on $v\wedge w$ involve only products of coefficients of two intersecting edges in $B$,
and the mixed sectional terms satisfy $v_jv_k+w_jw_k=\sum_l B_{jl}B_{kl}$.
Thus if the coefficient of $U_{ij,ik}$ is nonzero, there must be two directions $\zeta,\zeta'\in\mathcal I_d$ differing only by the interchange of $j,k$.
The vector $e_j-e_k$ is orthogonal to $\zeta+\zeta'$, and $\N{\zeta+\zeta'}^2=7/2$. Bessel's inequality gives
\begin{equation}\label{c:reserve}
 \frac{(h_j-h_k)^2}{4}
 \le\frac12\left(1-\frac{\ip h{\zeta+\zeta'}^2}{7/2}\right)
 \le\frac12(1-8d/7)\le1/7 .
\end{equation}

\subsection{The four-index estimate and the remainder from the diagonal projection}

Fix $\bar K=6/5$ independently of $d$. We estimate the diagonal terms in two ways, first by the weighted Cauchy--Schwarz inequality and then by completing the square at the fixed multiple $t/\bar K$. The corresponding coefficients are
\begin{equation}\label{c:A12}
 A_1=\frac d{K_d},\qquad A_2=d\left(\frac2{\bar K}-\frac{K_d}{\bar K^2}\right),
\end{equation}
where $K_d>0$ since $h$ is nonzero and trace-free. We use the second coefficient $A_2$ only when $d>5/8$.
For the first row of \eqref{c:parameters}, which we need to consider only in dimension twelve, take $\varepsilon=1/16$. For the second row take $\varepsilon=0$.
Since $d\ge\min(5/8,\Delta)$, we have $0.59\le d/\Delta\le1$.
By \eqref{c:delta} and Lemma~\ref{a:kd},
\begin{equation}\label{c:k4}
 K_d\le K=2-0.8\Delta-0.2\Delta^2-
 \frac{\Delta^2(\Delta-d)}{2(\Delta+d)}
 -\tfrac{16}{25}(\Delta-d)(1-\Delta)-\varepsilon(1-\Delta)^2 .
\end{equation}
The bound $\Delta>0.59$ implies $K_d<1.459$, so $A_1>0.59/1.459>0.40$.
When $d>5/8$, we also have $A_2>\tfrac58(2/\bar K-1.459/\bar K^2)>0.40$.
For $x\ge1$, \eqref{c:delta} implies $\Delta\ge c^2/2>3/4$. Then
$d\ge5/8$ and $K_d\le1.2875$, so both coefficients exceed $0.48$.
Take $i=1$, or $i=2$ if $d>5/8$. In either case,
\begin{equation}\label{c:lower}
 x(1-x)+A_ix^2-\alpha(1-\alpha)-A_i\alpha^2
 =(x-\alpha)\big(1-(1-A_i)(x+\alpha)\big)\ge0 .
\end{equation}
Indeed, for $x\le1$ we use $0.60(1+0.634)<1$, and for $x\ge1$ we use $0.52(12/11+0.634)<1$.
Thus $c^2(x(1-x)+A_ix^2)$ is bounded below by $c_{\min}^2(\alpha(1-\alpha)+A_i\alpha^2)$.

When $d$ takes its minimum value $\min(5/8,\Delta)$, we need only the bound $3S\le J_4$ from \eqref{c:rotate}.
This bound also holds for $S=0$.
We now apply $t^2\le K_d\sum_{i<j}W_{ij}a_{ij}^2$ in \eqref{c:cost}. By \eqref{c:k4} and \eqref{c:lower},
\[
 c_{\min}^2\big(\alpha(1-\alpha)+d\alpha^2/K\big)
 \le c^2\big(x(1-x)+A_1x^2\big)\le d+J_4(\Delta-d).
\]
Write $C=c_{\min}^2\alpha(1-\alpha)$. Thus
\begin{equation}\label{c:Q}
 Q(\Delta,d):=C+(c_{\min}\alpha)^2d/K-d-J_4(\Delta-d)\le0 .
\end{equation}
To rule out this minimum value of $d$, it suffices to prove that $Q$ is positive at $d=5/8$. If $\Delta<5/8$, the original choice was $d=\Delta$.
Fix $\Delta$ and extend only the algebraic expression $K$ on the right of \eqref{c:k4} to $\Delta\le d\le5/8$.
It is increasing in $d$ and satisfies $K\ge K|_{d=\Delta}>1.4$, so
$\partial_dQ\le(c_{\min}\alpha)^2/K-1+J_4<0$.
If $\Delta\ge5/8$, then in the present case $d=5/8$ and $K\ge K_d>0$.

Fix $d=5/8$ and set $X=\Delta-2/3$. To clear denominators, set $H=2(\Delta+d)K$.
Expanding $H$ and then multiplying by a linear polynomial, we find
\[
\begin{aligned}
 H&=\frac{1583}{450}-X-\frac{549}{200}X^2-\frac3{25}X^3
    -2\varepsilon\left(\frac{31}{24}+X\right)\left(\frac13-X\right)^2,\\
 HQ&=2d(c_{\min}\alpha)^2\left(\frac{31}{24}+X\right)
   +\left(C-d-J_4\left(\frac1{24}+X\right)\right)H=\sum_{j=0}^4p_jX^j .
\end{aligned}
\]
For both rows of \eqref{c:parameters}, the coefficients satisfy
$p_0>1/2000,\ -1/25<p_1<0,\ p_2>1,\ 0<p_3<1,\ p_4>0$.
Since $X>-1/10$, we have
\[
  HQ>\frac1{2000}-\frac{|X|}{25}+\frac9{10}X^2>0 ,
\]
where the last quadratic has discriminant $-1/5000$. This contradicts $H>0,\ Q\le0$.

Only the case $5/8<d\le3/4$ remains. To use the term $\eta(U)^2$ retained in \eqref{c:rotate},
we first need an estimate for the diagonal operator appearing in the weighted Cauchy--Schwarz inequality.

\begin{lem}[A lower bound for the diagonal component]\label{c:axis-bound}
Suppose $\sum_i h_i^2=1$ and $d>5/8$. Let $F$ be diagonal in the above basis of two-forms,
with entries $f_{ij}$ given by \eqref{c:weights}. For every four-index direction $\zeta$ with $u_\zeta>d$, we have
\begin{equation}\label{c:axis}
 \eta_\zeta(F)\ge1.6u_\zeta-0.89 .
\end{equation}
\end{lem}
\begin{proof}
Temporarily write $y=u_\zeta$ and express the four entries as $a+p,a-p,-b+q,-b-q$,
where $a+b=\sqrt y$. Set $v=a-b,\ w=p^2+q^2$. Then $y+v^2+2w\le1$.
By \eqref{c:eta}, the two like-signed pairs contribute to $\sqrt3\eta_\zeta(F)$ the quantity
\[
 \frac{2d(a^2-p^2)}{d+4p^2}+\frac{2d(b^2-q^2)}{d+4q^2}
 =\frac d2\left(\frac{d+4a^2}{d+4p^2}+\frac{d+4b^2}{d+4q^2}\right)-d
 \ge \frac{d(d+y)}{d+2w}-d .
\]
The last step follows from the Cauchy--Schwarz inequality and $\sqrt{d+4a^2}+\sqrt{d+4b^2}\ge2\sqrt{d+y}$.
For the four mixed terms, set $s=(a\pm p)+(b\pm q)$ and $r=(a\pm p)-(b\pm q)$,
where the two signs vary independently but the same pair of signs is used in both $s$ and $r$. Each mixed term takes the form
\[
 \frac14\left(\varphi(s)-\frac{dr^2}{d+s^2}\right),\qquad
 \varphi(s)=\frac{ds^2}{d+s^2}.
\]
We have $\varphi''(s)=2d^2(d-3s^2)/(d+s^2)^3\ge-1/2$,
which is equivalent to $(s^2/d-1)^2(s^2/d+5)\ge0$. The four values of $s$ have mean $\sqrt y$
and variance $w$, and the mean of $r^2$ is $v^2+w$.
Expanding to first order at $\sqrt y$, using the lower bound for the second derivative, and estimating the negative term by $dr^2/(d+s^2)\le r^2$,
we find that the sum of the four mixed terms is at least $dy/(d+y)-v^2-5w/4$.
The lower bound obtained by adding the two contributions decreases with $w$, so we may substitute $w=(1-y-v^2)/2$.
The derivative with respect to $v^2$ is then $d(d+y)/(d+1-y-v^2)^2-3/8>0$, since $y\ge d\ge5/8$.
The lower bound is therefore smallest at $v=0$, so
\[
 \sqrt3\eta_\zeta(F)\ge
 \frac{d(2y-1)}{d+1-y}+\frac{dy}{d+y}-\frac58(1-y).
\]
The right-hand side increases with $d$. Take $d=5/8$ and denote the resulting function by $R(y)$.
It is convex on $[5/8,1]$, since
\[
 R''(y)=2d\left(\frac{2d+1}{(d+1-y)^3}-\frac d{(d+y)^3}\right)>0 .
\]
Set $y_0=7/9$ and let $T$ be the tangent line to $R$ at this point. From the formula for $R$ we compute
\[
 R(y_0)=\frac{25}{61}+\frac{35}{101}-\frac5{36}>0.617,\qquad
 2.78<R'(y_0)=\frac{7290}{61^2}+\frac{45^2}{101^2}+\frac58<2.784 .
\]
Thus $T(5/8)>0.191$ and $T(1)>1.234$. These two bounds exceed the values of
$\tfrac{26}{15}(1.6y-0.89)$ at the respective endpoints. Since both lines are affine and $R$ is convex,
we have $R(y)\ge T(y)>\tfrac{26}{15}(1.6y-0.89)$ throughout the interval.
Since $26/15>\sqrt3$ and $1.6y-0.89>0$, this proves \eqref{c:axis}.
\end{proof}

To apply Lemma~\ref{c:axis-bound} to \eqref{c:cost}, we retain the remainder after completing the square in the diagonal terms and combine it with the off-diagonal terms.
Set $P=t/\bar K$ and $W=d-1/7$. Since $t=\sum_{i<j}W_{ij}f_{ij}a_{ij}$, we can write
\begin{equation}\label{c:square}
 \sum_{i<j}W_{ij}a_{ij}^2
 =t^2\left(\frac2{\bar K}-\frac{K_d}{\bar K^2}\right)
 +\sum_{i<j}W_{ij}(a_{ij}-Pf_{ij})^2 .
\end{equation}
Suppose first that $S>0$. By \eqref{c:rotate} and \eqref{c:axis}, $\eta(F)\ge1.6u-0.89$.
Multiply the last term in \eqref{c:square} by $d$ and add the sum over pairs with exactly one common index on the left of \eqref{c:cost}.
The result is at least $W(\eta(U)-P\eta(F))^2$.
Indeed, the representative of $\eta$ has unit norm. On its support the diagonal coefficients satisfy $dW_{ij}\ge W$,
and by \eqref{c:reserve} the off-diagonal coefficients are at least $2W$, accounting for each entry and its transpose.
The stated lower bound follows by the Cauchy--Schwarz inequality.
We insert this bound in \eqref{c:cost} and apply \eqref{c:rotate}. Completing the square in $\eta(U)$, we obtain
\begin{equation}\label{c:completion}
\begin{aligned}
 c^2\big(x(1-x)+A_2x^2\big)-d
 &\le (u-d)\big(J_4-\eta(U)^2\big)-W\big(\eta(U)-P\eta(F)\big)^2\\
 &\le (u-d)\left(J_4-\frac{W}{W+u-d}P^2\eta(F)^2\right)\\
 &\le (u-d)\left(J_4-\frac{(1.6u-0.89)^2}{5(u-1/7)}\right).
\end{aligned}
\end{equation}
Here $(d-1/7)P^2\ge(5/8-1/7)(c_{\min}\alpha/\bar K)^2>1/5$.
Since the quadratic $(1.6u-0.89)^2-5(0.30u-0.194)(u-1/7)$
has positive leading coefficient and negative discriminant, the right-hand side of \eqref{c:completion} is at most $(u-d)(0.495-0.30u)$.
For $d\le u\le1$, the derivative of the latter expression is $0.495+0.30d-0.60u>0$.
We may therefore replace $u$ by $\Delta$. By \eqref{c:lower},
\begin{equation}\label{c:gain}
 c_{\min}^2\big(\alpha(1-\alpha)+A_2\alpha^2\big)
 \le d+(\Delta-d)(0.495-0.30\Delta).
\end{equation}
If $S=0$, then \eqref{c:cost}, the completion of the square in \eqref{c:square}, and \eqref{c:lower} with $i=2$ show that the left-hand side of \eqref{c:gain} is at most $d$,
so \eqref{c:gain} still holds.

\subsection{A six-index estimate and a uniform quadratic lower bound}

When $d>5/8$, a pair of directions with inner product $1/2$ determines the threshold. To use all six indices involved,
we first establish supporting plane inequalities with quadratic remainders for two classes of functions of two variables. Set
\begin{equation}\label{c:G}
 f(u,v)=4u^2v^2\frac{(u+v)^2}{1+(u+v)^2},\qquad
 G_{A,B}(u,v)=Au^4+Bv^4+f(u,v).
\end{equation}

\begin{lem}\label{c:hess}
Let $(A,B)=(1/2,1)$ or $(2/3,2/3)$ and write $G=G_{A,B}$.
Take $P=(u,v)$ and $P_*=(U,V)$ in the closed first quadrant. In the following condition, $G$ and its partial derivatives are evaluated at $P_*$.
If $U+V\ge5/6$ and
\begin{equation}\label{c:Hstar}
 H_*:=UG_u+VG_v-G-\frac8{25}(U^2+V^2+1/4)
       -\tfrac12\max\{0,G_u-\tfrac{16}{25}U,G_v-\tfrac{16}{25}V\}\ge0
\end{equation}
then
\begin{equation}\label{c:support}
 G(P)\ge G(P_*)+\ip{\nabla G(P_*)}{P-P_*}+\tfrac8{25}\N{P-P_*}^2.
\end{equation}
If $A=B$ and $U=V$, the supporting plane inequality without the quadratic remainder holds for every such $P_*$ in the closed first quadrant,
without assuming $U+V\ge5/6$ or \eqref{c:Hstar}.
\end{lem}

\begin{proof}
We first prove $\nabla^2_{u,v}G\succeq 2w^2\id/(1+w^2)$ in the part of the closed first quadrant where $w=u+v\ge1/2$.
Set $r=u-v$. Taking $\epsilon=0$ when $A=B$ and $\epsilon=1$ when $(A,B)=(1/2,1)$, we can write both cases as
\[
 G=\frac{w^4+r^4}3-\frac{(w^2-r^2)^2}{4(1+w^2)}
     +\frac{\epsilon}{96}\big(2(w-r)^4-(w+r)^4\big).
\]
To differentiate the rational term, use
\[
 \frac{(w^2-r^2)^2}{1+w^2}
 = w^2-1-2r^2+\frac{(1+r^2)^2}{1+w^2}.
\]
The change of variables from $(u,v)$ to $(w,r)$ is $\sqrt2$ times an
orthogonal transformation. Thus it suffices to show that the matrix
below is positive semidefinite. Writing $x=r/w$, $q=1/(1+w^2)$ and
$t=x^2+q(1-x^2)$, we obtain
\[
\begin{aligned}
 \frac{\nabla^2_{w,r}G}{w^2}-q\id
 &=\begin{pmatrix}4-3q+q(1-x^2)(3-4q)(1+t)/2&2qxt\\
                  2qxt&(4-3q)x^2\end{pmatrix}\\
 &\quad+\frac{\epsilon}8
 \begin{pmatrix}1-6x+x^2&-3+2x-3x^2\\-3+2x-3x^2&1-6x+x^2\end{pmatrix}.
\end{aligned}
\]
Here $|x|\le1$, $0<q\le4/5$, and $0\le t\le1$.
In the first matrix, $(3-4q)(1+t)/2\ge-1/2$. Replacing this factor by
$-1/2$ and leaving the second matrix unchanged can only decrease the
quadratic form. Denote the resulting matrix by $M(q)$.
Direct subtraction gives
\[
 M(q)-M(4/5)=(4/5-q)
 \begin{pmatrix}
 3+(1-x^2)/2&-2x b\\ -2x b&3x^2
 \end{pmatrix},\qquad b=x^2+(q+4/5)(1-x^2).
\]
By convexity of the square function,
$4b^2\le4x^2+\tfrac{256}{25}(1-x^2)\le3(3+(1-x^2)/2)$,
so $M(q)\succeq M(4/5)$.
At this endpoint the first diagonal entry is at least $6/5-1/2>0$, and the determinant satisfies
\[
 5000\det M(4/5)=(1-x^2)
 \begin{cases}
 128x^2(11+4x^2),&\epsilon=0,\\
 125+300x+1583x^2-1200x^3+512x^4,&\epsilon=1 .
 \end{cases}
\]
For $|x|\le1$, the polynomial in the second row is at least $125+300x+383x^2>0$. This proves the Hessian bound.

When both points lie in this region of the closed first quadrant, we integrate the Hessian bound along the segment from $P_*$ to $P$ to prove \eqref{c:support}.
If $u+v\ge1/2$, then the sum of the coordinates of $P+\tau(P_*-P)$ on the segment is at least $b=1/2+\tau/3$.
For $0\le\tau\le1$ we have $b^2/(1+b^2)\ge(1+\tau)/5$, which after clearing denominators is equivalent to $\tau(3+4\tau-4\tau^2)\ge0$.
Expand to first order from $P_*$ toward $P$, writing the integral remainder in terms of the parameter above.
By the Hessian bound, the coefficient of $\N{P-P_*}^2$ is at least
$2\int_0^1\tau(1+\tau)\,d\tau/5=1/3>8/25$.

If $u+v\le1/2$, then $u^2+v^2\le1/4$, and any linear function attains its maximum over this triangle at a vertex.
Expanding the square on the right of \eqref{c:support} and applying these two bounds, we see from \eqref{c:Hstar} that the right-hand side is at most $-H_*\le0$,
while $G(P)\ge0$.

Finally, if $A=B=2/3$, rewrite $G$ as
\[
 G(u,v)=\frac{w^4}{12}+\frac{w^6}{4(1+w^2)}
 +\frac{w^2r^2}{2(1+w^2)}+\left(\frac1{12}+\frac{w^2}{4(1+w^2)}\right)r^4 .
\]
The sum of the first two terms is convex in $w$. Indeed, the one-variable function $G(z)$ considered after \eqref{a:pairlower} with $\rho=1$ is convex and nondecreasing for $z\ge0$, and the second term is its composition with the square function.
The last two terms are nonnegative and vanish together with their first derivatives at $r=0$. Thus the tangent plane at every point on the diagonal is a supporting plane from below.
\end{proof}

We now apply Lemma~\ref{c:hess} to the two directions determining the threshold. Since $d>5/8$, the definition of $d$ ensures that
some pair of directions has inner product $1/2$ and smaller weight $d$.
The two directions have exactly two indices in common, with matching signs at each common index.
Indeed, if they shared three indices, their inner product would be an odd integer divided by four. If all four indices coincided, distinct pairings would have inner product zero.
Write $\ell=\sqrt{\Delta/d}\ge1$. Arrange the $h_i$ in nonincreasing order
and select three groups of two indices each, according to whether the signs at the two common indices are the same or opposite.
\begin{itemize}
 \item Suppose the signs agree. If they are negative, reverse the signs of $h$ and of both directions simultaneously and reorder the entries. In either case both common indices now carry positive signs.
 Take the two largest entries as the first group, with positive signs. Take the two smallest as the second group and the two smallest remaining entries as the third, with negative signs in both groups.
 \item If the signs differ, pair the largest entry with the smallest, the second largest with the second smallest, and the third largest with the third smallest. In each pair assign a positive sign to the first entry and a negative sign to the second.
\end{itemize}
For each of the six selected indices, multiply $h_i$ by its assigned sign and divide by $\sqrt d$ to obtain $z_i$.
For the remaining indices set $z_i=h_i/\sqrt d$. Let $a_1,a_2,a_3$ be the means of the $z_i$ in the three groups. Then
\begin{equation}\label{c:order}
 a_1+a_2=\ell,\qquad 2a_1+a_2+a_3\ge2,\qquad a_1\ge0 .
\end{equation}
The first identity follows because the quadruple formed by the first two groups attains the maximum weight $\Delta$.
For the middle inequality in \eqref{c:order}, observe that in the sum of the two directions, the coefficients of the common indices have twice the absolute value of the other four coefficients.
By the rearrangement inequality, our choice maximizes the inner product of this sum with $h$, and the original inner product is at least $2\sqrt d$.
Dividing by $\sqrt d$ proves the middle inequality. In fact, the last inequality can be strengthened to $a_1>1/3$.
Indeed, by Cauchy--Schwarz and $\sum_i z_i^2=1/d$, we have $2a_1\ge2-a_2-a_3\ge2-1/\sqrt d>2/3$.

To use the linear constraints in \eqref{c:order}, we express some of the terms in $2-K_d$ in the form \eqref{c:G}.
By \eqref{c:weights} and $\sum_i h_i^2=1$, the same calculation as in \eqref{a:complement} gives
\[
 2-K_d=2\sum_i h_i^4+4\sum_{i<j}h_i^2h_j^2
                   \frac{(h_i-h_j)^2}{d+(h_i-h_j)^2}.
\]
First retain the fourth powers for the six indices and all terms from pairs assigned opposite signs among them. After division by $d^2$, each retained pair contributes
$f(z_i,z_j)$ from \eqref{c:G}. Replacing the six $z_i$ by their positive parts merely removes nonnegative terms.
In the case of equal signs there are eight pairs. Each index in the first group occurs four times, and each index in the other two groups occurs twice.
Putting the variable from the first group first and taking $G_{1/2,1}$ for each pair accounts exactly for all fourth powers with coefficient two.
In the case of opposite signs there are nine pairs, and each index occurs three times, so we take $G_{2/3,2/3}$ for each pair.
If both variables in group $i$ equal $v_i$, the sums of these functions in the two cases are, respectively,
\begin{equation}\label{c:config}
\begin{aligned}
 F_{\rm s}(v)&=4\sum_i v_i^4+4f(v_1,v_2)+4f(v_1,v_3),\\
 F_{\rm o}(v)&=4\sum_i v_i^4+\sum_{i,j=1}^3 f(v_i,v_j).
\end{aligned}
\end{equation}

Although the two sums in \eqref{c:config} use different pairings, we can bound both from below by taking supporting planes at the same point. Choose
\begin{equation}\label{c:point}
 V=(116,101,67)/200,\qquad \lambda=16/25 .
\end{equation}
For $F=F_{\rm s}$ or $F_{\rm o}$ in \eqref{c:config}, set
\[
 F_\lambda(v)=F(v)-2\lambda\sum_i v_i^2,\qquad
 (m_1,m_2,m_3)=\nabla F_\lambda(V).
\]
We apply Lemma~\ref{c:hess} to the pairs at the point where, for each $i$, both variables in group $i$ equal $V_i$.
In the case of equal signs, the pairs join the first group to the other two. In the case of opposite signs, first consider only pairs from different groups.
The sum of the coordinates of each such pair is at least $168/200>5/6$.
Set $h_*=m_1-m_2-m_3$. From \eqref{c:point} we obtain
\begin{equation}\label{c:checks}
 \begin{gathered}
 H_*>0\ \text{(pairs from different groups)},\qquad h_*>0,\qquad m_3>3/2,\qquad m_2-m_3>13/5,\\
 F_\lambda(V)-\ip{\nabla F_\lambda(V)}V+h_*/3+m_2+m_3>16/25 .
 \end{gathered}
\end{equation}
To check \eqref{c:checks} directly, we need to compute only one denominator for each pair $(u,v)=(V_i,V_j)$.
Set $w=u+v,\ b=2uv/(1+w^2)$. Then
\[
 f=2uv\,w^2 b,\qquad f_u=2wb(2vw+b),\qquad f_v=2wb(2uw+b) .
\]
The table lists the integer parts of $10^4 f,10^4 f_u,10^4 f_v$. For diagonal pairs we list only one partial derivative.
\[
\begin{array}{c|rrr@{\qquad}c|rr}
 ij&f&f_u&f_v&ii&f&f_u=f_v\\\hline
 12&1855&7969&8919&11&2596&10863\\
 13&688 &3191&4927&22&1313&6490\\
 23&473 &2536&3488&33&156 &1253
\end{array}
\]
For the lower bound, divide each entry by $10^4$. For the upper bound, add one to the entry before dividing.
With these bounds, \eqref{c:Hstar} shows that $H_*>1/60$ for all pairs from different groups. There are two types of such pairs for equal signs and three for opposite signs.
Summing according to \eqref{c:config}, we find that each component of $1000(F_\lambda(V),m_1,m_2,m_3)$
lies between the corresponding entry of the vector for its sign pattern below and that entry plus two.
\[
 (879,6100,4335,1714)\quad\text{(equal signs)},\qquad
 (872,6041,4356,1677)\quad\text{(opposite signs)}.
\]
For example, for equal signs we have $m_1=16V_1^3-4\lambda V_1+4(f_u(V_1,V_2)+f_u(V_1,V_3))$.
Hence $1000h_*\ge4$ and $1000(m_2-m_3)\ge2619$.
Writing the left-hand side of the last line of \eqref{c:checks} as
\[
 F_\lambda(V)+\frac{-148m_1+97m_2+199m_3}{600} ,
\]
and using the upper bound only for $m_1$, we get a value greater than $641/1000$ in both cases.

Sum the quadratic remainders from the pairs by index. Each index occurs in at least two pairs from different groups.
By \eqref{c:Hstar} and \eqref{c:support}, each such pair contributes at least $8/25$ times the squared deviation for that index.
For pairs within a group in the case of opposite signs, we need only the last assertion of Lemma~\ref{c:hess}, so there is no need to check $H_*>0$.
Adding the resulting supporting plane inequalities and expanding the squares, we see that the contribution from the six indices is at least
\begin{equation}\label{c:six}
 \lambda\sum_{k\text{ among the six}}(z_k^+)^2
 +F_\lambda(V)-\ip{\nabla F_\lambda(V)}V
 +\sum_{i=1}^3\frac{m_i}2\sum_{k\text{ in group }i} z_k^+ .
\end{equation}
At the point of tangency, the two partial derivatives of the sum over pairs
agree within each group. For equal signs, the sum is unchanged if we
interchange the variables in any one group. For opposite signs, it is unchanged if we
interchange them in all three groups at once.
These transformations fix the point of tangency, so both linear terms in group $i$ have coefficient $m_i/2$.

We now replace the positive parts in \eqref{c:six} by the original variables. If $z_k<0$ in group $i$, then $h_k$ is either a negative entry among the four largest
or a positive entry among the four smallest. Thus at least $n-3$ entries have absolute value at least $|h_k|$.
Hence $|z_k|\le1/(3\sqrt d)<1/2$. By \eqref{c:checks}, $m_i/2\ge\lambda/2$,
so $\lambda z_k^2+m_i z_k/2\le0$. The lower bound therefore remains valid after the replacement.
Summing the linear terms by group and using \eqref{c:order} and $a_1>1/3$ gives
\[
 \sum_i m_i a_i=h_*a_1+(m_2-m_3)(a_1+a_2)+m_3(2a_1+a_2+a_3)
 \ge h_*/3+m_2\ell+m_3(2-\ell).
\]

For each unselected index $k$, retain its fourth power and its four cross terms with the first two groups. None of these terms was counted in \eqref{c:six}.
The first two groups attain the maximum weight $\Delta$. Taking the parameter in the denominators to be $\Delta$ first, we see from \eqref{a:outer}
that after division by $\Delta^2$ the contribution is at least $0.8h_k^2/\Delta$.
Decreasing the parameter in the denominators from $\Delta$ to $d$ cannot decrease any of the cross terms.
Thus after division by $d^2$ the contribution is at least $0.8(\Delta/d)z_k^2\ge\lambda z_k^2$.

Set $z=\ell-1\ge0$. Combining these estimates with $\sum_k z_k^2=1/d$
and \eqref{c:checks}, we find that $(2-K_d)/d^2$ is at least
$\lambda/d+16/25+13z/5$. Equivalently,
\begin{equation}\label{c:k6}
 K_d\le2-\frac{16}{25}d-\left(\frac{16}{25}+\frac{13}5z\right)d^2 .
\end{equation}

\subsection{Endpoint comparison for the threshold}

\begin{proof}[Proof of Proposition~\ref{c:bounds}]
By the discussion following \eqref{c:Q}, it remains to rule out $5/8<d\le3/4$. On this interval,
the four-dimensional projection estimate \eqref{c:gain} and the six-index estimate \eqref{c:k6} must both hold. Write
\[
 Z=(c_{\min}\alpha/\bar K)^2,\qquad C=c_{\min}^2\alpha(1-\alpha).
\]
Substitute \eqref{c:k6} into \eqref{c:gain} and use \eqref{c:A12} and $\Delta=d(1+z)^2$. After rearranging and dividing by $d$, we have
\[
 0\ge C/d+2Z(\bar K-1)-1+\tfrac{16}{25}Zd
 +Z(\tfrac{16}{25}+\tfrac{13}5z)d^2
 -(2z+z^2)\big(0.495-0.30d(1+z)^2\big).
\]
The function $1.2z^2+0.30z^3$ is convex for $z\ge0$.
The tangent line at $3/20$ has slope greater than $0.38$ and intercept greater than $-0.03$, so $1.2z^2+0.30z^3\ge0.38z-0.03$.
We multiply this bound by $dz$ and insert it into the preceding inequality to obtain
\begin{equation}\label{c:quadratic}
 0\ge Az^2+Bz+R/d,\qquad
 \begin{aligned}
 A&=1.88d-0.495,\\
 B&=0.57d-0.99+\tfrac{13}5Zd^2,\\
 R&=C+(2Z/5-1)d+\tfrac{16}{25}Zd^2(1+d).
 \end{aligned}
\end{equation}
Since $A>0$ in \eqref{c:quadratic}, it suffices to show that the discriminant is negative, or equivalently that $P=4AR-dB^2>0$.
Both parameter pairs satisfy $0.415<Z<0.427$. Comparing coefficients in the second derivative in ascending powers of $d$, we find
\[
 \frac52 P''(d)<-28+51d+24d^2-58d^3 .
\]
For ease of verification, write $A=a_0+a_1d,\ B=b_0+b_1d+b_2d^2,\ R=\sum_{i=0}^3r_i d^i$.
The four coefficients on the left are, in order,
\[
\begin{aligned}
 &5\big(4a_0r_2+4a_1r_1-2b_0b_1\big),\quad
 15\big(4a_0r_3+4a_1r_2-b_1^2-2b_0b_2\big),\\
 &30(4a_1r_3-2b_1b_2),\qquad -50b_2^2 .
\end{aligned}
\]
The first three coefficients increase with $Z$ and the last decreases, so it suffices to substitute $0.427$ and $0.415$, respectively.
Since $58d^2>80d-28$, the cubic above is less than $-28+79d-56d^2<0$,
with discriminants $-96$ and $-31$ in the two comparisons, respectively. Hence $P$ is strictly concave.
By concavity, it remains to evaluate $P$ at the two endpoints using the coefficients in \eqref{c:quadratic}. Both parameter pairs give
\[
 P(5/8)>1/5000,\qquad P(3/4)>3/10000 .
\]
Thus $P>0$ throughout the interval, contradicting \eqref{c:quadratic}.
\end{proof}

\section{The largest eigenvalue of the operator on two-forms}\label{sec:mix}
As before, let $U$ be a unit maximizer outside the orbit of the balanced product, and set $c=\Phi(U)$.
We first restate the bound on symmetric matrices from Proposition~\ref{c:bounds} in the form we need.
By \eqref{a:model} and \eqref{a:theta-growth}, we have $c\ge\theta_n$.
Since $\theta_{12}>1.236$ and $\theta_{14}^2=78/49>1.2616^2$,
the inequality $c<1.2616$ can hold only in dimensions twelve and thirteen.
Applying row II of \eqref{c:parameters} in case A below and row I in case B,
we obtain $\lambda_{\max}(A)<\alpha c$, where
\begin{equation}\label{m:cases}
 \begin{array}{c|ccc}
 &\text{Range of }c&n&\alpha\\\hline
 \mathrm A&c\ge1.2616&n\ge12&0.622\\
 \mathrm B&1.236<c<1.2616&12,13&0.634
 \end{array}
\end{equation}
The following upper bound for the operator $U$ on two-forms applies in both cases.
\begin{prop}\label{m:positive}
For every $i$, we have $w_i<13/20$.
\end{prop}

To prove Proposition~\ref{m:positive}, suppose to the contrary that $UB=wB$, where $\N B=1$ and $w\ge w_0=13/20$.
We decompose the critical point equation according to the adjoint action of $B$. We use four-dimensional projections to control the high-frequency terms
and the operator norm to estimate the remaining terms. Throughout this section, write
\[
 H=\tfrac54,\qquad G=\tfrac35,\qquad N=2\lceil n/2\rceil .
\]
If $n$ is odd, extend $U$ and $B$ by zero to $\mathbb R^N$.
Since all components involving the new index vanish, the critical point
equation still holds, $w$ is unchanged, and the only additional eigenvalues
on symmetric matrices are zeros.
Lemma~\ref{a:four} and the resulting estimates for the self-dual and
anti-self-dual Weyl blocks on four-planes use only the critical point
equation, the unit norm condition, and $c\ge\theta_{12}$.
They therefore remain valid after extension.

\subsection{Frequency decomposition of the adjoint action}
For convenience, we recall the real form of the frequency decomposition
on the second exterior power used in Section~\ref{a:rotation}
(see Bloch and Iserles \cite{BI2005}).
Choose an orthonormal frame $p_i,q_i$ in which $B$ is in normal form, and denote the complex structure in this section by $I$, with $Ip_i=q_i,\ Iq_i=-p_i$.
We may then identify $\mathbb R^N$ with $\mathbb C^{N/2}$, with standard unitary basis $p_i$, and write
\[
 E_i=p_i\wedge q_i,\qquad B=\sum_{i=1}^{N/2}\sigma_i E_i,\qquad
 \sigma_1\ge\sigma_2\ge\sigma_3\ge\cdots\ge\sigma_{N/2}\ge0,
 \quad \sum\sigma_i^2=1.
\]
Set $J=\ad_B$ and $U'=U-wB\otimes B$. Since $JB=0$, we can write \eqref{a:row} as
\begin{equation}\label{m:row}
 2w(c-w)=\ip{JU'J^*}{U'},\qquad \N{U'}^2=1-w^2,\qquad U'B=0 .
\end{equation}
On $\operatorname{span}\{E_i\}$, the operator $J$ vanishes identically. For $i<j$, set
\begin{equation}\label{m:planes}
 \begin{aligned}
 L^+_{ij}
  &=\operatorname{span}(p_i\wedge p_j-q_i\wedge q_j,\,
                         q_i\wedge p_j+p_i\wedge q_j),\\
 L^-_{ij}
  &=\operatorname{span}(p_i\wedge p_j+q_i\wedge q_j,\,
                         q_i\wedge p_j-p_i\wedge q_j).
 \end{aligned}
\end{equation}
Denote the two vectors spanning $L^\pm_{ij}$ in \eqref{m:planes}, in the order given, by $a^\pm_{ij},d^\pm_{ij}$.
Using $Bp_i=-\sigma_i q_i,\ Bq_i=\sigma_i p_i$ and $J(x\wedge y)=Bx\wedge y+x\wedge By$, we obtain
\[
 Ja^\pm_{ij}=-(\sigma_i\pm\sigma_j)d^\pm_{ij},\qquad
 Jd^\pm_{ij}=(\sigma_i\pm\sigma_j)a^\pm_{ij}.
\]
Thus the two planes have rotation frequencies $z_{ij}=\sigma_i+\sigma_j$ and $\sigma_i-\sigma_j$, respectively.
For each $i<j$, these four vectors are mutually orthogonal and span all mixed two-forms between the standard planes indexed by $i,j$.
The space of two-forms is the orthogonal direct sum of these rotation
planes and the lines $\mathbb R E_i$. We keep all the summands, even
when frequencies coincide or vanish.
In what follows we index the frequencies by unordered pairs and take absolute values for the difference frequencies.

Set $\mathcal L=\bigoplus_{i<j}L^+_{ij}$. The following real-linear
isometry defines a complex structure on $\mathcal L$.
Viewing $\Lambda^2_{\mathbb C}\mathbb C^{N/2}$ as a real inner product space, we define an isometry onto $\mathcal L$ by
\begin{equation}\label{m:Psi}
  \Psi(x\wedge_{\mathbb C} y)
    =\frac{x\wedge y-Ix\wedge Iy}{\sqrt2}.
\end{equation}
The right-hand side is alternating and bilinear over $\mathbb R$. It has
the same value on $(Ix,y)$ and $(x,Iy)$.
It sends $p_i\wedge_{\mathbb C}p_j$ and its multiple by $\mathrm i$ to
the two basis vectors of $L^+_{ij}$ in \eqref{m:planes} divided by $\sqrt2$, so it is indeed an isometry.
With the complex structure transported by $\Psi$, the rotation formulas above read $J|_{L^+_{ij}}=-\mathrm i z_{ij}$.

The frequency decomposition also proves the estimate of Li and Petersen
\cite[Lemma~3.2]{LiPetersenT} for orthonormal families. This estimate
bounds the number of high-frequency directions. We also use it to
estimate orthogonal compressions in Section~\ref{sec:extra}.

\begin{lem}[Li--Petersen]\label{m:lp-lemma}
Let $C\in\Lambda^2\mathbb R^n$ be a unit two-form, and let $X_1,\ldots,X_b$ be an orthonormal family in this space
with respect to the inner product $\ip XY=-\tr(XY)/2$. Then
\begin{equation}\label{m:LP}
 \sum_{i=1}^b\N{[C,X_i]}^2\le b+2 .
\end{equation}
\end{lem}
\begin{proof}
We include a proof using a Gram matrix. In odd dimensions, first add one dimension and extend by zero.
Let $\sigma_i\ge0$ be the coefficients in the normal form of $C$. By \eqref{m:planes},
only the sum frequencies $\sigma_i+\sigma_j$ can have squares greater than one. For each pair of indices with $\sigma_i+\sigma_j>1$,
include the row $(e_i+e_j)^{\mathsf T}$ in a matrix $D$, and let $a$ be the number of rows.
If $a>0$, then $DD^{\mathsf T}$ has diagonal entries equal to two and off-diagonal entries equal to zero or one. Each row sum is at most $a+1$.
Hence $\N{D\sigma}^2\le(a+1)\N\sigma^2=a+1$, or equivalently,
\[
 \sum_{i<j}\big((\sigma_i+\sigma_j)^2-1\big)_+\le1 .
\]
When $a=0$, this sum vanishes. Each sum frequency corresponds to two real directions, so
$\tr\big((-\ad_C^2-\id)_+\big)\le2$, where the subscript $+$ denotes the positive part.
To prove \eqref{m:LP}, sum the quadratic form inequality
$-\ad_C^2\le\id+(-\ad_C^2-\id)_+$ over the given orthonormal family.
\end{proof}

\subsection{High frequencies and four-dimensional projections}
Write $\mathcal K=\mathcal L^\perp=\operatorname{span}\{E_i\}\oplus\bigoplus_{i<j}L^-_{ij}$ and
$Y=\N{\Pi_{\mathcal K}U'\Pi_{\mathcal K}}$, where $\Pi_{\mathcal K}$ is the orthogonal projection.
Regard each unordered pair $ij$ as an edge $e$, and set $z_*=\sigma_1+\sigma_2=\max_e z_e$.
Only frequencies whose product with the largest frequency exceeds $H$ can contribute to the excess over $H\N{U'}^2$ in \eqref{m:row}. Set
\begin{equation}\label{m:F}
 \mathcal F=\{e:z_*z_e>H\},\qquad Z=\operatorname{diag}(z_e)_{e\in\mathcal F}.
\end{equation}
Via $\Psi$, compress $U'$ to the real subspace $\Psi(\mathbb C^{\mathcal F})$ and
let $D$ be the complex-linear part of the compression in these coordinates.
Then $D$ is Hermitian and satisfies the following bound, with the complex trace on the right.
\begin{equation}\label{m:excess}
 2w(c-w)-H(1-w^2)+\tfrac14Y^2
 \le 2\tr(ZDZD-HD^2).
\end{equation}
To prove \eqref{m:excess}, subtract $H$ times the squared norm of each block from its contribution to the inner product in \eqref{m:row}.
On $\mathcal K$, all rotation frequencies are at most one, so the resulting contribution is at most $-Y^2/4$.
For the rectangular blocks between $\mathcal K$ and $\mathcal L$, the product of the frequencies is at most $\sigma_1(\sigma_1+\sigma_2)\le H$.
Here and below we complete the square using
\[
  x(x+y)=\tfrac54x^2+y^2-(x/2-y)^2\le H(x^2+y^2).
\]

On $\mathcal L$, conjugation by the complex structure is an orthogonal involution that splits real-linear operators into complex-linear and antilinear parts.
For maps from $L_f^+$ to $L_e^+$, the transformation $X\mapsto JXJ^*$
acts on these parts by multiplication by $z_ez_f$ and $-z_ez_f$, respectively. Thus we retain an upper bound when we discard the antilinear part and
the rows and columns outside $\mathcal F$. Within the resulting complex-linear submatrix $D$, we retain even the entries for which $z_ez_f\le H$.
As a real operator, $D$ has squared Hilbert--Schmidt norm twice its squared complex Hilbert--Schmidt norm. This proves \eqref{m:excess}.

To relate \eqref{m:excess} to four-dimensional Weyl projections, we first show that every nonzero two-form in the complex coordinate subspace indexed by $\mathcal F$ is decomposable.
Li and Petersen \cite[Lemma~3.2]{LiPetersenT} used the fact that the
edges with $z_e>1$ intersect pairwise. For an earlier selection of
frequencies with a different threshold, see Ge \cite{Ge}.
For the choice in \eqref{m:F}, suppose that $e,g$ are disjoint.
Then $z_e+z_g\le z_*+\sigma_3+\sigma_4$ and $z_*^2+(\sigma_3+\sigma_4)^2\le2$.
Completing the square as before, we find
\[
  z_*(z_e+z_g)\le z_*(z_*+\sigma_3+\sigma_4)\le 2H .
\]
Thus any two edges in $\mathcal F$ intersect. Consequently, every unit two-form $\xi$ in this coordinate subspace satisfies
$\xi\wedge_{\mathbb C}\xi=0$ and hence can be written as $\xi=x\wedge_{\mathbb C}y$ for a complex orthonormal pair $x,y$.
To see this, reorder the coordinates so that $\xi_{12}\ne0$. Since the exterior square vanishes,
$\xi_{12}\xi_{ij}=\xi_{1i}\xi_{2j}-\xi_{1j}\xi_{2i}$.
We can now read off the two factors, orthonormalize them, and absorb the phase into one factor.

This decomposition allows us to estimate the complex Rayleigh quotient of $D$ using the self-dual block on a real four-plane.
For $\xi=x\wedge_{\mathbb C}y$ as above, set $S=(x\wedge Ix+y\wedge Iy)/\sqrt2$ and write
\begin{equation}\label{m:ray}
 t=\ip{Z\xi}{\xi}_{\mathbb C}
   =\sum_i\sigma_i(|x_i|^2+|y_i|^2),\quad
 a_\xi=\ip{US}S,\quad b_\xi=\ip{D\xi}\xi_{\mathbb C}.
\end{equation}
The first identity follows from $\sum_j|x_i y_j-x_j y_i|^2=|x_i|^2+|y_i|^2$.
Both summands in $S$ are fixed by $I\wedge I$, so $S\in\mathcal K$. Also, $\ip BS=t/\sqrt2$.
As $U'B=0$, the quadratic form of $U'$ evaluated at $S$ depends only on $S-\ip BS B$
and is therefore at least $-Y(1-t^2/2)$. Adding back the contribution of $wB\otimes B$, we obtain
\begin{equation}\label{m:lower}
 a_\xi\ge A_Y(t):=(w_0+Y)t^2/2-Y .
\end{equation}
Consider the four-plane with oriented orthonormal frame $x,Ix,y,Iy$. In the space of self-dual two-forms on this four-plane,
the orthogonal complement of $S$ is precisely $\Psi(\mathbb C\xi)$ from \eqref{m:Psi}.
Since the plane $\Psi(\mathbb C\xi)\subset\mathcal L$ is orthogonal to $B$, the compressions of $U$ and $U'$ to this plane agree. The antilinear part has zero real trace,
so the real trace of the compression is $2b_\xi$. The trace-free part of the self-dual block has squared norm at least $2(a_\xi-b_\xi)^2/3$,
so by \eqref{a:basic-bounds} we have $|a_\xi-b_\xi|\le\sqrt{3/2}\cdot0.487<G$.

Let $R$ be the orthogonal projection onto this four-plane. In a frame
whose first four vectors span the plane, \eqref{a:Tdef} and the first
Bianchi identity give
\[
 \ip{AR}R_{\rm F}
    =\sum_{i,j=1}^4 U_{ijij}
    =2\sum_{1\le i<j\le4}U_{ijij}
    =4(a_\xi+2b_\xi).
\]
Indeed, the self-dual and anti-self-dual blocks have equal traces, and the
trace of the former is $a_\xi+2b_\xi$. Since $A(\id)=0$ and
$\N{R-4\id/N}_{\rm F}^2=4(1-4/N)$, we obtain
\begin{equation}\label{m:upper}
 a_\xi+2b_\xi\le(1-4/N)\lambda_{\max}(A)\le L,\qquad L=5c/8 .
\end{equation}
Indeed, in case A of \eqref{m:cases}, $0.622<5/8$. In case B, $N\le14$ and $(5/7)\cdot0.634<5/8$.
Combining \eqref{m:lower} and \eqref{m:upper} with $|a_\xi-b_\xi|<G$, we find
\begin{equation}\label{m:interval}
 A_Y(t)-G\le b_\xi\le (L-A_Y(t))/2 .
\end{equation}

\subsection{Spectral decomposition and counting at high frequencies}
If $\mathcal F$ is empty, the right-hand side of \eqref{m:excess} vanishes and the sums below are empty. Otherwise, $Z$ is positive definite.
Choose an orthonormal eigenbasis $\eta_j$ of the Hermitian matrix $Z^{1/2}DZ^{1/2}$ and, in the notation of \eqref{m:ray}, set
\begin{equation}\label{m:decomp}
 t_j=\ip{Z\eta_j}{\eta_j}_{\mathbb C},\qquad
 \xi_j=Z^{1/2}\eta_j/\sqrt{t_j},\qquad r_j=b_{\xi_j}.
\end{equation}
Then $\N{\xi_j}=1$ and $\ip{Z\xi_j}{\xi_j}_{\mathbb C}=\N{Z\eta_j}^2/t_j\ge t_j$.
Since $A_Y$ is increasing on the positive half-line, it follows from \eqref{m:interval} that
$A_Y(t_j)-G\le r_j\le(L-A_Y(t_j))/2$. We also have
\begin{equation}\label{m:trace}
 \tr(ZDZD)=\sum_j t_j^2r_j^2,\qquad \tr D^2\ge\sum_j r_j^2 .
\end{equation}
The first identity holds because the eigenvalues of $Z^{1/2}DZ^{1/2}$ are $t_jr_j$.
To prove the second assertion, let $X$ be the invertible matrix with columns $\xi_j$ and set $K=X^*X$.
By the choice of eigenbasis, $R_0=X^*DX=\operatorname{diag}(r_j)$, and $K_{jj}=1$.
In an orthonormal eigenbasis of $K$, write $\lambda_i$ for its eigenvalues and $\rho_{ij}$ for the entries of $R_0$. Since $\lambda_i+\lambda_j+1/(\lambda_i\lambda_j)\ge3$,
\[
\begin{aligned}
 \tr D^2&=\tr(K^{-1}R_0K^{-1}R_0)
 =\sum_{i,j}\frac{|\rho_{ij}|^2}{\lambda_i\lambda_j}\\
 &\ge\sum_{i,j}(3-\lambda_i-\lambda_j)|\rho_{ij}|^2
 =3\tr R_0^2-2\tr(KR_0^2)=\tr R_0^2 .
\end{aligned}
\]
In the last step we return to the original coordinates, in which $R_0$ is diagonal. This estimate places no restriction on the signs of the $r_j$.

By the proof of Lemma~\ref{m:lp-lemma}, the sum frequencies satisfy $\sum_e(z_e^2-1)_+\le1$.
Thus for every index set $\mathcal I$,
\begin{equation}\label{m:count}
 \sum_{j\in \mathcal I}(t_j^2-1)
 \le\sum_{j\in \mathcal I}\ip{(Z^2-\id)\eta_j}{\eta_j}_{\mathbb C}
 \le\tr\big((Z^2-\id)_+\big)\le1 .
\end{equation}
Taking $\mathcal I=\{j:t_j^2>H\}$ and recalling that $H=1+1/4$, we see that there are at most three such indices.

\subsection{An upper bound for the high-frequency contribution}

\begin{proof}[Proof of Proposition~\ref{m:positive}]
Recall that we have assumed $w\ge w_0=13/20$. By \eqref{a:ad-bound}
and \eqref{m:row}, $2w(c-w)\le 2(1-w^2)$, or equivalently $wc\le1$.
In particular, $c\le20/13$.
For fixed $c,Y$, the left-hand side of \eqref{m:excess} is strictly increasing in $w$ because $c>(2-H)w$. Set
\[
 f=2w_0(c-w_0)-H(1-w_0^2),\qquad
 g=G-\tfrac58w_0,\qquad \ell=L-\tfrac58w_0 .
\]
If $s=t_j^2>H$, the bounds following \eqref{m:decomp} read
$-r_j\le G-A_Y(t_j)$ and $2r_j\le L-A_Y(t_j)$.
For $m>0$, we have
\begin{equation}\label{m:single}
 (s-H)(b-ms)_+^2\le\frac{4(b-mH)_+^3}{27m}.
\end{equation}
When $b\le ms$, the left-hand side vanishes. If $b>ms$, apply the arithmetic--geometric mean inequality to $m(s-H),(b-ms)/2,(b-ms)/2$.
Take $m=(w_0+Y)/2$ and substitute $G+Y$ and $L+Y$ in turn for $b$.
By \eqref{m:trace} and \eqref{m:count}, at most three positive terms $2(s-H)r_j^2$ require the estimate \eqref{m:single}.
In \eqref{m:excess}, we use this upper bound on the right and replace
$w$ by $w_0$ on the left. Thus
\begin{equation}\label{m:last}
 (f+Y^2/4)(w_0+Y)\le \frac{16}9
 \max\big\{(g+3Y/8)^3,\ (\ell+3Y/8)^3/4\big\}.
\end{equation}
It suffices to compare the two sides at $c=1.236$. Indeed, $0\le Y\le1$ and
$\ell=5(c-w_0)/8$. On $1.236\le c\le20/13$, $0<\ell+3Y/8<1$.
For fixed $Y$, the derivatives of the two branches on the right with
respect to $c$, including the common factor, are $0$ and
$\tfrac56(\ell+3Y/8)^2<5/6$. The derivative on the left is larger than
both, since $2w_0(w_0+Y)\ge169/200>5/6$.

At $c=1.236$, we have $f=0.039925,\ g=31/160,\ \ell=0.36625$, so
$g^2<f,\ \ell^2<27f/8$. For either choice $b=g,\ell$, the Cauchy--Schwarz inequality gives
\[
 (b+3Y/8)^2\le(f+Y^2/4)(b^2/f+9/16).
\]
Divide \eqref{m:last} by $f+Y^2/4$. Since $g<1/5$ and $\ell<11/30$,
the two expressions on the right are strictly less than the respective bounds
\[
 \frac{25}9\left(\frac15+\frac38Y\right),\qquad
 \frac74\left(\frac{11}{30}+\frac38Y\right).
\]
The differences between the left-hand side $13/20+Y$ and these bounds are
$17/180-Y/24$ and $1/120+11Y/32$. Both are positive on $[0,1]$,
contrary to \eqref{m:last}.
\end{proof}

\section{Partial spectral sums and fourth moments in dimensions twelve and thirteen}\label{sec:extra}
In case B of \eqref{m:cases}, we need bounds on partial spectral sums in addition to the individual eigenvalue bounds.
We return to $\mathbb R^n$ and sum the critical point equations over
several eigendirections. Since the trilinear form associated with the Lie
bracket is alternating, a single Weyl projection suffices to bound the
terms involving these directions and their brackets.

\begin{prop}[Partial sums of the eigenvalues on two-forms]\label{r:prefix-prop}
Suppose that $n\in\{12,13\}$, that $U$ is a global maximizer of $\Phi$ on the unit sphere in $\W_n$, and that $U\notin O(n)\cdot U_*$.
List the eigenvalues $w_i$ of $U$ on $\Lambda^2\mathbb R^n$ in nonincreasing order, counting multiplicities. Then
\begin{equation}\label{r:bounds}
 w_1+w_2<1.136,\qquad w_1+w_2+w_3<1.4724 .
\end{equation}
\end{prop}
In the proof we first decompose $[B_i,B_j]$ into its components in the span of the chosen eigendirections and in the orthogonal complement.
Keeping track of the direction of the latter component allows us to estimate the mixed terms in the critical point equation by a Weyl projection.

\subsection{A joint compression estimate on the span of the leading eigenforms}

Take $k\in\{2,3\}$ and let $B_1,\ldots,B_k$ be orthonormal eigenforms for $w_1,\ldots,w_k$.
With $i,j$ ranging from $1$ to $k$, set
\begin{equation}\label{r:data}
 V=\operatorname{span}\{B_i\},\quad L=V^\perp,\quad
 S=\sum_i w_i,\quad S_2=\sum_i w_i^2,\quad X_{ij}=\Pi_L[B_i,B_j] .
\end{equation}
Here $\Pi_V$ and $\Pi_L$ are orthogonal projections in $\Lambda^2\mathbb R^n$.
We extend operators on $L$ by zero on $V$ when needed.
Set $U'=U|_L$ and $J'_i=\Pi_L\ad_{B_i}|_L$, and write
$h=\sum_{i<j}w_iw_j\N{\Pi_V[B_i,B_j]}^2$.
By keeping the component of $[B_i,B_j]$ in $L$ as a vector, we can prove the bound
\begin{equation}\label{r:sum}
 \begin{aligned}
 cS-S_2\le{}&h+\tfrac{k+1}{2}(1-S_2)\\
 &+\sum_{i<j}\left((w_i+w_j)\ip{U'X_{ij}}{X_{ij}}-\tfrac12\N{U'X_{ij}}^2\right).
 \end{aligned}
\end{equation}

We adapt the argument of Li and Petersen \cite[Lemma~3.3]{LiPetersenT}
for estimating the rectangular blocks.
For $J=\ad_C$, their estimate requires $C$ to belong to the chosen subspace. Here $C$ is a unit two-form in $L=V^\perp$,
so we apply Lemma~\ref{m:lp-lemma} to an orthonormal basis of $V+JV$.
Since $\dim(V+JV)\le2k$, the orthogonal compression of $J$ to this space has squared Hilbert--Schmidt norm at most $2(k+1)$.
Write the compression in blocks relative to $V$ and its orthogonal
complement in $V+JV$. Keep the diagonal block on $V$ and both
off-diagonal blocks, which are negative transposes of one another.
Half the sum of the squared Hilbert--Schmidt norms of these three
blocks is therefore at most $k+1$, that is,
\begin{equation}\label{r:compress}
 \sum_i\N{J'_i C}^2+\sum_{i<j}\ip{X_{ij}}C^2\le k+1 .
\end{equation}
Here $JB_i\in V+JV$ and, by \eqref{r:data}, $\Pi_L JB_i=-J'_iC$ and $\ip{JB_i}{B_j}=\ip C{X_{ij}}$.

Now sum the critical point equations \eqref{a:station} for $i\le k$.
Group the terms according to the two input directions of $U^\#$. When
both lie in $V$, the total contribution is $h$ by the alternating
property of the bracket pairing.
When exactly one lies in $V$, each pair $i<j$ contributes $(w_i+w_j)\ip{U'X_{ij}}{X_{ij}}$.
When both lie in $L$, we use skew-adjointness and the Cauchy--Schwarz inequality to obtain
\[
 \tfrac12\sum_i\ip{J'_i U'(J'_i)^*}{U'}
 \le\tfrac12\sum_i\N{J'_i U'}^2
 \le\tfrac{k+1}2(1-S_2)-\tfrac12\sum_{i<j}\N{U'X_{ij}}^2 .
\]
For the last inequality, apply \eqref{r:compress} to each vector in
an orthonormal eigenbasis of $U'$. Weight each inequality by the square
of the corresponding eigenvalue and sum, using $\N{U'}^2=1-S_2$.
Adding the three contributions proves \eqref{r:sum}.

\subsection{Joint Weyl projection for eigendirections and their Lie brackets}

Write $\rho=1/(n-2)$ and $a=1/6-\rho$.
We first compute the Weyl projection of a positive semidefinite operator. Let $\mathcal D=\sum_\alpha F_\alpha\otimes F_\alpha$,
where the forms $F_\alpha\in\Lambda^2\mathbb R^n\simeq\mathfrak{so}(n)$ need not be orthonormal.
Define $C_{\mathcal D}=-\sum_\alpha F_\alpha^2$ and
$\Omega_{\mathcal D}=\sum_\alpha F_\alpha\wedge F_\alpha$.
If $\Pi_{\W}$ denotes orthogonal projection onto the space of Weyl curvature operators, then
\begin{align}
 \N{\Pi_{\W}\mathcal D}^2
  ={}&(1-2\rho)\N{\mathcal D}^2
        +\frac{2\rho}{n-1}(\tr\mathcal D)^2
        -\rho\sum_{\alpha,\beta}\N{[F_\alpha,F_\beta]}^2
        -a\N{\Omega_{\mathcal D}}^2 .\label{r:weyl}
\end{align}

We use the orthogonal decomposition of the space of self-adjoint
endomorphisms of $\Lambda^2\mathbb R^n$ into the scalar, trace-free Ricci,
Weyl, and four-form summands \cite{BK1978,BW2008}.
For a four-form $\omega$, the corresponding matrix $(\omega_{ij,kl})$ on two-forms
has squared Hilbert--Schmidt norm $6\N{\omega}_{\Lambda^4}^2$ and inner product
$\ip{\omega}{\Omega_{\mathcal D}}_{\Lambda^4}$ with $\mathcal D$.
Thus the four-form component of $\mathcal D$ has squared norm $\N{\Omega_{\mathcal D}}_{\Lambda^4}^2/6$.
After we remove this component, the remaining operator satisfies the first
Bianchi identity and still has Ricci contraction $C_{\mathcal D}$.
By \eqref{intro:decomp}, the sum of the squared norms of its trace-free
Ricci and scalar components is
\begin{equation}\label{r:ricci}
 \rho\N{C_{\mathcal D}-(2\tr\mathcal D/n)\id}^2+
 \frac{(2\tr\mathcal D)^2}{2n(n-1)}
 =\rho\N{C_{\mathcal D}}^2-\frac{2\rho}{n-1}(\tr\mathcal D)^2 .
\end{equation}
We can also compute $\N{C_{\mathcal D}}^2$ by summing \eqref{a:pair}
over all ordered pairs $(F_\alpha,F_\beta)$. This gives
\begin{equation}\label{r:paired}
 \N{C_{\mathcal D}}^2+\N{\Omega_{\mathcal D}}^2
   =2\N{\mathcal D}^2+\sum_{\alpha,\beta}\N{[F_\alpha,F_\beta]}^2.
\end{equation}
Subtracting the squared norm of the four-form component and \eqref{r:ricci} from $\N{\mathcal D}^2$, then using \eqref{r:paired} to eliminate $\N{C_{\mathcal D}}^2$, proves \eqref{r:weyl}.

Take a positive semidefinite operator $Y$ on $L$ and extend it by zero on $V$. Apply the formula above to $\mathcal D=\Pi_V+Y$.
Write $Y$ as a sum of terms $F\otimes F$. For each $F$, we estimate the
norms of the brackets $[B_i,F]$ from below by projecting them onto $V$. Thus
\begin{equation}\label{r:mixed}
 \sum_i\N{[B_i,F]}^2\ge\sum_{i,j}\ip{F}{[B_j,B_i]}^2
  =2\sum_{i<j}\ip{F}{X_{ij}}^2 .
\end{equation}
In \eqref{r:weyl}, the mixed terms corresponding to \eqref{r:mixed} occur in both orders.
Since $a>0$, we can bound the right-hand side from above by dropping
the four-form term and all bracket terms in which both factors come from $Y$.
Using $S+\tr(U'Y)=\ip U{\Pi_{\W}\mathcal D}$ and $\N U=1$, we obtain
\begin{equation}\label{r:project}
 \begin{aligned}
 (S+\tr(U'Y))^2
 &\le\N{\Pi_{\W}\mathcal D}^2\\
 &\le (1-2\rho)(k+\N Y^2)+\frac{2\rho}{n-1}(k+\tr Y)^2\\
 &\quad-2\rho\sum_{i<j}\N{[B_i,B_j]}^2-4\rho\sum_{i<j}\ip{YX_{ij}}{X_{ij}} .
 \end{aligned}
\end{equation}

\subsection{The sum of the three largest eigenvalues}
Take $k=3$ and suppose that $S\ge S_*=1.4724$.
In this subsection only, write $z=S^2/3$ and $d=\ip{[B_2,B_3]}{B_1}$.
By alternation, the projections of the three brackets onto $V$ all have squared norm $d^2$, so $h=d^2(S^2-S_2)/2$.
For cyclic permutations $(i,j,l)$, write $X_i=X_{jl}$.
In \eqref{r:sum}, decompose $S-w_i=2S/3+(S/3-w_i)$.
The second coefficient measures how far each eigenvalue is from the
mean. Completing the square in the corresponding vector terms, we find
\[
 \sum_i\big((S/3-w_i)\ip{U'X_i}{X_i}-\tfrac12\N{U'X_i}^2\big)
 \le\tfrac12\sum_i(w_i-S/3)^2\N{X_i}^2
 \le(1-d^2/2)(S_2-z).
\]
In the last step we used $\N{X_i}^2\le2-d^2$ from \eqref{a:ad-bound} and
$\sum_i(w_i-S/3)^2=S_2-z$. With this estimate, \eqref{r:sum} becomes
\begin{equation}\label{r:upper}
 cS+z-2+d^2(S_2-z)\le zd^2+\frac{2S}3\sum_i\ip{U'X_i}{X_i}.
\end{equation}

Let $D_X=\sum_iX_i\otimes X_i$ and take $Y=\lambda D_X$ in \eqref{r:project}, with
$\lambda=2\rho/z$. Since $\operatorname{rank}Y\le3$, we have $(\tr Y)^2\le3\N Y^2$.
Also, $\N{[B_j,B_l]}^2=d^2+\N{X_i}^2$ and $\sum_i\ip{YX_i}{X_i}=\lambda\N{D_X}^2$,
so the sum of all terms involving $D_X$ on the right is at most
\[
  2\rho\left(\frac{6\lambda}{n-1}-1\right)\tr D_X
   +\lambda(\lambda-4\rho)\N{D_X}^2\le0 .
\]
Here we used $z>1/2$, which implies $\lambda<4\rho$ and $6\lambda<n-1$.
Dropping the square of $\tr(U'Y)$ on the left, we obtain
\begin{equation}\label{r:three-proj}
 S^2+2\lambda S\sum_i\ip{U'X_i}{X_i}\le K-6\rho d^2,\qquad
 K=3-6\rho+\frac{18\rho}{n-1}.
\end{equation}
Multiply \eqref{r:three-proj} by $z/(6\rho)$ and combine it with
\eqref{r:upper}. All terms involving $d^2$ cancel except for the
nonnegative term $d^2(S_2-z)$ on the left. We drop this term to obtain
\begin{equation}\label{r:psi}
 \psi_c(S):=cS+z-2-\frac{z(K-S^2)}{6\rho}\le0 .
\end{equation}
However, $2S_*^2>K$, so $S^2(K-S^2)$ is strictly decreasing on $S\ge S_*$ and $\psi_c$ is strictly increasing.
For $n=12,13$ take $c_*=1.236,1.2483$, respectively. In both cases $c_*<\theta_n\le c$.
Set $q=S_*^2=2.16796176$.
For $K=141/55$ and $K=57/22$, respectively, we compute from \eqref{r:psi} that
\[
 \psi_{c_*}(S_*)=c_*S_*-2+
 \begin{cases}
 q(5q/9-12/11),&n=12,\\
 q(22q-45)/36,&n=13 .
 \end{cases}
\]
In dimension twelve, $c_*S_*>1.8$ and $q>2.16$, so the last term exceeds $0.2$.
In dimension thirteen, $c_*S_*>1.8379$ and $q(22q-45)>2.1679\cdot2.693>36\cdot0.1621$.
Thus in both dimensions $\psi_c(S)\ge\psi_{c_*}(S_*)>0$, contrary to \eqref{r:psi}.

\subsection{The sum of the two largest eigenvalues}
Take $k=2$ and suppose that $\bar w=S/2\ge \bar w_0=0.568$.
Since $[B_1,B_2]\perp V$, we have $h=0$. Write $X_{12}=\sqrt x Z$,
where $x=\N{[B_1,B_2]}^2$ and $Z\in L$ is a unit vector, chosen arbitrarily if $x=0$.
Set $y=\ip{U'Z}Z$. Since $S_2\ge2\bar w^2$ and $\N{U'Z}^2\ge y^2$,
\eqref{r:sum} implies
\begin{equation}\label{r:two-row}
 0<R:=c\bar w+\bar w^2/2-3/4\le xP,\qquad P=y(\bar w-y/4).
\end{equation}
The strict lower bound follows from $c>1.236$ and $\bar w\ge \bar w_0$, so $x,P>0$.
With $Y=Z\otimes Z/2$, inequality \eqref{r:project} reads
\begin{equation}\label{r:two-proj}
 (2\bar w+y/2)^2+4\rho x\le B,\qquad
 B=\tfrac94(1-2\rho)+\frac{25\rho}{2(n-1)}\le\frac{511}{264}.
\end{equation}
Using \eqref{r:two-row} and the arithmetic--geometric mean inequality for $4\rho x$ and $14P/5$,
then eliminating $x$ by \eqref{r:two-proj} and completing the square in $y$, we obtain
\[
 \sqrt{\tfrac{224}5\rho R}
 \le4\rho x+\tfrac{14}5P
 \le B-4\bar w^2+\tfrac45\bar w y-\tfrac{19}{20}y^2
 \le\tfrac{511}{264}-\tfrac{364}{95}\bar w_0^2<\tfrac7{10}.
\]
On the other hand, for $\bar w_0=0.568$ and the values of $c_*$ from
the preceding subsection,
\[
 640\rho R\ge\frac{640}{n-2}\big(c_*\bar w_0+\bar w_0^2/2-3/4\big)>7 .
\]
For the last step, compare the quantity in parentheses with $70/640$ in dimension twelve and with $77/640$ in dimension thirteen.
Hence $\sqrt{224\rho R/5}>7/10$, a contradiction. This proves Proposition~\ref{r:prefix-prop}.

\subsection{Upper bounds for two fourth moments}\label{d:mass}
We now restrict attention to case B of \eqref{m:cases}, where $n\in\{12,13\}$ and $1.236<c<1.2616$.
In this case $\lambda_{\max}(A)<\alpha c$ with $\alpha=0.634$, where $A$ is the restriction of $T$ to symmetric matrices in \eqref{a:Tdef}.
By \eqref{a:basic-bounds}, the sectional curvatures lie in $[-k,K]=[-0.253,0.510]$,
and the squared norm of the Weyl projection associated with any four-plane is at most $J_4=0.301$.
Combining Propositions~\ref{m:positive} and~\ref{r:prefix-prop} with \eqref{a:basic-bounds},
we obtain the following bounds for the eigenvalues in nonincreasing order.
Here $Y=0.37$, and we retain $w_0=13/20$ from Section~\ref{sec:mix}.
\begin{equation}\label{d:spectral}
 -Y\le w_i\le w_0,\qquad w_1+w_2\le 1.136,\qquad w_1+w_2+w_3\le 1.4724.
\end{equation}
These partial sum bounds will control $\tr U^4$. For $\tr M^2$, we derive analogous partial sum bounds using traces of compressions to subspaces.

\begin{prop}[Upper bounds for fourth moments in low dimensions]\label{d:moments}
Suppose that $U$ satisfies the hypotheses of Proposition~\ref{r:prefix-prop} and that $c=\Phi(U)$ falls under case B of \eqref{m:cases},
so that $1.236<c<1.2616$. Then the two fourth moments defined in \eqref{a:momentdef} satisfy
\begin{equation}\label{d:M}
 m=\tr M^2<1.06,\qquad u=\tr U^4<0.277 .
\end{equation}
\end{prop}
\begin{proof}
Both estimates use the following observation. Suppose that $x,y$ are nonnegative, nonincreasing vectors satisfying
$\sum_{i\le j}x_i\le\sum_{i\le j}y_i$ for each $j$. Setting $x_{N+1}=0$, where $N$ is the length of the vectors, we obtain
\[
 \ip{x}{y-x}=\sum_{j=1}^N(x_j-x_{j+1})\sum_{i=1}^j(y_i-x_i)\ge0 .
\]
Thus $\N x^2\le\ip xy\le\N x\N y$.

We first apply this comparison to the squared eigenvalues on two-forms. In the notation of \eqref{d:spectral}, let $t=w_3$ and $b=1.136-w_0$.
Suppose first that $t\le Y$. Only $w_1,w_2$ can have absolute value greater than $Y$, and any such eigenvalue is positive.
Since $Y<b$, $w_1\le w_0$, and $w_1+w_2\le w_0+b$, the partial sums of the two largest absolute values are bounded by the corresponding partial sums of $(w_0,b)$.
The sum of their squares is therefore at most $w_0^2+b^2$. From the third term onward, each square is at most $Y^2$.
Since $\sum_i w_i^2=1$, the partial sums of the decreasing rearrangement of $w_i^2$ are bounded by those of the vector
\[
 (w_0^2,b^2,Y^2,Y^2,1-w_0^2-b^2-2Y^2,0,\ldots,0).
\]
The fifth entry is $0.067504$. By the partial sum comparison, $u$ is bounded above by the squared norm of this vector, so $u<0.277$.

Now suppose that $t>Y$ and write $q=w_1,\ b'=w_2$. If $q\le21/40$, then $u\le q^2<0.277$.
Otherwise, relax the bound $1.4724$ in \eqref{d:spectral} to $59/40$ and set $\tau=(59/40-q)/2$.
Then $Y<t\le b'$, $b'+t\le2\tau$, and $\tau<19/40<9Y/7$, so
\begin{equation}\label{d:tail}
 q^2+\frac{4\tau}{\tau+t}(b')^2
 \le q^2+\frac94(b')^2
 \le\frac{13}{16}(q+b')^2
 \le\frac{13}{16}\left(\frac{59}{40}-Y\right)^2<1 .
\end{equation}
After clearing denominators, the second inequality reduces to $(q-b')(23b'-3q)\ge0$, which follows from $Y<b'\le q\le w_0$.
From the third eigenvalue onward, all absolute values are at most $t$. Using $b'-t\le2(\tau-t)$ and \eqref{d:tail}, we obtain
\[
\begin{aligned}
 u&\le q^4+(1-q^2)t^2+(b')^2(b'+t)(b'-t)\\
  &\le q^4+(1-q^2)t^2+4\tau(b')^2(\tau-t)\le q^4+(1-q^2)\tau^2 .
\end{aligned}
\]
The final expression has second derivative $12q^2-2\tau^2+4q\tau+(1-q^2)/2>0$ with respect to $q$.
At $q=21/40$ and $q=w_0$, we have $\tau=19/40$ and $\tau=33/80$, respectively.
The expression takes the values $7661/32000$ and $141707/512000$ at
these endpoints. Both are less than $0.277$, so by convexity the same
strict bound holds throughout the interval.

To make the same comparison for the eigenvalues of $M$, we need to estimate the traces of the compressions of $M$ to subspaces of dimensions one through four.
We first bound the largest eigenvalue of $M$.
Given a unit vector $e=e_0$, write the block decomposition relative to $(e\wedge e^\perp)\oplus\Lambda^2e^\perp$ as
$U=\left(\begin{smallmatrix}L&B_0\\B_0^{\mathsf T}&F_0\end{smallmatrix}\right)$,
choosing an orthonormal frame in $e^\perp$ so that $L=\operatorname{diag}(a_i)$. Using square brackets for the sum of the squares of the matrix entries,
write $X=[L]$ and $Z=[B_0]$. Since the Ricci contraction vanishes,
$\tr L=0$ and $\operatorname{Ric}F_0=-L$. By \eqref{intro:decomp}
on $e^\perp$, we have $[F_0]\ge X/(n-3)$, so
\begin{equation}\label{d:energy}
 1\ge1.1X+2Z,\qquad \ip{Me}e=X+Z.
\end{equation}
Extend $L$ by zero to $\mathbb R^n$. For each ordered triple $(i,j,l)$ with $1\le i,j,l\le n-1$,
set $(x,y,z)=(U_{0ijl},U_{0jli},U_{0lij})$.
Multiply the $0i,0i$ component of the critical point equation
\eqref{a:station} by $a_i$ and sum over $i$. The result is
\begin{equation}\label{ray}
 cX=\tr L^3+\ip{A(L)}L+\tfrac12\sum_{i,j,l}a_i(x^2+2yz).
\end{equation}
Indeed, $(U^2)_{0i,0i}=a_i^2+\tfrac12\sum_{j,l}x^2$,
and the first term of $U^\#$ contributes $A(L)_{ii}$. In the second term
the summands with $j=0$ or $l=0$ vanish by antisymmetry, and the remaining
sum is $-\sum_{j,l}U_{0jil}U_{0lij}=\sum_{j,l}yz$.
By the first Bianchi identity, $x+y+z=0$. Thus $x^2+2yz$ and its two cyclic permutations sum to zero,
and each has absolute value at most $x^2+y^2+z^2$.
For three real numbers with sum zero, the sum of their positive parts equals the largest of their absolute values.
We average the last term in \eqref{ray} over the three cyclic permutations.
Since $a_i\in[-k,K]$,
\begin{equation}\label{d:cyclic}
 \tfrac12\sum_{i,j,l}a_i(x^2+2yz)\le
 \tfrac{K+k}6\sum_{i,j,l}(x^2+y^2+z^2)=(K+k)Z .
\end{equation}
The sum runs over all ordered triples, so the calculation also covers terms with repeated indices.

Set $h=\alpha c$. The operator $h\id-A$ on symmetric matrices is positive semidefinite.
Apply the corresponding Cauchy--Schwarz inequality to $ee^{\mathsf T}-\id/n$ and $L$.
Since $A(ee^{\mathsf T})=L$, $\tr L=0$, and $Le=0$, the inequality reduces to
$X^2\le h(1-1/n)(hX-\ip{A(L)}L)$, or equivalently $\ip{A(L)}L\le hX-X^2/(h(1-1/n))$.
We also need a bound on $\tr L^3$. Summing the nonnegative quantities
$(K-a_i)(a_i+X/((n-1)K))^2$ over $i$, we find
$\tr L^3\le KX-X^2/((n-1)K)$.
Note that $h<4/5$, $13/(12h)+1/(12K)>3/2$, and $(1-\alpha)c-K>-0.06$.
Substituting the preceding two bounds into \eqref{ray} and using \eqref{d:cyclic} and \eqref{d:energy}, we obtain
\[
 \tfrac32X^2-0.06X\le(K+k)Z\le\tfrac12(K+k)(1-1.1X).
\]
At $X=2/5$, the left-hand side already strictly exceeds the right-hand side, and the difference is strictly increasing on $X\ge2/5$.
Hence $X<2/5$. By \eqref{d:energy}, we then have $\ip{Me}e\le0.5+0.45X<0.68$.

For subspaces of dimensions two, three, and four, a single counting argument suffices. We count the indices of each curvature component that lie in the chosen subspace.
Let $P$ be a subspace of dimension $l\in\{2,3,4\}$.
Relative to the decomposition $\Lambda^2P\oplus(P\wedge P^\perp)\oplus\Lambda^2P^\perp$, write
\[
 U=\begin{pmatrix}A&B&C\\ B^{\mathsf T}&D&E\\ C^{\mathsf T}&E^{\mathsf T}&F\end{pmatrix}.
\]
Here $A$ denotes only the upper left block. We count the indices in
$P$ and use $\N U=1$ to obtain
\begin{equation}\label{d:prefix}
 \begin{aligned}
 S(P):=\tr(M|_P)&=1+[A]+[B]-[E]-[F]\\
 &=\tfrac32+\tfrac12[A]-[C]-\tfrac12[D]-2[E]-\tfrac32[F].
 \end{aligned}
\end{equation}
Here $M|_P$ denotes the orthogonal compression. For example, exactly three indices of each component corresponding to $B$ and its transpose lie in $P$,
so these blocks contribute $3[B]$ to $S(P)$ and $2[B]$ to $\N U^2$.
Since the Ricci contraction vanishes, the partial trace of $D$ over the $P^\perp$ indices is $-R_A=-\operatorname{Ric}A$,
and $\tr F=\tr A$. By the Cauchy--Schwarz inequality for these two traces and the bound $n\le13$,
\begin{equation}\label{d:partial}
 [D]\ge\frac{\N{R_A}^2}{13-l},\qquad
 [F]\ge\frac{2(\tr A)^2}{(13-l)(12-l)}.
\end{equation}

When $l=2$, write $A=a$. Choose an orthonormal basis $e_1,e_2$ of $P$.
The compression of $U$ to $e_i\wedge e_i^\perp$ has spectrum in $[-k,K]$.
The polynomial $(K-x)(x+k)$ is nonnegative on this interval.
Evaluating the corresponding quadratic form at $e_1\wedge e_2$ and
summing over $i=1,2$ gives $[B]\le2(K-a)(a+k)$.
Complete $e_1,e_2$ to an orthonormal basis $e_1,\ldots,e_n$.
For $\{i,j\}=\{1,2\}$ and $3\le\nu\le n$, the Ricci contraction gives
$U_{ij,\nu j}=-\sum_{\tau=3}^n U_{i\tau,\nu\tau}$.
The term with $\tau=\nu$ vanishes, leaving at most $n-3\le10$ terms.
The row $(i,\tau)$ and the column $\{\nu,\tau\}$ of $E$ determine all
three indices, so distinct sums use disjoint sets of entries. Thus
$10[E]\ge[B]$ by the Cauchy--Schwarz inequality.
Substitute this estimate and \eqref{d:partial} into the first identity
in \eqref{d:prefix}. The resulting concave quadratic attains its maximum
at its vertex, so
\[
 S(P)-1\le \tfrac{54}{55}a^2+1.8(K-a)(a+k)<0.298 .
\]

When $l=3$, Hodge duality allows us to choose an orthonormal frame of $P$ in which $A$ is diagonal in the induced basis of two-forms,
with all three eigenvalues $a_i$ in $[-k,K]$. Set $\phi=\sum a_i,\ Q_0=\sum a_i^2$.
Then $\N{R_A}^2=Q_0+\phi^2$. Summing $(K-a_i)(a_i+k)\ge0$ over $i$, we find
$Q_0\le(K-k)\phi+3Kk$. Using the second identity in \eqref{d:prefix} and \eqref{d:partial}, then completing the square in $\phi$, we obtain
\[
 S(P)\le \tfrac32+0.45Q_0-\phi^2/12
 \le\tfrac32+1.35Kk+3\big(0.45(K-k)\big)^2<1.715 .
\]

When $l=4$, the four-dimensional curvature decomposition and the bound
on the Weyl projection imply $[A]\le J_4+\N{R_A}^2/2$.
By \eqref{d:partial}, $[D]\ge2([A]-J_4)/9$. Since $[A]+[D]\le1$,
we have $[A]\le(9+2J_4)/11$. Moreover, by \eqref{d:prefix},
$S(P)\le3/2+[A]/2-([A]-J_4)/9$. The right-hand side is increasing in
$[A]$, so $S(P)\le2-2(1-J_4)/11<15/8$.

Finally, take $P$ in turn to be the span of the first $l$ eigenvectors of $M$.
Since $M\ge0$ and $\tr M=2$, the four bounds above imply that the partial sums of the eigenvalues of $M$ in decreasing order
are bounded by the corresponding partial sums of $(0.68,0.618,0.417,0.16,0.125,0,\ldots,0)$.
A second summation by parts shows that $m\le0.68^2+0.618^2+0.417^2+0.16^2+0.125^2<1.06$.
\end{proof}

\section{Partial traces and spectral moments on symmetric matrices}\label{b:partial}
Sections~\ref{c:section} and~\ref{sec:mix} bound the spectra on symmetric matrices and two-forms separately.
To relate the two spectra, we study the partial trace of $A^2$ and the projections of $A^2$ onto mutually orthogonal subspaces.
For the rest of the algebraic argument, we work on the minimal support $V$ defined in \eqref{a:support}.
Write $r=\dim V$. By Lemma~\ref{a:five}, $r\ge6$. By definition of the support, $M$ is positive definite on $V$.
Fix an orthonormal basis $(e_j)_{j=1}^r$ of $V$ and write $\W(V)$ for the space of Weyl curvature operators on $V$.
Choose an orthonormal eigenbasis $(B_i)$ of $\Lambda^2 V$ for the restricted Weyl operator, with eigenvalues $w_i$.
We count the multiplicity of zero on this space as well.

Let $\mathcal H$ be the space of trace-free symmetric matrices on $V$, and let $I_0$ be its identity operator.
In the notation of \eqref{a:momentdef}, set
\begin{equation}\label{b:notation}
\begin{gathered}
 g=c^{-2},\qquad s=z/c,\qquad h=2-3s,\qquad d=\dim\mathcal H=r(r+1)/2-1,\\
 v=gm,\qquad y=gu,\qquad D=g\tr A^4,\qquad
 R=U^2,\qquad \omega=\Alt(R),\qquad f=g\N{\omega}^2 .
\end{gathered}
\end{equation}
Note that $v$ includes the contribution $4g/r$ from the scalar part of $M$.
Here and in the fourth-order trace calculations below, $R$ denotes the operator $U^2$ on two-forms. It need not satisfy the first Bianchi identity.
Let $\Alt$ denote the Bianchi map, the orthogonal projection from the
space of self-adjoint operators on two-forms onto the space of four-forms
\cite{BK1978,Poljsak}.
We use the Hilbert--Schmidt norm of $\omega$ as an operator on two-forms. Explicitly,
\begin{equation}\label{b:alternation}
 R_{ijkl}=\tfrac12\sum_{a,b}U_{ijab}U_{klab},\qquad
 \omega_{ijkl}=\tfrac13(R_{ijkl}+R_{iklj}+R_{iljk}).
\end{equation}
The second identity follows by alternating over the four indices.
For $\mathcal D$ as in \eqref{r:weyl}, each summand $F_\alpha\otimes F_\alpha$
contributes $(F_\alpha\wedge F_\alpha)/6$ to this alternation. Thus
\[
 (\Alt\mathcal D)_{ijkl}=\tfrac16(\Omega_{\mathcal D})_{ijkl},\qquad
 \N{\Alt\mathcal D}_{\rm HS}^2=\tfrac16\N{\Omega_{\mathcal D}}_{\Lambda^4}^2 .
\]
Here each independent entry of a four-form occurs six times in the
matrix on two-forms, as in the proof of \eqref{r:weyl}.

\subsection{An estimate for the cubic trace and a decomposition of the quartic trace}

\begin{prop}\label{b:partial-prop}
Suppose that $\alpha>0$ and $\lambda_{\max}(A)\le\alpha c$. Set
\begin{equation}\label{b:J-def}
 J=y-f-\frac{v-4g/r}{r-2}-\frac{2g}{r(r-1)} .
\end{equation}
Then $J\ge s^2$, $v\ge4g/r$, and
\begin{align}
 s&\ge \frac23-\alpha+\frac{3g}{d\alpha}
       +\frac{3r(v-4g/r)}{\alpha(r+4)(r-1)},\label{b:s-lower}\\
 D&\ge \frac{9g}{d}+\frac{9r(v-4g/r)}{(r+4)(r-2)}+\frac{h^2}{3}+3(J-s^2).
 \label{b:D-lower}
\end{align}
By \eqref{b:notation}, the last two terms on the right of \eqref{b:D-lower} sum to $4/3-4s+3J$.
\end{prop}

\begin{proof}
Both trace estimates use the same two orthogonal directions. We first compute their lengths and the projection coefficients,
then apply Bessel's inequality to $A$ and $A^2$ in turn.

We use the Frobenius inner product on matrices and on operators on matrix spaces. Operators on $\mathcal H$ are extended by zero on its orthogonal complement.
For operators on two-forms, we take the inner product in an orthonormal basis of two-forms. It equals one quarter of the full contraction.
For $X\in\mathcal H$, let $Z_X$ denote the orthogonal compression of $H\mapsto (XH+HX)/2$ to $\mathcal H$.
For any self-adjoint operator $B$ on two-forms, write $(T_B)_{ij,kl}=B_{ikjl}$.
If $B\in\W(V)$, then \eqref{a:Tdef} gives $T_B=A_B\oplus B$,
where $A_B=T_B|_{\mathcal H}$ and we omit the zero block in the scalar direction.
Since $\ip{T_B}{T_{B'}}=4\ip B{B'}$, for $B,B'\in\W(V)$ we have
\begin{equation}\label{b:weyl-isometry}
 (A_B)_{ij,kl}=B_{ikjl}-B_{ijkl}/2,\qquad
 \ip{A_B}{A_{B'}}=3\ip B{B'} .
\end{equation}
The second identity is the Weyl case of \cite[Corollary~4.5]{Fox} in our normalization.

For an operator $F$ on the full matrix space, write $(\partial F)_{ik}=\sum_j F_{ij,kj}$.
For a self-adjoint $F$ extended from $\mathcal H$, left and right
multiplication by $X$ contribute equally to the pairing. Thus
\[
 \tr F=\tr(\partial F),\qquad \ip F{Z_X}=\ip{\partial F}X.
\]
By \eqref{b:weyl-isometry} and the vanishing of the Ricci contraction, $\partial A_B=0$.
Moreover, $\partial I_0$ is invariant under the orthogonal group and has trace $d$, so $\partial I_0=(d/r)\id$.
Since $X$ is trace-free, the following three subspaces are mutually orthogonal.
\begin{equation}\label{b:orthogonal}
 \mathbb RI_0,\qquad \{Z_X:X\in\mathcal H\},\qquad
 \{A_B:B\in\W(V)\}.
\end{equation}

In a frame in which $X=\operatorname{diag}(x_i)$, the uncompressed operator has eigenvalues $x_i$ in the diagonal directions
and $(x_i+x_k)/2$ in the off-diagonal symmetric directions, for $i<k$.
Relative to $\mathbb R\id\oplus\mathcal H$, its scalar block vanishes.
With $\id/\sqrt r$ as the unit basis vector in the scalar direction,
the two off-diagonal blocks are the map $\mathbb R\to\mathcal H$ sending
$1$ to $X/\sqrt r$ and its adjoint. Since $\sum_i x_i=0$, we obtain
\begin{equation}\label{b:Z}
 \N{Z_X}^2=\frac{(r+4)(r-2)}{4r}\N X^2,\qquad
 \tr(AZ_X^2)=-\left(\frac14+\frac1r\right)\ip{AX}X .
\end{equation}
Indeed, the coefficient in the first identity comes from $(r+2)/4-2/r$.
For the second identity, note that the quadratic form of $A$ vanishes on the diagonal basis vectors and equals $-U_{ikik}$ on the off-diagonal symmetric unit basis vectors.
Before compression, the corresponding trace is $-\sum_{i<k}U_{ikik}(x_i+x_k)^2/4=-\ip{AX}X/4$,
where the pure squares cancel because the Ricci contraction vanishes. Compression subtracts a further $\ip{AX}X/r$.

To determine the projections of $A^2$ onto the first two subspaces in \eqref{b:orthogonal}, it suffices to compute its partial trace.
Write $P=A^2$. In the trace calculations through Section~\ref{b:trace-section},
$W$ denotes the array of matrix entries of $T^2$ on the full matrix space. Splitting $T^2$
into its symmetric and skew-symmetric blocks, we obtain, for every
self-adjoint operator $B$ on two-forms,
\begin{equation}\label{b:T2}
\begin{aligned}
 W_{ijkl}&:=(T^2)_{ij,kl}=P_{ij,kl}+R_{ijkl}/2,\\
 Q(U)_{ijkl}&=R_{ijkl}+W_{ikjl}-W_{iljk},\\
 \ip W{T_B}&=\tfrac12\sum_{i,j,k,l}(W_{ikjl}-W_{iljk})B_{ijkl}=2\ip{cU-R}B .
\end{aligned}
\end{equation}
The second identity follows from $W_{ijkl}=\sum_{a,b}U_{iajb}U_{kalb}$ and \eqref{def:Q}.
The third uses the antisymmetry of $B$ in its last two indices and \eqref{a:station}.
Contracting as in \eqref{a:momentdef} and \eqref{b:alternation}, respectively, we find
$\sum_j W_{ijkj}=2M_{ik}$ and $\sum_j R_{ijkj}=M_{ik}$. Thus
\begin{equation}\label{b:partial-A}
 \partial P=\tfrac32M,\qquad
 \tr P=3,\qquad \ip P{Z_X}=\tfrac32\ip{M_0}X,\qquad
 M_0=M-2\id/r.
\end{equation}
The bound $v\ge4g/r$ follows from $g\N{M_0}^2=v-4g/r\ge0$.

In view of \eqref{b:partial-A}, we retain both the scalar direction and the direction determined by the trace-free part of $M$.
Set $X=M_0,\ Z=Z_X,\ \delta=\N X^2,\ t_0=\alpha c$. On the space of self-adjoint operators, consider the positive semidefinite symmetric bilinear form
\[
 (F,H)_G=\tr(GFH)=\ip{FG^{1/2}}{HG^{1/2}},\qquad G\succeq0 .
\]
Take $(G,F)=(t_0 I_0-A,A)$ and $(I_0,P)$ in turn. By hypothesis and \eqref{b:orthogonal},
in both cases $G\succeq0$ and $(I_0,Z)_G=0$.
In the two cases $GF$ equals $t_0A-P$ and $P$, respectively. In both cases, by \eqref{b:partial-A},
\[
 |(F,I_0)_G|=3,\qquad |(F,Z)_G|=3\delta/2 .
\]
Applying Bessel's inequality to $FG^{1/2}$ along $G^{1/2}$ and $ZG^{1/2}$ gives
\begin{equation}\label{b:scalar-ricci}
 (F,F)_G\ge \frac{9}{(I_0,I_0)_G}
              +\frac{9\delta^2}{4(Z,Z)_G}.
\end{equation}
If $\delta=0$, omit the second term. Otherwise $(F,Z)_G\ne0$, so $(Z,Z)_G>0$.
By \eqref{a:traces}, \eqref{b:notation}, and \eqref{b:Z}, the individual terms are
\[
\begin{array}{c|ccc}
 (G,F)&(F,F)_G&(I_0,I_0)_G&(Z,Z)_G\\ \hline
 (t_0I_0-A,A)&3t_0-ch&dt_0&
       \displaystyle\le\frac{t_0(r+4)(r-1)}{4r}\delta\\[3pt]
 (I_0,P)&\tr A^4&d&\displaystyle\frac{(r+4)(r-2)}{4r}\delta
\end{array}
\]
The bound in the last column of the first row uses $\ip{AX}X\le t_0\delta$. With this row, \eqref{b:scalar-ricci} reads
\[
 3t_0-ch\ge\frac9{dt_0}+\frac{9r\delta}{t_0(r+4)(r-1)} .
\]
After division by $3c$, this is \eqref{b:s-lower}, since $h=2-3s$ and $g\delta=v-4g/r$.
For the second row, multiplying Bessel's inequality by $g$ gives the first two terms on the right of \eqref{b:D-lower}.

When $G=I_0$, we can also include the projection of $P$ onto the third subspace in \eqref{b:orthogonal}.
The critical point equation and the Weyl component of $U^2$ determine this projection.

Let $R_{\W}$ denote the orthogonal projection of $R$ onto $\W(V)$.
Write $G_X$ for the Kulkarni--Nomizu product of a symmetric matrix $X$ with the metric, given by
\[
 (G_X)_{ijkl}=X_{ik}\delta_{jl}+\delta_{ik}X_{jl}
                  -X_{il}\delta_{jk}-\delta_{il}X_{jk}.
\]
In an orthonormal eigenbasis of $X$, the sectional curvatures of $G_X$
on the coordinate planes are $x_i+x_j$. By the standard formulas for
the Kulkarni--Nomizu product \cite{BK1978},
its Ricci contraction is $(r-2)X+\tr(X)\id$, its squared norm is
$(r-2)\N X^2+(\tr X)^2$, and it is orthogonal to the Weyl subspace.
By \eqref{b:alternation}, $R-\omega$ satisfies the first Bianchi identity and still has Ricci contraction $M$.
Thus we have the orthogonal decomposition
\begin{equation}\label{b:R-split}
 R=\omega+R_{\W}+\frac{G_{M_0}}{r-2}
          +\frac{2}{r(r-1)}\id_{\Lambda^2 V}.
\end{equation}
Take squared norms in \eqref{b:R-split} and then pair the same decomposition with $U$.
By \eqref{b:J-def} and the Cauchy--Schwarz inequality,
\begin{equation}\label{b:J}
 J=g\N{R_{\W}}^2,\qquad \ip{R_{\W}}U=\tr U^3=cs,\qquad J\ge s^2 .
\end{equation}
If $B\in\W(V)$, then $W=P\oplus R$ and $T_B=A_B\oplus B$.
Subtract the contribution $\ip RB$ of the block on skew-symmetric matrices from both sides of the last identity in \eqref{b:T2}.
By \eqref{b:weyl-isometry},
\begin{equation}\label{b:weyl-component}
 \ip P{A_B}=\ip{2cU-3R_{\W}}B
 =\ip{A_{\frac{2c}3U-R_{\W}}}{A_B}.
\end{equation}
By \eqref{b:weyl-component} and \eqref{b:J}, the third projection contributes
\[
 3g\N{\tfrac{2c}3U-R_{\W}}^2
 =\tfrac43-4s+3J=\tfrac{h^2}3+3(J-s^2).
\]
The sum of the three contributions proves \eqref{b:D-lower}.
\end{proof}

\begin{cor}\label{b:neg-root}
Under the hypotheses of Proposition~\ref{b:partial-prop}, each eigenvalue $t$ of $A$ satisfies $-0.8<t/c\le\alpha$, and
\begin{equation}\label{b:D-upper}
 D\le 2.4\alpha+(\alpha-0.8)h .
\end{equation}
\end{cor}
\begin{proof}
By Lemma~\ref{a:gap}, $t/c>-0.8$. Restricting to the support removes only zero eigenvalues, so this bound still holds.
Summing the nonnegative quantities $(\alpha-t/c)(0.8+t/c)t^2$ with multiplicities
and using $\tr A^2=3$ and $\tr A^3=ch$ from \eqref{a:traces} and \eqref{b:notation} proves the assertion.
\end{proof}

\section{Third-order tensor slices and orthogonal projections}\label{b:slots}
We use the action of curvature on tensor spaces described by Fox \cite[Lemma~4.2]{Fox}.
To study both spectra together, we write the critical point equation as an eigenvalue equation on a common space.
In $V^{\otimes3}$, we consider the subspace spanned by the slices of $U$ and their index permutations.
We first determine how the projection onto this subspace weights the two spectra.
We then compute the low-order traces needed in Section~\ref{b:trace-section}.

\subsection{The slice space and the space of trace-free third-order tensors}
We use the notation of \eqref{a:Tdef}. In the tensor products below, each matrix acts on the corresponding tensor factor.
On $V^{\otimes3}$, define
\begin{equation}\label{b:slots-C}
 T_1=\id\otimes T=\sum_iw_i\id\otimes B_i\otimes B_i,\qquad
 C=T_1+T_2+T_3 ,
\end{equation}
where $T_j$ acts as the identity on the $j$th tensor factor and as $T$ on the other two factors.
Each $T_j$ is self-adjoint, and $C$ commutes with every permutation of the slots.
For $p\in S_3$, write
\begin{equation}\label{b:slots-perm}
 R_p(v_1\otimes v_2\otimes v_3)
   =v_{p(1)}\otimes v_{p(2)}\otimes v_{p(3)},\qquad
 \rho=(123),\quad \sigma_1=(23),\quad\sigma_2=(13),\quad\sigma_3=(12).
\end{equation}
Let $\tau=R_{\rho^{-1}}$, so that $(\tau X)(a,b,k)=X(b,k,a)$, and set $S=(2\id-\tau-\tau^2)/3$.
The operator $(\id+\tau+\tau^2)/3$ is the orthogonal projection onto the cyclically invariant subspace.
Thus $S$ projects orthogonally onto the subspace of tensors with zero cyclic sum. This subspace is invariant under all slot permutations.

For $u_0\in V$, define the slice $\mathcal U_{u_0}=U(u_0,\cdot,\cdot,\cdot)$, with components $(\mathcal U_{u_0})_{jkl}=U_{u_0jkl}$.
By the first Bianchi identity and the curvature symmetries, the three terms in \eqref{b:slots-C} act on this slice as follows.
\begin{align*}
 (T_1\mathcal U_{u_0})_{jkl}
     &=\tfrac12\sum_{a,b}U_{klab}U_{u_0jab},\\
 (T_2\mathcal U_{u_0})_{jkl}
     &=\sum_{a,b}U_{jalb}U_{u_0akb},\\
 (T_3\mathcal U_{u_0})_{jkl}
     &=-\sum_{a,b}U_{jakb}U_{u_0alb}.
\end{align*}
By \eqref{def:Q} and \eqref{a:station}, these three terms sum to $Q(U)_{u_0jkl}=cU_{u_0jkl}$.
Let $\mathcal E$ be the subspace spanned by all slices and their slot permutations.
Since $C$ commutes with slot permutations, $C|_{\mathcal E}=c\id$.

Let $\mathcal E_0$ be the image of the slice map. By \eqref{a:momentdef}, its Gram matrix is $2M$.
Since this matrix is positive definite on the support, $\dim\mathcal E_0=r$. Each slice is antisymmetric in its last two slots and has vanishing cyclic sum, so
$\mathcal E=\mathcal E_0+\tau\mathcal E_0$. A tensor in the intersection changes sign under two distinct transpositions
and is therefore alternating. Since its cyclic sum is zero, the tensor itself is zero. Thus $\dim\mathcal E=2r$.
Let $\Pi$ be the orthogonal projection onto $\mathcal E$. For $\epsilon\in\{1,-1\}$, set $\Pi_\epsilon=\Pi(\id+\epsilon R_{\sigma_1})/2$.
The three transpositions are conjugate on $\mathcal E$, and their sum is $R_{\sigma_1}(\id+\tau+\tau^2)=0$,
so each has trace zero and $\tr\Pi_\epsilon=r$.

Consider the trace-free third-order tensors with zero cyclic sum on which interchanging the last two slots acts by multiplication by $\epsilon$.
Let $P_\epsilon$ be the orthogonal projection onto this subspace. The slices are trace-free by antisymmetry and the vanishing of the Ricci contraction.
We have
\begin{equation}\label{b:projectors}
 \Pi_\epsilon\le P_\epsilon,\qquad \Pi_\epsilon C=c\Pi_\epsilon,\qquad
 P_\epsilon C=C P_\epsilon=S\frac{\id+\epsilon R_{\sigma_1}}2 C .
\end{equation}
For the last identity, note that $C$ annihilates every tensor obtained by inserting the metric in two slots.
Indeed, $T_1(u\otimes\id)=0$ and
$(T_2+T_3)(u\otimes\id)=\sum_iw_i B_i u\otimes[B_i,\id]=0$,
and the other two cases follow by permuting the slots. Since metric insertion is adjoint to contraction and $C$ is self-adjoint, every tensor in its image is trace-free.

\subsection{Spectral weights induced by the slice projection}
Choose Frobenius-orthonormal eigenbases of $T$ on the spaces of symmetric
and skew-symmetric matrices, taking $\id/\sqrt r$ in the scalar direction.
For each basis vector $H$, let $t$ be its eigenvalue and choose $\epsilon\in\{1,-1\}$ so that
$H^{\mathsf T}=\epsilon H$. We sum over these basis vectors, counting each separately even when
eigenvalues coincide. We use $\sum_H$ for the sum over both bases and $\sum_+,\sum_-$
for the sums over the symmetric and skew-symmetric bases, respectively.
On the skew-symmetric subspace take $H=B_i/\sqrt2$, so $t=w_i$. Let
\[
 \mathcal F=\tfrac12(M\otimes\id+\id\otimes M)-T_R,\qquad
 T_R=\sum_iw_i^2B_i\otimes B_i .
\]
Here the tensor products act on $V\otimes V$, and $(T_R)_{ij,kl}=R_{ikjl}$.
For each such $H$, define
\begin{equation}\label{b:weights}
 \begin{aligned}
 X_j&=e_j\otimes H,\qquad \mu(H)=\sum_{j=1}^r\N{\Pi_\epsilon X_j}^2,\\
 F(H)&=\ip{\mathcal F H}H=\tfrac12\sum_i w_i^2\N{[B_i,H]}_{\rm F}^2 .
 \end{aligned}
\end{equation}
The last identity follows by direct expansion using $M=-\sum_iw_i^2B_i^2$ and $B_i^{\mathsf T}=-B_i$.
For each sign $\epsilon$, summing $\mu(H)$ over the corresponding
orthonormal eigenbasis gives $\tr\Pi_\epsilon=r$.
Since $\Pi$ commutes with slot permutations, the three traces $\tr(\Pi T_i)$ are equal.
Together with \eqref{b:projectors}, this proves the identities
\begin{equation}\label{b:mu-sum}
 \sum_+\mu(H)=\sum_-\mu(H)=r,\qquad
 \sum_H t\mu(H)=\tr(\Pi T_1)=\tfrac13\tr(\Pi C)=2rc/3 .
\end{equation}

The sums of the second weight $F(H)$ over the symmetric and skew-symmetric
bases are $r+2$ and $r-2$, respectively, as we prove in \eqref{b:F-moments}.

\subsection{Computing three projected traces by partial traces}

To compute the traces involving $P_\epsilon$ and the first two powers of $C$, we use the symmetry or antisymmetry of $X_j$ in its last two slots.
Under the trace, both three-cycles in $S$ then reduce to the same transposition, with a sign determined by the symmetry type.
For an operator $Y$ on the space of third-order tensors, write
\[
 \mathcal L(Y)=\operatorname{Tr}_1Y,\qquad
 \mathcal J(Y)=\operatorname{Tr}_1(R_{\sigma_3}Y),
\]
where $\operatorname{Tr}_1$ takes the trace over the first tensor factor and $\sigma_3=(12)$.
For example, $\ip{\mathcal L(Y)H}H=\sum_j\ip{YX_j}{X_j}$. For pure tensors we have
\begin{equation}\label{b:pairtr}
 \mathcal L(A_1\otimes A_2\otimes A_3)=(\tr A_1)A_2\otimes A_3,\qquad
 \mathcal J(A_1\otimes A_2\otimes A_3)=A_1A_2\otimes A_3 .
\end{equation}
For the second identity, interchange the first two output slots and take the partial trace over the first factor.
The contraction $\sum_a(A_1)_{ba}(A_2)_{ad}=(A_1A_2)_{bd}$ fixes the order of multiplication.
The two three-cycles $\tau,\tau^2$ are the products of $R_{\sigma_1},R_{\sigma_3}$ in the two possible orders.
If $Y$ commutes with slot permutations, we can use $R_{\sigma_1}X_j=\epsilon X_j$ in the definition of $S$ to write
\begin{equation}\label{b:cyclic}
 \sum_j\ip{SYX_j}{X_j}=\tfrac23\ip{\big(\mathcal L(Y)-\epsilon\mathcal J(Y)\big)H}H .
\end{equation}
We will need only $Y=\id,C,C^2$.

By \eqref{b:projectors}, the images of $C$ and $C^2$ consist of trace-free tensors.
Only for $Y=\id$ do we need to subtract the trace component from $SX_j$.
Let $I_a u$ denote the tensor obtained by placing $u$ in slot $a$ and inserting the metric into the other two slots.
Direct contraction gives $I_a^*I_b=(1+(r-1)\delta_{ab})\id$.
If $Z$ has vanishing cyclic sum, set $u_a=I_a^* Z$. Then $\sum_a u_a=0$.
The orthogonal projection of $Z$ onto the space of metric insertions and its squared norm are
\begin{equation}\label{b:remove-traces}
 Z_{\rm tr}=\frac1{r-1}\sum_{a=1}^3 I_a u_a,\qquad
 \N{Z_{\rm tr}}^2=\frac1{r-1}\sum_{a=1}^3 |u_a|^2 .
\end{equation}
Indeed, $I_b^* Z_{\rm tr}=u_b$, so the remainder is totally trace-free. This projection commutes with slot permutations,
and hence for $Z=SX_j$ the remainder is precisely $P_\epsilon X_j$.

If $\tr H=0$, the three contractions of $X_j$ are $0,He_j,H^{\mathsf T}e_j$, respectively.
Applying $S$ subtracts the mean of these three vectors from each contraction.
By \eqref{b:remove-traces}, the total squared norm to subtract after summing over $j$ is
\[
 \frac{2-(1+\epsilon)^2/3}{r-1}=\frac{2(2-\epsilon)}{3(r-1)} .
\]

For the partial traces of $C$ and $C^2$, we need two identities. They follow from the vanishing of the Ricci contraction and $T(B_j)=w_j B_j$, respectively.
\begin{equation}\label{b:sandwich}
 \sum_i w_i B_i^2=0,\qquad \sum_i w_i B_i B_j B_i=-w_j B_j .
\end{equation}
Using these identities in \eqref{b:pairtr}, we compute the two partial traces
\begin{equation}\label{b:two-traces}
 \begin{array}{c|cc}
 Y&\mathcal L(Y)&\mathcal J(Y)\\\hline
 \id&r\id&\id\\
 C&rT&2T\\
 C^2&rT^2+4\mathcal F&4T^2-cT+M\otimes\id-T_R
 \end{array}
\end{equation}
The first two rows follow directly from $\tr B_i=0$ and \eqref{b:sandwich}.
In $\mathcal L(C^2)$, the cross terms containing a single factor of $T_1$ vanish,
and $\tr(B_iB_j)=-2\delta_{ij}$ gives
\[
 \mathcal L((T_2+T_3)^2)=2(\id\otimes M+M\otimes\id)-4T_R .
\]
To verify the last entry, set $V_{12}=T_1+T_2$. By \eqref{b:sandwich},
\[
 \mathcal J(T_3^2)=\sum_{i,j} w_i w_j B_i B_j B_i B_j\otimes\id=M\otimes\id,
 \qquad
 \mathcal J(V_{12}T_3)=\mathcal J(T_3 V_{12})=-T_R .
\]
In $\mathcal J(V_{12}T_3)$, the contribution of $T_1T_3$ is
$\sum_{i,j} w_iw_j B_j B_i B_j\otimes B_i=-T_R$, while that of $T_2T_3$ is zero.
For the product in reverse order, simply take the transpose, since both $V_{12}$ and $T_3$ commute with $R_{\sigma_3}$.
In the expansion of $\mathcal J(V_{12}^2)$, the terms $T_1^2,T_2^2,T_2T_1$ each contribute $T^2$, and the remaining term satisfies
\[
 \begin{aligned}
 T^2-\mathcal J(T_1T_2)
 &=\sum_{i,j}w_iw_j[B_i,B_j]\otimes B_i B_j\\
 &=\tfrac12\sum_{i,j}w_iw_j[B_i,B_j]\otimes[B_i,B_j]=cT-T_R .
 \end{aligned}
\]
The last step follows from \eqref{a:bracket} and \eqref{a:station}. Indeed, it suffices to apply the index rearrangement $B\mapsto T_B$ to $U^\#=cU-R$.
Combining the terms proves \eqref{b:two-traces}.

We summarize these calculations in the next lemma. The three projected traces determine the lower-order terms in the mixed traces of Section~\ref{b:trace-section}.

\begin{lem}[Projected traces for a fixed eigenmatrix]\label{b:projected-traces}
Let $H$ be a member of the Frobenius-orthonormal eigenbasis chosen above,
with $T(H)=tH$, $H^{\mathsf T}=\epsilon H$, and $\epsilon\in\{1,-1\}$.
Take $X_j=e_j\otimes H$, let $F(H)$ be as in \eqref{b:weights}, and set
$\kappa_\epsilon=\frac23(r-\epsilon-(2-\epsilon)/(r-1))$. Then
\begin{equation}\label{b:three-traces}
 \begin{aligned}
 \sum_j\N{P_\epsilon X_j}^2&=\kappa_\epsilon\qquad(\tr H=0),\\
 \sum_j\ip{P_\epsilon C X_j}{X_j}&=\tfrac23(r-2\epsilon)t,\\
 \sum_j\N{P_\epsilon C X_j}^2&=\tfrac23\big((4-\epsilon)F(H)+\epsilon ct+(r-4\epsilon)t^2\big).
 \end{aligned}
\end{equation}
\end{lem}
\begin{proof}
Since $H^{\mathsf T}=\epsilon H$, the quadratic forms of $M\otimes\id$ and $\id\otimes M$ agree at $H$.
For the first two identities, substitute \eqref{b:two-traces} into \eqref{b:cyclic}. For the identity operator, also subtract the sum of the squared norms of the trace components in \eqref{b:remove-traces}.
By \eqref{b:projectors}, the left-hand side of the third identity equals $\sum_j\ip{P_\epsilon C^2 X_j}{X_j}$,
so the same calculation applies to $C^2$.
The trace-free hypothesis in the first identity is essential. If $H=\id/\sqrt r$, then $X_j=I_1e_j/\sqrt r$,
so $P_+X_j=\Pi_+X_j=0$. In this case $t=F(H)=0$, and the last two identities remain valid.
\end{proof}

To check the coefficient of the trace correction, sum the first identity in \eqref{b:three-traces} over each of the two trace-free spectral blocks. We find
\[
 \tr P_+=d\,\kappa_+=\frac{r(r^2-4)}3=\frac{r(r-1)}2\,\kappa_-=\tr P_- .
\]

\subsection{Rotation weights and their moments on the two spectral blocks}
Denote the spectral moments and weighted spectral moments of the two parts by
\begin{equation}\label{b:block-def}
 j_i^\epsilon=c^{2-i}\sum_{H^{\mathsf T}=\epsilon H} t^i\quad(i=2,3,4),\qquad
 F_i^\epsilon=\sum_{H^{\mathsf T}=\epsilon H} (t/c)^i F(H)\quad(i=0,1,2).
\end{equation}
Here $F_i^\epsilon$ is a sum over a spectral block, while $F(H)$ is the weight of a single eigendirection. The moments are
\begin{equation}\label{b:F-moments}
\begin{array}{c|ccc|ccc}
 \epsilon&j_2^\epsilon&j_3^\epsilon&j_4^\epsilon&
 F_0^\epsilon&F_1^\epsilon&F_2^\epsilon\\\hline
 +&3&h&D&r+2&-3s&3v/2+3y-2s-3f\\
 -&1&s&y&r-2&-s&v/2-y+3f
\end{array}
\end{equation}
The first three columns follow directly from $T=A\oplus U$, \eqref{a:traces}, and \eqref{b:notation}.
For the last three columns, pair $\mathcal F$ with $\id,T,T^2$ on each block as in \eqref{b:weights}, then normalize as in the definition of the weighted moments.
Using $\tr M=2$, $\tr B_i=0$, and
$\ip{T_R}T=4\ip RU=4z$, we obtain
\[
 \sum_H F(H)=2r,\qquad \sum_H tF(H)=-4z .
\]
For the second moment, we use $\partial(T^2)=2M$ and the last identity in \eqref{b:T2} with $B=R$ to write
\begin{equation}\label{b:total-F2}
 \sum_H t^2F(H)=\ip{\mathcal F}{T^2}
 =2m-2\ip{cU-R}R=2(m+u-cz).
\end{equation}

We next compute the contribution from skew-symmetric matrices. With $R=U^2$ as in \eqref{b:notation} and
$G_M$ as defined before \eqref{b:R-split}, we first show that
\begin{equation}\label{b:skew-operator}
 \mathcal F|_{\Lambda^2V}=\tfrac12 G_M-R+3\omega .
\end{equation}
Indeed, $\tfrac12 G_M$ maps a skew-symmetric matrix $H$ to $(MH+HM)/2$.
By definition, the entries of $T_R$ on the full matrix space are $R_{ikjl}$.
Antisymmetrizing the input indices and using \eqref{b:alternation}, we find
\[
 \tfrac12(R_{ikjl}-R_{iljk})=\tfrac12(R_{ijkl}-3\omega_{ijkl}) .
\]
The factor $1/2$ accounts for summing over all ordered pairs of input indices. This proves \eqref{b:skew-operator}.
Pairing this identity with $\id_{\Lambda^2V},U,R$ in turn and using
$\ip{G_M}B=\ip M{\mathrm{Ric}(B)}$, $\mathrm{Ric}(R)=M$,
$\ip{\omega}R=\N{\omega}^2$, and $\ip{\omega}U=0$, we obtain
\begin{equation}\label{b:skew-F2}
 \sum_- F(H)=r-2,\qquad \sum_- t F(H)=-z,\qquad
 g\sum_- t^2 F(H)=v/2-y+3f .
\end{equation}
Multiply \eqref{b:total-F2} by $g$ and subtract the last term of \eqref{b:skew-F2}. The difference is $F_2^+$.
The same subtraction for the zeroth and first moments completes the table in \eqref{b:F-moments}.

\section{Mixed traces and quadratic test operators on third-order tensors}\label{b:trace-section}

By \eqref{b:projectors} in Section~\ref{b:slots}, the slice projection $\Pi_\epsilon$ satisfies both
$\Pi_\epsilon\le P_\epsilon$ and $\Pi_\epsilon C=c\Pi_\epsilon$.
For a test operator $\mathcal T$, the first relation lets us bound the
Hilbert--Schmidt norm of $\Pi_\epsilon\mathcal T$ by computing traces on a larger space.
The second lets us add a correction with left factor $C-c\id$ to $\mathcal T$ without changing $\Pi_\epsilon\mathcal T$.
We choose the two corrections together so that the two most difficult mixed traces $H_{31}^+,H_{31}^-$ enter only through their sum.

\subsection{Mixed traces of ordered products}

We use the notation of \eqref{b:slots-C} and \eqref{b:projectors}. Since $C$ and $T_1$ need not commute,
we fix their order in the product and set
\begin{equation}\label{b:H-def}
 H_{ij}^{\epsilon}=c^{2-i-j}\tr(P_\epsilon C^i T_1^j),\qquad
 i,j\ge0,\quad 2\le i+j\le4,\qquad \Sigma_{ij}=H_{ij}^++H_{ij}^- .
\end{equation}
Fix $\epsilon\in\{+1,-1\}$. For the moments defined in \eqref{b:block-def},
we write $j_i,F_i$ for $j_i^\epsilon,F_i^\epsilon$ in the corresponding row of \eqref{b:F-moments}. Set
\begin{equation}\label{b:B-def}
 \mathcal B_i=\tfrac23\big((4-\epsilon)F_i+\epsilon j_{i+1}
             +(r-4\epsilon)j_{i+2}\big)\quad(i=1,2),
\end{equation}
and write
\begin{equation}\label{b:K}
 K=(r-9)D+(r+23)y+14v-32s+10-6f .
\end{equation}
\begin{prop}\label{b:trace-prop}
The table lists the mixed traces in \eqref{b:H-def}, with rows indexed by $i$ and columns by $j$.
For the starred entry, only the sum over the two blocks is needed, namely $\Sigma_{31}=2K/3$.
\begin{equation}\label{b:H}
\begingroup
\setlength{\arraycolsep}{4pt}
\begin{array}{c|ccccc}
 &0&1&2&3&4\\\hline
 0&&&\kappa_\epsilon j_2&\kappa_\epsilon j_3&\kappa_\epsilon j_4\\
 1&&\frac23(r-2\epsilon)j_2&\frac23(r-2\epsilon)j_3&
      \frac23(r-2\epsilon)j_4&\\
 2&4r-4&\mathcal B_1&\mathcal B_2&&\\
 3&2r-6+(2-2r)s&\ast&&&\\
 4&K&&&&
\end{array}
\endgroup
\end{equation}
\end{prop}

\begin{proof}
First compute the entries for $i\le2$ by taking traces in the orthonormal eigenbasis $X_k=e_k\otimes H$ of $T_1$.
When $i=0,\ j>0$, the zero eigenvalues contribute nothing, so we need only apply
the first identity of \eqref{b:three-traces} in Lemma~\ref{b:projected-traces} to the trace-free directions. Moreover, since $P_\epsilon C=CP_\epsilon$,
$\ip{P_\epsilon C^2 X_k}{X_k}=\N{P_\epsilon C X_k}^2$.
Thus multiplying the last two identities in \eqref{b:three-traces} by $c^{1-j}t^j$ and $c^{-j}t^j$, respectively,
and summing over the appropriate spectral block gives the rows $i=1,2$. In particular, $\sum_{H^{\mathsf T}=\epsilon H} t=0$, so
\[
 H_{20}^\epsilon=\tfrac23\big((4-\epsilon)F_0^\epsilon
                         +(r-4\epsilon)j_2^\epsilon\big)=4r-4.
\]

On $\operatorname{im}(P_++P_-)$, the three transpositions sum to zero. This subspace is invariant under slot permutations and under $C$.
The products of the three transpositions with $C^k$ thus have equal traces on this subspace. Since these traces sum to zero, each is zero.
Since $P_+-P_-=(P_++P_-)R_{\sigma_1}$, we obtain $H_{k0}^+=H_{k0}^-$.
For $k=3,4$, substitute $C^k=C^{k-1}(T_1+T_2+T_3)$ into the sum of the two traces.
By symmetry, all three slots contribute equally, so
\begin{equation}\label{b:sum31}
 H_{k0}^\epsilon=\tfrac32\Sigma_{k-1,1}.
\end{equation}
For $k=3$, using \eqref{b:B-def} and $h=2-3s$ reduces the right-hand side to
$-9s-5s+3-1+(r-4)h+(r+4)s=2r-6+(2-2r)s$.
For $k=4$, we see that it suffices to compute $H_{40}^\epsilon$.

To compute this quartic trace, we use the lower-order trace formulas for terms with two equal adjacent factors.
We apply inclusion--exclusion to the four pairs of adjacent positions to avoid double counting.
Let $e$ denote the identity permutation. By \eqref{b:projectors} and the conjugacy of $\rho$ and $\rho^{-1}$,
\begin{equation}\label{b:perm}
 H_{40}^\epsilon=\tfrac g2\tr(SC^4)=\tfrac13\Delta,\qquad
 \Delta=g\tr\big((\id-R_\rho)C^4\big).
\end{equation}
For $p=e,\rho$ and a sequence of slot indices $w=\nu_1\nu_2\nu_3\nu_4\in\{1,2,3\}^4$, set
\begin{equation}\label{b:word}
 E_p(w)=g\tr(R_pT_{\nu_1}T_{\nu_2}T_{\nu_3}T_{\nu_4}),\qquad \nu_5=p^{-1}(\nu_1).
\end{equation}
By \eqref{b:slots-perm}, a factor in position $i$ moves to position
$p^{-1}(i)$ under $R_p$. Thus $R_pT_i=T_{p^{-1}(i)}R_p$, and cyclicity
of the trace gives
\begin{equation}\label{b:shift-word}
 E_p(\nu_1\nu_2\nu_3\nu_4)=E_p(\nu_2\nu_3\nu_4\nu_5).
\end{equation}
This shift is a bijection that cyclically permutes the four conditions $\nu_i=\nu_{i+1}$ for $1\le i\le4$.
Indeed, the last condition after the shift is $p^{-1}(\nu_1)=p^{-1}(\nu_2)$, which is equivalent to the original first condition.
For $J\subset\{1,2,3,4\}$, sum $E_e(w)$ over the sequences satisfying the conditions indexed by $J$ and subtract the corresponding sum of
$E_\rho(w)$. Denote the difference by $\Delta_J$, leaving the remaining positions unrestricted. Let $\Delta_*$ be the difference when none of the four conditions holds.
Thus $\Delta_\varnothing=\Delta$. Apply inclusion--exclusion separately for the two choices of $p$ and subtract.
The four conditions form four adjacent pairs and two opposite pairs. Hence
\begin{equation}\label{b:inclusion}
 \Delta=\Delta_*+4\Delta_1-4\Delta_{12}-2\Delta_{13}
                   +4\Delta_{123}-\Delta_{1234}.
\end{equation}

For $l=2,3$, the operator $(\sum_iT_i^l)C^{4-l}$ commutes with all slot permutations.
Inside the trace, we can therefore average $R_\rho$ and $R_{\rho^{-1}}$ and replace $\id-R_\rho$ by $3S/2$.
Move $C^{4-l}$ to the front of the product by cyclicity of the trace. Since $SC=(P_++P_-)C$ and all three slots contribute equally,
\[
 g\tr\left((\id-R_\rho)\Big(\sum_iT_i^l\Big)C^{4-l}\right)
 =\tfrac92\Sigma_{4-l,l}.
\]
For $l=2,3$, the left-hand side is $\Delta_1,\Delta_{12}$, respectively.

Set $\Gamma_\pm=D\pm y$. In \eqref{b:word} we have $E_e(1111)=r\Gamma_+$
and $E_\rho(1111)=\Gamma_-$. The first trace is $gr\tr T^4$. For the second, insert the map that interchanges the two slots into $g\tr T^4$.
This reverses the sign of the contribution from skew-symmetric matrices. Since $\rho$ has no fixed points,
\[
 \Delta_{123}=3r\Gamma_+-3\Gamma_-,\qquad \Delta_{1234}=3r\Gamma_+ .
\]
For $\Delta_{13}$, we need only consider sequences of the form $iijj$. Let $W$ be as in \eqref{b:T2}.
In components, the trace involving $T_1^2T_2^2$ is
\[
 E_p(1122)=g\sum_{x_1,x_2,x_3,u}W_{x_2 x_3 x_{p(2)} u}W_{x_1 u x_{p(1)} x_{p(3)}}.
\]
By \eqref{b:T2} and \eqref{b:partial-A},
$\sum_j W_{ijkj}=2M_{ik}$ and $\sum_j W_{ijjk}=M_{ik}$,
so $E_e(1122)=4v$ and $E_\rho(1122)=v$.
Also, by \eqref{b:shift-word}, $E_\rho(1111)=E_\rho(1113)=E_\rho(1133)$.
There are nine terms of the form $iijj$. For $p=e$, three equal $r\Gamma_+$ and six equal $4v$.
For $p=\rho$, the three choices $j=i$ and the three choices
$j=\rho^{-1}(i)$ all give $\Gamma_-$ by \eqref{b:shift-word}.
The three choices $j=\rho(i)$ give $v$ by cyclic relabeling of $1122$.
The difference between the two sums is
\[
 \Delta_{13}=3r\Gamma_++24v-6\Gamma_--3v .
\]
After substitution into \eqref{b:inclusion}, the formula reduces to
\begin{equation}\label{b:grouped}
 \Delta/3=\Delta_*/3+6(\Sigma_{22}-\Sigma_{13})+r\Gamma_+-14v .
\end{equation}

By \eqref{b:grouped}, it remains to compute $\Delta_*$. Here adjacent slot indices are distinct, and the required contractions fall into four classes.
For $p=e$, there are $3\cdot2=6$ alternating sequences. If all three
indices occur, the repeated index occupies one of the two pairs of
opposite positions, giving $2\cdot3\cdot2=12$ sequences.
For $p=\rho$, the four steps $\nu_{i+1}-\nu_i$ modulo three are $\pm1$.
Since $\nu_5=\rho^{-1}(\nu_1)$, their sum is $-1$ modulo three.
Either three steps are positive or none is. Choosing the initial index
and, in the first case, the position of the negative step gives $12$ and
$3$ sequences, respectively.
By \eqref{b:shift-word}, we may shift the sequence. We may also
relabel the slots by any permutation commuting with $p$. It therefore
suffices to compute one representative of each class.

For four-index arrays, write
\begin{equation}\label{b:chi}
 \chi(B,E)=g\sum_{i,j,k,l} B_{ijkl}E_{ikjl},\qquad
 \bar W_{ijkl}=W_{ijlk}=(W-R)_{ijkl}.
\end{equation}
In the following table, $N$ is the multiplicity, $abcd$ stands for $U_{abcd}$, and the letters $a,\ldots,h$ are summation indices.
By \eqref{b:slots-C}, factor $i$ leaves slot $\nu_i$ unchanged. If $o$ and $h$ are its output and input multi-indices, the other two slots $j,k$ contribute
$U_{o_jh_jo_kh_k}$. The input of each of the first three factors is the output of the next,
and the input in slot $j$ of the fourth factor equals the output in slot $p(j)$ of the first.
For the next-to-last column, contract the first and third factors over their common indices, and do the same for the second and fourth.
\begingroup
\small
\setlength{\arraycolsep}{3pt}
\begin{equation}\label{b:four-words}
\begin{array}{ccr|c|c|c}
 p&w&N&\text{Factor indices}&(13,\ 24)&E_p(w)\\ \hline
 e&1212&6 &\texttt{abcd efdg bagh fehc}&(-2R_{cdgh},-2R_{dghc})&4\chi(R,R)\\
 e&1213&12&\texttt{abcd efdg bhgc feha}&(W_{adhg},-2R_{dgha})&2\chi(W,R)\\
 \rho&1212&12&\texttt{abcd efdg bcgh fahe}&(-R_{adgh},-R_{dgha})&\chi(R,R)\\
 \rho&1321&3&\texttt{abcd efbg fadh gche}&(W_{bcfh},W_{fbhc})&\chi(W,W)
\end{array}
\end{equation}
\endgroup
In the first row, \eqref{b:alternation} gives
$\sum_{a,b} U_{abcd}U_{bagh}=-2R_{cdgh}$.
In the second row, \eqref{b:T2} gives
$\sum_{b,c} U_{abcd}U_{bhgc}=\sum_{b,c}U_{abdc}U_{hbgc}=W_{adhg}$.
In the third row the first Bianchi identity gives
\[
 \sum_{b,c}U_{abcd}U_{bcgh}
 =\tfrac12\sum_{b,c}(U_{abcd}-U_{acbd})U_{bcgh}
 =-\tfrac12\sum_{b,c}U_{adbc}U_{bcgh}=-R_{adgh}.
\]
Here we antisymmetrize two indices of $U$. The operator $R=U^2$ itself need not satisfy the first Bianchi identity.
For the fourth row, the two contractions are
\[
\begin{aligned}
 \sum_{a,d}U_{abcd}U_{fadh}
   &=\sum_{a,d}U_{bacd}U_{fahd}=W_{bcfh},\\
 \sum_{e,g}U_{efbg}U_{gche}
   &=\sum_{e,g}U_{febg}U_{hecg}=W_{fbhc}.
\end{aligned}
\]
Since $W_{fbhc}=W_{bfch}$, the last entry is $\chi(W,W)$. For the other rows, use $R_{dghc}=-R_{chdg}$ and
$R_{dgha}=-R_{ahdg}$, then interchange the dummy indices $g,h$ in
the first and third rows.

Finally, by $\ip R\omega=\N{\omega}^2$ and \eqref{b:alternation},
$12f=4y-2\chi(R,R)$. Using the expression for $Q(U)-R$ in \eqref{b:T2}, compute both its inner product with $R$
and its squared norm. Since $Q(U)=cU$, we obtain
\[
 4s-4y=2\chi(W,R),\qquad
 4-8s+4y=2(D+y)-2\chi(\bar W,\bar W).
\]
Here we sum over all indices and multiply by $g$, using $g\sum W_{ijkl}^2=D+y$
and $g\sum W_{ikjl}W_{iljk}=g\sum W_{ijlk}W_{iklj}=\chi(\bar W,\bar W)$,
where the first equality relabels the summation indices cyclically.
In $\Delta_*/3$ the four rows of \eqref{b:four-words} have coefficients
$2,4,-4,-1$, respectively. Using $\bar W=W-R$ and the symmetry of $\chi$,
we obtain
\begin{equation}\label{b:word-sums}
\begin{aligned}
 \Delta_*/3&=4\chi(R,R)+8\chi(W,R)-\chi(W,W)\\
 &=5\chi(R,R)+6\chi(W,R)-\chi(\bar W,\bar W)\\
 &=2+8s-D-y-30f .
\end{aligned}
\end{equation}
Moreover, by \eqref{b:F-moments}, \eqref{b:B-def}, and the rows $i=1,2$ already established in \eqref{b:H},
$\Sigma_{22}-\Sigma_{13}=\tfrac23(7v+6y-2D-10s+2+6f)$.
With this substitution, \eqref{b:grouped} reduces to $\Delta/3=K$. The result follows from \eqref{b:perm} and \eqref{b:sum31}.
\end{proof}

\subsection{Slice projections and quadratic test operators}

Fix $\epsilon$. To estimate the spectral moments of $T_1$ weighted by the slice projection, take real coefficients
$a_0,a_1,a_2,b_1,b_2$ and define
\begin{equation}\label{b:test}
 p(x)=a_0+a_1x+a_2x^2,\qquad
 \mathcal T=c\big\{p(T_1/c)+(C/c-\id)(a_0\id+b_1T_1/c+b_2 C/c)\big\}.
\end{equation}
The correction term in \eqref{b:test} has left factor $C/c-\id$, so it vanishes after left multiplication by $\Pi_\epsilon$.
The choice of $a_0\id$ cancels the constant term. Ordering the factors as $C^iT_1^j$, we can write
$\mathcal T=\sum_{1\le i+j\le2}z_{ij}c^{1-i-j}C^iT_1^j$, where
\begin{equation}\label{b:z}
 (z_{01},z_{02},z_{10},z_{11},z_{20})=(a_1-b_1,a_2,a_0-b_2,b_1,b_2).
\end{equation}
Thus the correction can change $\N{P_\epsilon\mathcal T}$ while leaving
$\Pi_\epsilon\mathcal T$ unchanged.

\begin{lem}[A quadratic form estimate for the slice projection]\label{b:test-lemma}
Use the projections and weights in \eqref{b:projectors} and \eqref{b:weights}.
We use the Hilbert--Schmidt norm for both $\Pi_\epsilon\mathcal T$ and $P_\epsilon\mathcal T$.
For $\epsilon\in\{1,-1\}$,
choose any five real coefficients in \eqref{b:test} and define $z_{ij}$ by \eqref{b:z}. Then
\begin{equation}\label{b:quad}
 c^2\sum_{H^{\mathsf T}=\epsilon H}\mu(H) p(t/c)^2
 =\N{\Pi_\epsilon\mathcal T}^2\le\N{P_\epsilon\mathcal T}^2
 =\sum_{\substack{1\le i+j\le2\\1\le k+l\le2}}z_{ij}z_{kl} H_{i+k,j+l}^{\epsilon}.
\end{equation}
\end{lem}
\begin{proof}
By \eqref{b:projectors}, $\Pi_\epsilon(C-c\id)=0$,
so $\Pi_\epsilon\mathcal T=c\Pi_\epsilon p(T_1/c)$.
Computing the squared norm in the orthonormal eigenbasis $e_j\otimes H$ of $T_1$,
we see that only directions with $H^{\mathsf T}=\epsilon H$ contribute nonzero terms.
The first equality follows from the definition of the weights in \eqref{b:weights}, and the middle inequality from $\Pi_\epsilon\le P_\epsilon$.
Finally, expanding $\tr(\mathcal T^*P_\epsilon\mathcal T)$ reduces the trace of each cross term to a mixed trace in Proposition~\ref{b:trace-prop}, since
\[
 \tr(T_1^j C^i P_\epsilon C^k T_1^l)
 =\tr(P_\epsilon C^{i+k}T_1^{j+l}).
\]
This step uses self-adjointness of $C,T_1$, the identity $P_\epsilon C=CP_\epsilon$, and cyclicity of the trace,
without interchanging $T_1$ and $C$.
\end{proof}

In particular, the coefficient of $H_{31}^\epsilon$ in \eqref{b:quad} is $2b_1b_2$. If the product $b_1b_2$ is the same on the two spectral blocks,
we can use $\Sigma_{31}=2K/3$ directly when summing \eqref{b:quad}.

\section{A single pair of quadratic test polynomials and spectral moment inequalities}\label{sec:weight}

\subsection{Affine lower bounds with a common slope}

To apply Lemma~\ref{b:test-lemma}, we choose the two test polynomials together.
Equation~\eqref{b:mu-sum} fixes the total weight of each block but only the sum of their first moments.
If the squares of the polynomials have affine lower bounds with a common slope, we can therefore
evaluate the linear terms exactly after summing \eqref{b:quad} over both blocks.

By \eqref{m:cases} and Proposition~\ref{m:positive}, the eigenvalues $t$ of $T$ on symmetric and skew-symmetric matrices satisfy, respectively,
\begin{equation}\label{hand:domain}
 t/c\le b_+=0.634,\qquad t/c\le b_-=0.526 .
\end{equation}
The second bound uses $1.236\cdot0.526>13/20$.
For the two blocks, choose the following quadratic polynomials with integer coefficients.
\begin{equation}\label{hand:pair}
 p_+(x)=17+38x-31x^2,\qquad p_-(x)=16+36x-30x^2 .
\end{equation}
We claim that on the two half-lines in \eqref{hand:domain}, respectively, we have
\begin{equation}\label{hand:support}
 p_\epsilon(x)^2\ge904x+\ell_\epsilon\quad(x\le b_\epsilon),\qquad
 (\ell_+,\ell_-)=(246.5,233.9).
\end{equation}
From the difference between the two sides of \eqref{hand:support}, subtract a square with the same leading term as $p_\epsilon^2$.
Divide the resulting cubic by $\beta-x$, where $\beta\ge b_\epsilon$. Specifically, set
\[
 q_+(x)=31x^2-14x-7/2,\qquad q_-(x)=30x^2-11x-5/2 .
\]
Note that $p_++q_+=27/2+24x$ and $p_-+q_-=27/2+25x$.
We suppress the signs on $p,q,\ell$ and factor $p^2-q^2=(p+q)(p-q)$.
Using $d$ locally for the linear coefficient of the cubic, we write
\begin{equation}\label{hand:square}
\begin{aligned}
 p(x)^2-904x-\ell-q(x)^2
 &=-a x^3+b x^2+d x+e\\
 &=(\beta-x)(a x^2+u x+w)+e-\beta w,\\
 u&=a\beta-b,\qquad w=\beta u-d .
\end{aligned}
\end{equation}
The two sets of coefficients and the choices of $\beta$ are
\[
 \begin{array}{c|rrrr|c}
 &a&b&d&e&\beta\\\hline
 +&1488&411&290&30.25&0.6341\\
 -&1500&365&193&15.85&0.526
 \end{array}
\]
To show that both the quotient and the remainder are positive, it suffices to check $u^2<4aw$ and $\beta w<e$.
In the first row $532.54<u=532.5408<532.55$, so $47.68<w<47.69$.
The two inequalities follow from $532.55^2<4\cdot1488\cdot47.68$ and $0.6341\cdot47.69<30.25$.
In the second row $u=424,\ w=30.024$, and we have $424^2<4\cdot1500\cdot30$ and
$0.526\cdot30.024<15.85$. Thus for $x\le b_\epsilon$ the right-hand side of \eqref{hand:square} is strictly positive,
proving \eqref{hand:support}.

The intercepts above satisfy $2\cdot904/3+\ell_++\ell_-=16246/15>1083$.
To make the two coefficients of $H_{31}^\epsilon$ in \eqref{b:quad} equal,
set $b_1$ on each block equal to $3b_2$ on the other. Specifically, take
\begin{equation}\label{hand:aux}
 (b_1,b_2)_+=(69/2,10),\qquad (b_1,b_2)_-=(30,23/2).
\end{equation}
The coefficients of the polynomials and their correction terms are independent of $n,r,c$.

\subsection{A bound affine in the dimension of the support}

Following \eqref{m:cases}, set $\bar c=1.2616$ in case A and $\bar c=1.236$ in case B.
Let $Q_\epsilon$ denote the quadratic form on the far right of \eqref{b:quad}.
By \eqref{hand:domain} and \eqref{hand:support}, we can bound the left-hand side from below on each block
by substituting $904t/c+\ell_\epsilon$ for $p_\epsilon(t/c)^2$.
Adding the inequalities and using \eqref{b:mu-sum} and $c\ge\bar c$, we find
\begin{equation}\label{hand:sum}
 0\ge rc^2(2\cdot904/3+\ell_++\ell_-)-Q_+-Q_-
 \ge 1083r\bar c^2-Q_+-Q_- .
\end{equation}

\begin{lem}\label{hand:linear}
Set $\lambda=588,519$ in cases A and B, respectively. Then the moments satisfy
\begin{equation}\label{hand:main}
 \begin{aligned}
 0\ge {}&\lambda r-4559+(25640+686r)s-(16926+261r)y\\
         &-11753v+(5699-298r)D+5475f .
 \end{aligned}
\end{equation}
\end{lem}
\begin{proof}
For each block use the coefficients $z_{ij}$ from \eqref{b:z} and omit the superscript $\epsilon$ on $H_{ij}$.
Grouping the terms in \eqref{b:quad} by total degree, we obtain
\begin{equation}\label{hand:expansion}
\begin{aligned}
 Q_\epsilon
 &=z_{01}^2H_{02}+2z_{01}z_{10}H_{11}+z_{10}^2H_{20}\\
 &\quad+2z_{01}z_{02}H_{03}+2(z_{01}z_{11}+z_{02}z_{10})H_{12}\\
 &\quad+2(z_{01}z_{20}+z_{10}z_{11})H_{21}+2z_{10}z_{20}H_{30}\\
 &\quad+z_{02}^2H_{04}+2z_{02}z_{11}H_{13}+(z_{11}^2+2z_{02}z_{20})H_{22}\\
 &\quad+2z_{11}z_{20}H_{31}+z_{20}^2H_{40}.
\end{aligned}
\end{equation}
By \eqref{hand:pair} and \eqref{hand:aux}, the two triples $(z_{01},z_{02},z_{10})$ are $(7/2,-31,7)$ and $(6,-30,9/2)$, respectively.
On both spectral blocks $z_{11}z_{20}=b_1b_2=345$, so by \eqref{b:sum31} the last two terms of the two expansions contribute a total of
\[
 690\Sigma_{31}+(100+529/4)K=(460+100+529/4)K=2769K/4.
\]

We collect the terms containing $1/(r-1)$.
Let $B$ be the right-hand side of \eqref{hand:main} with $\lambda r$ removed.
In \eqref{hand:expansion}, this denominator occurs only in the factor $\kappa_\epsilon$ of $H_{0j}^\epsilon$. In each summand below, $z_{01}$ and $z_{02}$ refer to the block indexed by $\epsilon$. Set
\begin{equation}\label{hand:tangent-sign}
 \begin{aligned}
 N&=4\sum_{\epsilon=\pm1}(2-\epsilon)
         \sum_{H^{\mathsf T}=\epsilon H}t^2(z_{01}+z_{02}t/c)^2\\
  &=-1157-1716s+10800y+3844D\ge0 .
 \end{aligned}
\end{equation}
The second line uses only the first three columns of \eqref{b:F-moments}.
Substitute \eqref{b:B-def}, \eqref{b:K}, and \eqref{b:H} into \eqref{hand:expansion}.
We multiply by $12$ to clear the constant denominators and subtract the corresponding terms of the desired inequality. The result is
\begin{equation}\label{hand:coefficients}
\begin{aligned}
 12(-Q_+-Q_--B)
 &=616-13654r+(918-48r)s+(345r-5727)y\\
 &\quad+9v+(131r-1913)D+\frac{2N}{r-1}.
\end{aligned}
\end{equation}
For example, the coefficients $z_{11}^2+2z_{02}z_{20}$ of $H_{22}^+,H_{22}^-$ are $2281/4,210$, respectively.
The coefficients of $f$ in $H_{22}^+,H_{22}^-,K$ are $-6,10,-6$, respectively,
so the coefficient of $f$ in $-Q_+-Q_-$ is
$6\cdot2281/4-10\cdot210+6\cdot2769/4=5475$, exactly the coefficient in $B$.

Now $(r-9)^2\ge0$ gives $2/(r-1)\ge(17-r)/32$.
The quantity in \eqref{hand:tangent-sign} is nonnegative, so we can use this bound in \eqref{hand:coefficients}.
After multiplication by $32$, this amounts to dropping precisely $(r-9)^2N/(r-1)$. We obtain
\[
\begin{aligned}
 384(-Q_+-Q_--B)
 &\ge 43-435771r+(204+180r)s\\
 &\quad +(336+240r)y+288v+(4132+348r)D
 \ge -435771r .
\end{aligned}
\]
In the last step we used $s>0$, which follows from \eqref{b:s-lower} and $\alpha<2/3$. The remaining moments are nonnegative by definition.
For the values of $\bar c$ in cases A and B, direct substitution shows that $1083\bar c^2-435771/384>\lambda$.
Together with \eqref{hand:sum}, this proves \eqref{hand:main}.
\end{proof}

\section{Elimination of the spectral moments and proof of the sharp estimate}\label{sec:end}

Starting from \eqref{hand:main}, we first estimate $D$ together with the scaled squared norm $f$ of the four-form component.
We then eliminate $y$ and $s$ in turn. After dividing by the positive number $g=c^{-2}$, we need only check that an affine function of $m=\tr M^2$ is positive at both endpoints.

\subsection{The four-form component and the fourth spectral moment on symmetric matrices}

Let $a=1825$ and $E=298(13-r)$. In \eqref{hand:main} of Lemma~\ref{hand:linear},
the sum of the two terms involving $D,f$ can be written as
\begin{equation}\label{hand:split}
 a(D+3f)+ED .
\end{equation}
We group the terms this way because $3J$ in \eqref{b:D-lower} contains $-3f$, which cancels the $3f$ in the first term.
From \eqref{b:s-lower} and \eqref{b:D-lower} of Proposition~\ref{b:partial-prop} and
$v=gm$ in \eqref{b:notation}, we obtain
\begin{align}
 s&\ge\tfrac23-\alpha+gK_r(m),
 &K_r(m)&=\frac{3r}{\alpha(r+4)(r-1)}
                \left(m-\frac2{r+2}\right),\label{hand:s}\\
 D+3f&\ge\tfrac43-4s+3y+\frac{6g}{r+4}
                 \left(m-\frac2{r+2}\right),\label{hand:f}\\
 D&\ge\tfrac43-4s+3s^2+gB_r(m),
 &B_r(m)&=\frac{18}{(r-1)(r+2)}+\frac{9r(m-4/r)}{(r+4)(r-2)}.\label{hand:D}
\end{align}
For the second inequality, substitute the expression for $J$ from \eqref{b:J-def} into the lower bound for $D$ to obtain \eqref{hand:f}.
In collecting the coefficients of $m$, we use $9r/((r+4)(r-2))-3/(r-2)=6/(r+4)$.
The weaker estimate $J\ge s^2$ in \eqref{b:J} suffices for \eqref{hand:D}.

For the term $ED$, the sign of $E$ determines whether we use an upper or a lower bound for the fourth moment.
When $r\le13$, use $3s^2\ge1.2s-0.12$ in \eqref{hand:D}.
When $r\ge13$, substitute the upper bound \eqref{b:D-upper} from Corollary~\ref{b:neg-root}
and use $h=2-3s$. We can write the two estimates in the common form
\begin{equation}\label{hand:branch}
 ED\ge E(c_*+t_*s+gB_*),\qquad
 (c_*,t_*,B_*)=
 \begin{cases}
 (4/3-0.12,-2.8,B_r(m)),&6\le r\le13,\\
 (4.4\alpha-1.6,2.4-3\alpha,0),&r\ge13 .
 \end{cases}
\end{equation}
At $r=13$ either triple may be used, since $E=0$.

\subsection{An affine lower bound in \texorpdfstring{$m$}{m}}

For each range of $c$ in \eqref{m:cases}, keep the value of $\alpha$ from that table and the value of $\lambda$ from Lemma~\ref{hand:linear}.
Choose the other parameters as follows.
\begin{equation}\label{hand:cases}
\begin{array}{c|cccccc|c}
 &\alpha& g_0&M_*&H&\tau&\lambda&r\\\hline
 \mathrm A&0.622&0.629&1.271&0.247&0.236&588&r\ge6\\
 \mathrm B&0.634&0.655&1.06&0.277&0&519&6\le r\le13
\end{array}
\end{equation}
Here $\alpha$ is an upper bound for the eigenvalues of $A/c$. The parameters in each row of \eqref{hand:cases} satisfy
\begin{equation}\label{hand:box}
  0<g\le g_0,\qquad 4/r\le m\le M_*,\qquad y\le Hg+\tau s .
\end{equation}
Indeed, $g\le\bar c^{-2}\le g_0$ by \eqref{m:cases} and \eqref{b:notation},
and $m\ge4/r$ by Proposition~\ref{b:partial-prop}.
In case A, Proposition~\ref{m:positive} gives $w_i<13/20<0.667$,
so the upper bound for $m$ in Lemma~\ref{a:envelope} applies. Multiply the upper bound for $u$ in \eqref{a:envelope-bound} by $g$.
Since $gz=s/c$, $s>0$,
$0.667\cdot0.37<0.247$, and $(0.667-0.37)/1.2616<0.236$,
we have the required bound for $y$. In case B, $r\le n\le13$, so \eqref{d:M} of Proposition~\ref{d:moments} applies directly.

Split the last two terms on the right of \eqref{hand:main} as in \eqref{hand:split}
and substitute \eqref{hand:f} and \eqref{hand:branch}, respectively.
To eliminate $y,s$ in turn, set
\begin{equation}\label{hand:affine}
 \begin{aligned}
 L&=-16926-261r+3a,\\
 W&=25640+686r-4a+Et_*+\tau L,\\
 C&=\lambda r-4559+4a/3+Ec_*+(2/3-\alpha)W .
 \end{aligned}
\end{equation}
The coefficient of $y$ is now $L<0$. After substitution of the upper bound in \eqref{hand:box}, the coefficient of $s$ is $W$.
Before applying \eqref{hand:s}, we bound both $W$ and $R:=C+g_0HL$.

Use the variable $x=r-6$ on the branch $6\le r\le13$ and $x=r-13$ on the branch $r\ge13$.
The first two rows of the next table apply to the first interval and the third row to the second. At $r=13$, either row for case A may be used.
We compare the constant and linear coefficients in \eqref{hand:affine} separately to find
\begin{equation}\label{hand:round}
\begin{array}{cc|cc}
 &r-x & V_0\le R/(g_0M_*) & W_0\le3W/\alpha\\\hline
 \mathrm B&6 &2448+230x&78600+7190x\\
 \mathrm A&6 &3100+300x&65000+7000x\\
 \mathrm A&13&5200+280x&110000+2000x
\end{array}
\end{equation}
For example, in the first row $L=-13017-261x$ and $W=16615.2+1520.4x$.
The constant term of $R$ exceeds $1700$, and its slope is
\[
 519-298(4/3-0.12)+(2/3-0.634)\,1520.4-0.655\cdot0.277\cdot261>159.7 .
\]
In the second and third rows, respectively, we have $R>2515+251x,\ R>4273+229x$
and $W=13543.188+1458.804x,\ W=23754.816+465.272x$.

In particular, $W>0$ and $C=R-g_0HL>R>0$.
Thus after substituting \eqref{hand:s} into $Ws$ and dividing by $g$, we can use
$C/g+HL\ge C/g_0+HL=R/g_0\ge M_*V_0$.
Moreover, since $m\ge4/r>2/(r+2)$, we may replace $3W/\alpha$ by $W_0$ in $WK_r(m)$.
Set $E_0=9\max(E,0)=2682\max(13-r,0)$. Then $EB_*=E_0 B_r(m)/9$.
Since $6a=10950$, we obtain
\begin{equation}\label{hand:last}
\begin{aligned}
 0\ge F_r(m):={}&M_*V_0-11753m+\frac{E_0}9 B_r(m)\\
 &+\frac{1}{r+4}\left(10950+\frac{rW_0}{r-1}\right)
                   \left(m-\frac2{r+2}\right).
\end{aligned}
\end{equation}
By \eqref{hand:box}, $m$ lies in the interval $[4/r,M_*]$. Since $B_r(m)$ is affine in $m$,
so is $F_r(m)$. It therefore suffices to prove positivity at both endpoints.

\subsection{Positivity at the two endpoints}
\begin{lem}[Endpoint values of the affine lower bound]\label{hand:endpoints}
In the three rows of \eqref{hand:round}, take the parameters for cases B, A, and A, respectively, with $M_*$ given by \eqref{hand:cases}.
In the first two rows take $6\le r\le13$ and $x=r-6$, and in the third take $r\ge13$ and $x=r-13$.
Then the function $F_r$ in \eqref{hand:last} satisfies
\begin{equation}\label{hand:minor}
 F_r(4/r)>0,\qquad F_r(M_*)>0 .
\end{equation}
\end{lem}
\begin{proof}
We first compare the three rows of \eqref{hand:round} at $m=4/r$.
Recall from \eqref{b:notation} that $2d=(r-1)(r+2)$. Since $B_r(4/r)=9/d$, \eqref{hand:last} gives
\begin{equation}\label{hand:p0}
 rF_r(4/r)=rM_*V_0-47012+\frac{21900}{r+2}+\frac{r(E_0+W_0)}d .
\end{equation}
In the third row of \eqref{hand:round}, $rM_*V_0>47012$.
From the first row to the second, $M_*V_0$ increases by more than $1300+130x$,
while $W_0$ decreases by $13600+190x$. Since $d\ge20$, the right-hand side of \eqref{hand:p0} is strictly larger in the second row than in the first for each fixed $r$.

Thus it suffices to treat the first row. Here $M_*V_0\ge2590+240x$ and $E_0+W_0=97374+4508x$.
Decrease the latter to $500(194+9x)$ and $21900$ to $500\cdot42$.
Since $2d=(x+5)(x+8)$, we have
\[
 42(r-1)+2r(194+9x)-2d(63-8x)
 =18+39x+59x^2+8x^3>0 .
\]
Hence the last two terms of \eqref{hand:p0} sum to more than $500(63-8x)$, and therefore
\[
 rF_r(4/r)>(6+x)(2590+240x)-47012+500(63-8x)
 =28+30x+240x^2>0 .
\]

This proves the first inequality of \eqref{hand:minor}. At the other endpoint $m=M_*$, we use the same lower bound for $B_r$ in all three rows.
By \eqref{hand:D}, $M_*>1$, and $r\ge6$, we have
\begin{equation}\label{hand:B-short}
 \frac{r+4}{9}B_r(M_*)-M_*=\frac{2}{r-2}
        \left(M_*-1+\frac{r-6}{2d}\right)\ge0 .
\end{equation}
Let $\eta\le2-2/M_*$. Substitute \eqref{hand:B-short} into \eqref{hand:last}.
Since $(r+2)(M_*-2/(r+2))/M_*\ge r+\eta$,
\begin{equation}\label{hand:p1}
 \begin{aligned}
 \frac{r+4}{M_*}F_r(M_*)&\ge(r+4)(V_0-11753)+E_0+G_\eta,\\
 G_\eta&=\frac{r+\eta}{2d}\big(10950(r-1)+rW_0\big).
 \end{aligned}
\end{equation}

In case A take $\eta=2/5$. Since $r\ge6$ and $r^2-11r+38>0$,
\[
 \frac{r+\eta}{r+2}\ge\frac45,\qquad
 \frac{r(r+\eta)}{2d}\ge\frac{19}{20},
 \qquad G_\eta\ge8760+\frac{19}{20}W_0 .
\]
Substituting into \eqref{hand:p1} and using the second and third rows of \eqref{hand:round}, respectively, we obtain the lower bounds
\[
 300x^2-1685x+2754=300(x-3)^2+115x+54,\qquad
 280x^2+107x+1859 .
\]
Both are positive for $x\ge0$.

In case B take $\eta=1/9\le6/53=2-2/M_*$. Then $0\le x\le7$, and in the first row we have
\[
 \frac{18d}{5}\big(G_{1/9}-80400-7315x\big)
 =1050-1020x+(2041-225x)x^2 .
\]
Since $2041-225x\ge466$, even after subtracting $(20x-30)^2$, the right-hand side is at least $150+180x+66x^2>0$.
With this affine lower bound in \eqref{hand:p1} and $E_0=2682(7-x)$, we find
\[
 \begin{aligned}
 \frac{r+4}{M_*}F_r(M_*)&>230x^2-2372x+6124\\
 &=230(x-5)^2-72(x-5)+14\\
 &=230\left(x-5-\frac{18}{115}\right)^2+\frac{962}{115}>0 .
 \end{aligned}
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $U$ maximize $\Phi$ on the unit sphere, which is compact.
By \eqref{a:model}, $c=\Phi(U)\ge\theta_n$. This bound and
\eqref{a:theta-growth} place $c$ in one of the two ranges in \eqref{m:cases}.
Suppose that $U\notin O(n)\cdot U_*$. Then $r\ge6$ by Lemma~\ref{a:five},
and in case B we also have $r\le n\le13$. Thus Lemma~\ref{hand:endpoints}
applies in either case. Since $F_r$ is affine and $4/r\le m\le M_*$,
\eqref{hand:minor} implies $F_r(m)>0$, contrary to \eqref{hand:last}.
Thus every unit maximizer belongs to $O(n)\cdot U_*$. Conversely, by orthogonal invariance,
every point of this orbit is a maximizer, and the maximum is $\theta_n$.
The absolute value estimate and all its equality cases follow from the oddness and cubic homogeneity of $\Phi$.
\end{proof}

\section{Cones invariant under Ricci flow and boundary tangency}\label{sec:cones}

Ludewig \cite[Theorems~2.1 and~2.5]{Ludewig} states that the original family of cones is invariant
and classifies the points of tangency on the boundary where the scalar curvature is positive.
He leaves the proof of the cone theorem to a sequel and notes that the classification follows from that proof.
For the reader's convenience and to obtain the strict estimates needed in Section~\ref{sec:flow-proof},
we derive these results from Theorem~\ref{thm:main}.
We first give a sufficient condition for $\mathcal C_d$ to be invariant.
We then use the coupled critical point equations to treat $0<4a<1$ and extend the result to all parameters by zero extension.
Finally, for arbitrary $n\ge4$, we show that the coefficient must lie in the range stated in Theorem~\ref{bw:cone-thm}.

\subsection{Orthogonal decomposition and Hamilton's ODE}
Fix $n\ge12$ and $0\le a\le n/4$. Write $\delta=4a$, $\lambda=\mathrm{scal}(R)/n$,
$S=\mathrm{Ric}(R)-\lambda\id$, and $W=W(R)$. We use the Frobenius norm on symmetric matrices.
For the cones of B\"ohm and Wilking recorded in \cite{Beitz}, we follow
\cite{Xu,Ludewig} and use \eqref{intro:decomp} to express the condition
$R\in\overline{\Omega(a)}$ as
\begin{equation}\label{bw:closed}
 \lambda\ge0,\qquad
 (n-2+\delta)\N W^2+\frac{\delta}{n-2}\N S^2
 \le\frac{n(n-\delta)}{2(n-1)}\lambda^2 .
\end{equation}
Indeed, if $R$ satisfies these inequalities with $\lambda=0$, then we can approximate it by $R+\varepsilon I$ as $\varepsilon\downarrow0$.
Since \eqref{bw:closed} bounds a seminorm by a constant multiple of $\lambda$, it defines a closed convex $O(n)$-invariant cone.
For $\delta>0$, the origin is the only operator in the cone with zero scalar curvature.
For $\delta=0$, the operators in the cone with zero scalar curvature satisfy $W=0$ and $\lambda=0$, but their trace-free Ricci part is arbitrary.

For a trace-free symmetric matrix $H$, choose an orthonormal basis
$(e_i)$ with $He_i=h_i e_i$. Let $V_H$ denote the Weyl projection of the curvature
operator with eigenvalue $h_i h_j$ on $e_i\wedge e_j$.
By \eqref{a:Tdef}, $T_W(H)_{ij}=W_{ikjl}H_{kl}$, so $\ip{T_W(H)}H=2\ip W{V_H}$.
Set $k=1/(n-1)$ and use the subscript $0$ to denote the trace-free part.
By the component formulas in B\"ohm and Wilking \cite[Lemma~2.2]{BW2008} and
the author's earlier work \cite[Lemma~2.6 and Proposition~2.7]{Xu}, Hamilton's ODE $\dot R=Q(R)$ takes the form
\begin{equation}\label{bw:ode}
 \begin{aligned}
  \dot\lambda&=\lambda^2+\N S^2/n,\\
  \dot S&=(1-k)\lambda S-\tfrac2{n-2}(S^2)_0+T_W(S),\\
  \dot W&=Q(W)+V_S/(n-2).
 \end{aligned}
\end{equation}
Here $V_S$ corresponds to $(S\wedge S)_{\W}$ in \cite{BW2008},
and the contraction involving $W$ in \eqref{a:ricci-cancel} is $T_W(S)$.

\subsection{Boundary estimates and classification of tangencies for the endpoint cone}

We use two constants in the estimates for the trace-free Ricci tensor.
\begin{equation}\label{bw:constants}
 \mu=\sqrt{\frac{n-2}{2(n-1)}},\qquad
 \gamma=\frac{n-2}{\sqrt{n(n-1)}}.
\end{equation}
Extending \eqref{a:Vnorm} and \eqref{a:fourth-min} by homogeneity to any trace-free symmetric matrix $H$, we obtain
\begin{equation}\label{bw:projection}
 \N{V_H}^2=\mu^2\left(\N H^4-\frac{\N{(H^2)_0}^2}{\gamma^2}\right),\qquad
 \N{V_H}\le\frac{n\theta_n}{2(n-1)}\N H^2\le\mu\N H^2 .
\end{equation}
On the boundary of $\mathcal C_d$, we have $\lambda=d\N W$. If $W\ne0$,
then $\frac{d}{dt}\N W=(\Phi(W)+\ip W{V_S}/(n-2))/\N W$ along Hamilton's ODE.
For $\theta_n\le d\le L_n^2/\theta_n$, we apply \eqref{bw:projection}
and \eqref{intro:sharp} to \eqref{bw:ode} to obtain
\begin{equation}\label{bw:in}
 \frac{d}{dt}\Big|_{0+}(\lambda-d\N W)
 \ge d(d-\theta_n)\N W^2+
 \frac1n\left(1-\frac{d\theta_n}{L_n^2}\right)\N S^2\ge0 .
\end{equation}
When $W=0$, the right derivative of $\N W$ is $\N{\dot W}=\N{V_S}/(n-2)$, so \eqref{bw:in} still holds.
Thus at each boundary point $R$, $Q(R)$ lies in the tangent cone $T_R\mathcal C_d$.
Indeed, by \eqref{bw:in}, if we move in the direction $Q(R)$ for time $t$ along a straight line, a correction of the form $o(t)I$ suffices to stay in the cone.
When $n$ is odd, $\theta_n<L_n$ by \eqref{intro:gain}.
Taking $S=0$, $W\ne0$, and $\lambda=\theta_n\N W$ shows that
$\mathcal C_{L_n}\subsetneq\mathcal C_{\theta_n}$.

At the original endpoint $d=L_n$, we will use strict positivity of the left-hand side of \eqref{bw:in} to tighten the curvature bound along the flow.
The next lemma states
the endpoint case of Ludewig's rigidity theorem \cite[Theorem~2.5]{Ludewig}
in our notation, together with the converse.

\begin{lem}[Classification of tangencies for the original endpoint cone]\label{bw:endpoint-contact}
Let $n\ge12$ and $R\in\partial\mathcal C_{L_n}$ with $\lambda>0$.
Hamilton's vector field $Q(R)$ is tangent to the boundary if and only if $n=2m$ and $R$ is orthogonally equivalent
to the curvature operator of a product of two $m$-dimensional space forms whose sectional curvatures have positive sum.
\end{lem}
\begin{proof}
Since $\lambda=L_n\N W>0$, we have $W\ne0$. Thus the boundary is smooth at $R$,
and tangency is equivalent to the vanishing of the left-hand side of \eqref{bw:in}.
The first term on the right forces $L_n=\theta_n$, so $n=2m$.
Since we estimated the cubic and mixed terms separately in deriving \eqref{bw:in}, equality must hold in both estimates.
In particular, $\Phi(W)=\theta_n\N W^3$.
If $S=0$, the characterization of maximizers in Theorem~\ref{thm:main} and $\N W=\lambda/\theta_n$
show that $R$ is orthogonally equivalent to $\lambda P_*$.

If $S\ne0$, equality in the mixed term also requires that $V_S$ be a positive multiple of $W$ and that $\N{V_S}=\mu\N S^2$.
By \eqref{bw:projection}, $S^2=\rho^2\id$ for some $\rho>0$. Since $S$ is trace-free, the two eigenvalues $\pm\rho$ each have multiplicity $m$.
Let $P_*$ be the balanced product operator associated with the orthogonal splitting into these two eigenspaces,
and write $s_i$ for the eigenvalues of $S$.
In an orthonormal eigenbasis of $S$, the curvature operator with eigenvalue
$s_i s_j$ on $e_i\wedge e_j$ has sectional curvature $\rho^2$ on planes in
either factor and $-\rho^2$ on mixed planes. Its Ricci contraction is $-\rho^2\id$.
After removing the scalar part in \eqref{intro:decomp}, we are left with
\[
 V_S=(n-2)\rho^2\left(P_*-\frac{I}{n-1}\right).
\]
Since $V_S$ and $W$ point in the same direction and $\N W=\lambda/L_n$, it follows from \eqref{a:model}
that $W=\lambda(P_*-I/(n-1))$.
Adding back the scalar and trace-free Ricci parts shows that $R$ is the curvature operator of a product of two $m$-dimensional space forms with sectional curvatures
\begin{equation}\label{bw:equal}
 \kappa_1=(\lambda+\rho)/(m-1),\qquad \kappa_2=(\lambda-\rho)/(m-1).
\end{equation}
Taking $\rho=0$ includes the case $S=0$. Conversely, suppose that $\kappa_1+\kappa_2>0$ and, without loss of generality, that $\kappa_1\ge\kappa_2$. Set
$\lambda=(m-1)(\kappa_1+\kappa_2)/2>0$ and $\rho=(m-1)(\kappa_1-\kappa_2)/2$.
Reversing the calculation in \eqref{bw:equal} recovers the above $S,W$, so $\lambda=L_n\N W$.
Equality holds in the estimates for both the cubic and mixed terms in \eqref{bw:in}, proving tangency.
\end{proof}

\subsection{Normalization of the boundary cubic}

For interior parameter values, the boundary condition also involves the norm of the trace-free Ricci part.
We first assume $0<\delta<1$ and separate the norms of $W,S$ from their directions.
Since the vector field $Q$ is homogeneous of degree two, at a nonzero boundary point we may set $\lambda=1$ after differentiating. Write
\begin{equation}\label{bw:params}
 \sigma=\frac1{n-2}-\frac1{n-2+\delta},\qquad
 \sigma_*=\frac{1}{nL_n^2},\qquad
 s=\frac{\sigma}{\sigma_*}=\frac{2(n-1)\delta}{n(n-2+\delta)}.
\end{equation}
Since $\delta<1$, we have $0<s<2/n\le1/6$. After division by $n-2+\delta$, the quadratic inequality in \eqref{bw:closed} reads
\begin{equation}\label{bw:F}
 F=\N W^2+\sigma\N S^2-n(\sigma_*-\sigma)\lambda^2\le0 .
\end{equation}
Differentiate \eqref{bw:F} along \eqref{bw:ode} and combine the mixed terms using $2\ip W{V_S}=\ip{T_W(S)}S$.
We now set $\lambda=1$ on $F=0$ and find
\begin{equation}\label{bw:mix}
 \begin{aligned}
 \tfrac12\dot F={}&\Phi(W)+\left(\tfrac1{n-2}+2\sigma\right)\ip W{V_S}
 -\tfrac{2\sigma}{n-2}\tr S^3\\
 &-\N W^2+\big((1-k)\sigma-\sigma_*\big)\N S^2 .
 \end{aligned}
\end{equation}
Set $y=L_n\N W$ and $x=\N S^2/n$, so that the boundary relation becomes $y^2+sx=1-s$.
Choose a unit Weyl curvature operator $U$ and a unit trace-free symmetric matrix $H$ such that $W=\N W U,\ S=\N S H$.
If either norm vanishes, the corresponding unit vector may be chosen arbitrarily.
In this subsection and the next, $c,M,m,r$ denote the following four scalars determined by $U,H$.
\begin{equation}\label{bw:mix-vars}
 c=\Phi(U)/L_n,\quad
 M=\ip U{V_H}/\mu,\quad m=\N{V_H}/\mu,\quad r=-\tr H^3/\gamma .
\end{equation}
For the mixed term we use the projection method of Huisken \cite{Huisken} and Catino \cite{Catino}.
To bound these quantities, we apply Theorem~\ref{thm:main} and \eqref{bw:projection}.
Using $\tr H^3=\ip H{(H^2)_0}$ and the Cauchy--Schwarz inequality, we find
\begin{equation}\label{bw:bounds}
 c\le1,\qquad M^2\le m^2=1-\N{(H^2)_0}^2/\gamma^2\le1-r^2 .
\end{equation}
By \eqref{bw:constants}, $L_n\mu=(n-2)/n$. In terms of \eqref{bw:mix-vars}, equation~\eqref{bw:mix} becomes
\begin{equation}\label{bw:obj}
 \begin{aligned}
 \tfrac12L_n^2\dot F&=Ac+BM+Lr-C,\\
 A=y^3,\qquad B&=b yx,\qquad b=1+(1+k)s,\qquad L=2s\sqrt k\,x^{3/2},\\
 C&=y^2+\big(1-(1-k)s\big)x .
 \end{aligned}
\end{equation}
The following identity determines the critical case of the comparison.
Set $J=1-s+(1+ks)x$, so $A+B=yJ$ and $C=J-2sx$.
Using $y^2=1-s(1+x)$ and $J-1-ksx=x-s$, we expand the difference of squares as
\begin{equation}\label{bw:square}
 C^2-(A+B)^2-L^2=s(1+x)(J-2x)^2 .
\end{equation}
If $x=0$, then $0<y<1$, so $Ac-C\le y^3-y^2<0$.
If $y=0$, then $x=(1-s)/s$ and $J-2x=((1+k)s-1)x\ne0$.
In this case $C>L$ by \eqref{bw:square}, so $Lr-C<0$.
It remains to consider $x,y>0$.

\subsection{Joint maximization and the strict inward-pointing condition}

Fix $x,y$ and maximize $Ac+BM+Lr$ over the two unit spheres. Let $U,H$ be a maximizing pair.
Suppose for a contradiction that the maximum is at least $C$.
We first bound the variables under this assumption. We then use the two critical point equations to rule out equality.

By \eqref{bw:bounds} and $M^2+r^2\le1$, we have $C\le A+\sqrt{B^2+L^2}$.
Squaring both sides and using \eqref{bw:square} to eliminate $C^2$ gives
\begin{equation}\label{bw:deviation}
 s(1+x)(J-2x)^2\le 2A(\sqrt{B^2+L^2}-B)\le AL^2/B .
\end{equation}
Dividing \eqref{bw:deviation} by $s(1+x)x^2$ and taking square roots, we obtain
\begin{equation}\label{bw:localize}
 \left|\frac{1-s}{x}-(1-ks)\right|
 \le 2\sqrt{\frac{ks}{b}}\frac y{\sqrt{1+x}}<\tfrac14 ,
\end{equation}
where $k\le1/11,\ s\le1/6$. By \eqref{bw:localize}, $3/4-(1+k)s<y^2/x<5/4$, and hence
\begin{equation}\label{bw:ratio}
 \beta:=B/A\ge\tfrac45,\qquad
 z:=L^2/B^2\le\frac{4ks^2}{3/4-(1+k)s}<8ks^2\le\frac2{99}<\frac1{40}.
\end{equation}
Since $L>0$, we have $C>A+B$ by \eqref{bw:square}.
Our assumption and $c\le1$ now force $Lr>B(1-M)$, so $r>0$ and $M<1$.
Squaring, using $r^2\le1-M^2$, and canceling $1-M$, we obtain
$M>(1-z)/(1+z)>19/20$.
Let $D$ be the sum of the four largest eigenvalues of $H^2$. By the Cauchy--Schwarz inequality and \eqref{bw:bounds},
\begin{equation}\label{bw:D}
 D\le 2\sqrt{\tr H^4}
 =2\sqrt{1/n+\gamma^2(1-m^2)}\le 2\sqrt{1/12+1-M^2}<9/10 .
\end{equation}

To use \eqref{bw:D} to control the off-diagonal components, we express the pairing of $Q(U)$ with $V_H$ as a contraction involving $H$.
At a joint maximum, $U,H$ need not satisfy the eigenvalue equations of Section~\ref{a:symmetric}.
We can still use the contraction identities derived before imposing those equations.
In an eigenframe of $H$ we use the notation $h_i$, $E_h$, $\Delta$ and $U_{\rm off}$ of Section~\ref{a:symmetric}. We claim that
\begin{equation}\label{bw:contract}
 2\ip{Q(U)}{V_H}\le\N{T_U(H)}^2-\frac4n\ip U{V_H}^2+D\N{U_{\rm off}}^2 .
\end{equation}
Indeed, repeat the calculation leading to \eqref{a:coef} without imposing either eigenvalue equation.
Since $Q(U)$ is a Weyl curvature operator, the contraction that gave $ct$ in Section~\ref{a:symmetric} is now $\sum_{i,j} h_i h_j Q(U)_{ijij}=2\ip{Q(U)}{V_H}$.
The term that previously gave $t^2$ remains $\N{T_U(H)}^2$. Thus
\begin{equation}\label{bw:retained}
 \N{T_U(H)}^2-2\ip{Q(U)}{V_H}
 =\sum_{i<j,\,k<l} C_{ij,kl} U_{ijkl}^2
 \ge E_h-\Delta\N{U_{\rm off}}^2 .
\end{equation}
The last step uses the coefficient estimate in \eqref{a:basecost}, whose derivation relies only on the curvature symmetries
and the first Bianchi identity \eqref{intro:bianchi}. The support of each $\zeta$ contains at most four indices, so $\Delta\le D$.
For the diagonal terms, we apply the Cauchy--Schwarz inequality directly to obtain
\begin{equation}\label{bw:diagonal}
 n E_h\ge\left(\sum_{i<j}U_{ijij}(h_i-h_j)^2\right)^2=4\ip U{V_H}^2 ,
\end{equation}
where we used $\sum_{i<j}(h_i-h_j)^2=n$ and $\mathrm{Ric}(U)=0$.
Substituting \eqref{bw:diagonal} into \eqref{bw:retained} proves \eqref{bw:contract}.

To estimate the two norms on the right of \eqref{bw:contract}, we vary $U,H$ separately on their unit spheres in \eqref{bw:obj}.
By \eqref{a:polar}, the gradient of $\Phi$ is $3Q(U)$.
Since $2\mu M=\ip{T_U(H)}H$ and $T_U$ is self-adjoint, the gradient of $M$ with respect to $H$ is $T_U(H)/\mu$.
At the maximum, the projections of the two gradients onto the orthogonal complements of $U,H$, respectively, vanish. Thus
\begin{equation}\label{bw:stat}
 \begin{aligned}
 3A Q(U)/L_n+(B/\mu)V_H&=(3Ac+BM)U,\\
 T_U(H)&=2\mu MH+\frac{3L\mu}{B\gamma}\big((H^2)_0+\gamma rH\big).
 \end{aligned}
\end{equation}
The second equation also uses the fact that $T_U(H)$ is trace-free and that the gradient of $\tr H^3$ on the trace-free subspace is $3(H^2)_0$.
By \eqref{bw:bounds}, $e=1-m^2-r^2\ge0$ and $m\ge M>0$.
The squared norm of the component of $(H^2)_0$ in $H^\perp$ is
$\N{(H^2)_0}^2-(\tr H^3)^2=\gamma^2 e$.
The squared distance from $U$ to the line $\mathbb R V_H$ is $1-M^2/m^2$.
Since $V_H$ is diagonal, the two squared norms satisfy
\begin{equation}\label{bw:orthogonal}
 \N{T_U(H)}^2=4\mu^2M^2+9\mu^2ze,\qquad
 \N{U_{\rm off}}^2\le1-M^2/m^2 .
\end{equation}
Pair the first equation in \eqref{bw:stat} with $V_H$, use \eqref{bw:contract} to estimate the mixed contraction,
and substitute \eqref{bw:orthogonal}. Since $2\mu(1-1/n)=L_n$ by \eqref{bw:constants}, we find
\begin{equation}\label{bw:loss}
 \begin{aligned}
 cM&=\frac{\ip{Q(U)}{V_H}}{L_n\mu}+\frac{\beta}3(m^2-M^2)\\
 &\le M^2+\frac{9(1+k)}4ze+
 \left(\frac{D}{2L_n\mu m^2}+\frac\beta3\right)(m^2-M^2) .
 \end{aligned}
\end{equation}

To apply \eqref{bw:square}, we seek a single bound for the weighted average of $c$ and $M$.
Set $\zeta=\sqrt{1-r^2}$. Since $M>0$, we have
$\zeta-M=e/(\zeta+m)+(m^2-M^2)/(m+M)$.
We divide \eqref{bw:loss} by $M$ and compare the resulting upper bound for $c-M$ with $(1+\beta)(\zeta-M)$ term by term.
For the coefficient of $e$, \eqref{bw:ratio} gives
\begin{equation}\label{bw:loss-e}
 \frac{9(1+k)z}{4M}<\frac{1+\beta}{2}\le\frac{1+\beta}{\zeta+m}.
\end{equation}
For the coefficient of $m^2-M^2$, we use $L_n\mu\ge5/6,\ 1\ge m\ge M>19/20$ and \eqref{bw:D} to estimate
\begin{equation}\label{bw:loss-d}
 \begin{aligned}
 \frac{m+M}{M}\left(\frac D{2L_n\mu m^2}+\frac\beta3\right)
 &\le \frac D{L_n\mu M^2}+\frac{1+1/M}{3}\beta\\
  &<\frac65+\frac7{10}\beta<1+\beta .
 \end{aligned}
\end{equation}
The last step requires only $\beta>2/3$, which follows from \eqref{bw:ratio}.
It follows from \eqref{bw:loss}, \eqref{bw:loss-e}, and \eqref{bw:loss-d} that
$c-M\le(1+\beta)(\zeta-M)$, with equality only if $e=0$ and $m=M$.
Multiplying by $A$ and rearranging, we get $Ac+BM\le(A+B)\zeta$. Since $\zeta^2+r^2=1$, we have
\begin{equation}\label{bw:last}
 C\le Ac+BM+Lr\le(A+B)\zeta+Lr
 \le\sqrt{(A+B)^2+L^2}\le C .
\end{equation}

Equality holds throughout \eqref{bw:last}. We show that $\delta$ must then equal the difference between the multiplicities of the two eigenvalues of $H$.
Indeed, equality requires $e=0$, $m=M$ and, by \eqref{bw:square}, $J=2x$.
Moreover, $\zeta=m=M$, so equality in the Cauchy--Schwarz inequality implies $r/m=L/(A+B)>0$.
Since $e=0$, the matrix $H$ satisfies $H^2+\gamma rH-\id/n=0$.
Thus $H$ has exactly two distinct eigenvalues, one positive and one negative.
Let $p',q'$ be their respective multiplicities. By the trace and norm conditions, the eigenvalues are $\sqrt{q'/(np')}$ and $-\sqrt{p'/(nq')}$, respectively. Hence
\begin{equation}\label{bw:mult}
 r=\frac{p'-q'}{\gamma\sqrt{np'q'}} .
\end{equation}
On the other hand, since $J=2x$, we have $y^2=(1-(1+k)s)x,\ A+B=2xy$.
Substituting these identities into $r/m=L/(A+B)$, using $m^2=1-r^2$, and eliminating $s$ by \eqref{bw:params}, we obtain
\begin{equation}\label{bw:mult-param}
 r^2=\frac{ks^2}{(1-s)(1-ks)}
 =\frac{4(n-1)\delta^2}{(n-2)^2(n^2-\delta^2)} .
\end{equation}
Squaring \eqref{bw:mult} and using $4p'q'=n^2-(p'-q')^2$ to eliminate $p'q'$,
we recover the last expression in \eqref{bw:mult-param} with $\delta$ replaced by $p'-q'$.
Since $r>0$, we have $p'>q'$. The function $\delta\mapsto\delta^2/(n^2-\delta^2)$ is strictly increasing on $[0,n)$,
so $\delta=p'-q'$. This contradicts $0<\delta<1$. Thus for every parameter in this interval, $\dot F<0$ at each nonzero boundary point.

\subsection{Zero extension and invariance over the full parameter range}

\begin{proof}[Invariance of the original cones and sufficiency of $\mathrm{(iii)}$ in Theorem~\ref{bw:cone-thm}]
The boundary estimates above establish the tangent cone condition for the endpoint cone and for the closed cones with $0<\delta<1$.
By Nagumo's tangency criterion in the form of
\cite[Lemma~4.1]{Hamilton}, a closed convex set $\mathcal C$ is invariant
under $\dot R=Q(R)$ if and only if
\begin{equation}\label{bw:tangent}
 Q(R)\in T_R\mathcal C\qquad(R\in\partial\mathcal C).
\end{equation}
At the origin we have $Q(0)=0$. Applying \eqref{bw:tangent} to \eqref{bw:in} and to the tangency estimates
for interior parameter values proves the invariance of the corresponding closed cones.
Equation~\eqref{bw:ode} preserves positive scalar curvature.

We treat the remaining values of $\delta$ by increasing the dimension.
For $0\le\delta\le n$, set $j=\lfloor\delta\rfloor$ and $N=n+j$.
Let $E_jR$ denote the extension of $R$ by zero to $\mathbb R^N$. Thus every component involving a new index vanishes.
By the component formula for $Q$, $Q_N(E_jR)=E_jQ_n(R)$.
Moreover, $\mathrm{Ric}(E_jR)=\mathrm{Ric}(R)\oplus0$, and the norm of the curvature operator and the scalar curvature are unchanged.
Since $N-2+(\delta-j)=n-2+\delta$, we have the following equivalence,
with the cone on the left taken in dimension $n$ and the one on the right
in dimension $N$.
\begin{equation}\label{bw:shift}
 R\in\overline{\Omega(\delta/4)}
 \quad\Longleftrightarrow\quad
 E_jR\in\overline{\Omega((\delta-j)/4)} .
\end{equation}
Since $0\le\delta-j<1$ and Theorem~\ref{thm:main} holds in every dimension $N\ge12$,
the preceding arguments establish invariance of the cone on the right.
Extend a solution of Hamilton's ODE by zero at each time. By \eqref{bw:shift}, the original solution stays in the cone on the left if it starts there.
This includes the ray of constant curvature operators at $\delta=n$.

We now pass from invariance under Hamilton's ODE to preservation under the Ricci flow.
Each of the closed convex cones considered here is $O(n)$-invariant and hence invariant under parallel transport.
The reaction term in the curvature evolution equation is $2Q$, and the constant factor merely rescales time in the ODE.
Hamilton's tensor maximum principle \cite[Theorem~4.3]{Hamilton} therefore implies that the Ricci flow on a closed manifold
preserves the curvature conditions above. See also Ludewig \cite{Ludewig}.
The equation $\partial_t\mathrm{scal}=\Delta_g\mathrm{scal}+2\N{\mathrm{Ric}}^2$
shows that positive scalar curvature is preserved along the flow.
This proves the assertion for the original family of cones and the implications $\mathrm{(iii)}\Rightarrow\mathrm{(i)}\Rightarrow\mathrm{(ii)}$.
\end{proof}

Zero extension also reduces the tangency problem for interior parameter values to Lemma~\ref{bw:endpoint-contact}.
We thus recover Ludewig's description of the cylindrical tangencies \cite[Theorem~2.5]{Ludewig}.
\begin{cor}[Tangency for interior parameter values]\label{bw:cylinder}
Let $n\ge12$ and $0<4a<n$. At every nonzero boundary point of $\overline{\Omega(a)}$,
Hamilton's vector field $Q$ points strictly inward except at the curvature operators of round cylinders $S^l\times\mathbb R^{n-l}$
with $4a=2l-n$ and their images under positive rescaling and orthogonal transformations.
\end{cor}
\begin{proof}
The derivation of \eqref{bw:shift} shows that the defining quadratic form
$(n-2+\delta)\N R^2-\N{\mathrm{Ric}(R)}^2$ and its derivative along Hamilton's ODE agree on the two sides.
If $\delta-j>0$, strictness follows immediately from the result on the open interval.
If $\delta=j\ge1$, zero extension maps the boundary point to the boundary of the endpoint cone in dimension $N$.
Writing $\lambda_N=\mathrm{scal}(R)/N$ and $\widetilde W=W(E_jR)$, we factor the defining quadratic form as
\begin{equation}\label{bw:factor}
 -\frac{N-2}{L_N^2}\big(\lambda_N+L_N\N{\widetilde W}\big)
 \big(\lambda_N-L_N\N{\widetilde W}\big) .
\end{equation}
Since $\lambda_N>0$, the first parenthesis in \eqref{bw:factor} is positive.
Thus tangency is equivalent to the vanishing of the derivative of the second parenthesis.
By Lemma~\ref{bw:endpoint-contact} and \eqref{bw:equal}, we then have $N=2l$, and the Ricci eigenvalues of the extended operator
are $\lambda_N\pm\rho$, each of multiplicity $l$.
The new directions lie in the kernel of the Ricci tensor, so $\rho=\lambda_N$ and the positively curved factor is orthogonal to the added subspace.
Restricting to the original space recovers the stated cylinder, with $\delta=N-n=2l-n$.
Conversely, the zero extension of the cylinder is precisely the product in \eqref{bw:equal} with one flat factor, so tangency holds.
\end{proof}
Together with \eqref{bw:equal} and the ray of constant curvature operators at $\delta=n$,
this accounts for all the cases in Ludewig \cite[Theorem~2.5]{Ludewig}.

\subsection{Necessity of the coefficient range and counterexamples on the sphere}\label{bw:necessity}

Throughout this subsection, let $n\ge4$ and $d>0$. For the cone $\mathcal C_d$ in \eqref{intro:Cd},
we use the positively homogeneous defining function $F$ with the sign chosen so that $\mathcal C_d=\{F\ge0\}$.
\begin{equation}\label{bw:defect}
 F(A)=\mathrm{scal}(A)/n-d\N{W(A)},\qquad F_g=F(R_g).
\end{equation}
Even when the vector $Q(A)$ points strictly out of the cone, we still need to realize this boundary value on a closed manifold
and control the diffusion term. Inspired by Professor Xiaodong Cao's
conformal constructions on even-dimensional spheres and the complex
projective plane, we first prescribe the curvature at a point using the
classical quadratic term in the normal-coordinate expansion.
We then make a quartic conformal correction so that near the point $F_g$
is comparable to the fourth power of the distance from it.

\begin{lem}[Realizing a curvature operator on the boundary of the cone by a metric on the sphere]\label{bw:sphere-realization}
Let $A\in\mathcal R_n$ satisfy $F(A)=0$ and $W(A)\ne0$.
For every sufficiently small $\varepsilon>0$, there exist a smooth metric $g$ on $S^n$ and a point $o$ such that
\begin{equation}\label{bw:sphere-jet}
 R_g(o)=\varepsilon A,\qquad \nabla R_g(o)=0,\qquad
 F_g>0\ \text{on }S^n\setminus\{o\},\qquad \Delta_g F_g(o)=0 .
\end{equation}
In the first identity we identify $T_oS^n$ isometrically with $\mathbb R^n$.
If in addition $\mathrm D F(A)[Q(A)]<0$, we can choose another smooth metric for which $F$ is strictly positive everywhere
at time zero but becomes strictly negative at $o$ at some positive time under the Ricci flow.
\end{lem}

\begin{proof}
We use the convention $\Delta=\tr\nabla^2$. For $u>0$ and
$\widehat g=u^{4/(n-2)}g$, the conformal transformation law for the
Weyl tensor gives $\N{W_{\widehat g}}=u^{-4/(n-2)}\N{W_g}$, as in
Cao \cite{Cao2011}. Together with the transformation law for
scalar curvature, this shows that
\begin{equation}\label{bw:conf-defect}
 F_{\widehat g}=u^{-(n+2)/(n-2)}\big(uF_g-\alpha_n\Delta_g u\big),\qquad
 \alpha_n=\frac{4(n-1)}{n(n-2)} .
\end{equation}

Write points of the unit round sphere $(S^n,\sigma)\subset\mathbb R^n\times\mathbb R$ as $(x,z)$.
Set $o=(0,1)$ and $\rho=1-z$. Let
\begin{equation}\label{bw:sphere-background}
 v=1+\frac{n-2}{4}\rho+\frac{n(n-2)}{32}\rho^2,\qquad
 \bar g=v^{4/(n-2)}\sigma .
\end{equation}
Since $\Delta_\sigma\rho=n(1-\rho)$ and $|\nabla^\sigma\rho|^2=\rho(2-\rho)$,
we have $\Delta_\sigma(\rho^2)=2(n+2)\rho-2(n+1)\rho^2$.
The coefficients in \eqref{bw:sphere-background} were chosen so that the constant and linear terms cancel. Indeed,
\begin{equation}\label{bw:sphere-operator}
 \left(-\Delta_\sigma+\frac{n(n-2)}4\right)v
 =\frac{n(n-2)(n+2)(n+4)}{128}\rho^2 .
\end{equation}
Since $F_\sigma=n-1$, equation~\eqref{bw:conf-defect} shows that $F_{\bar g}$ is strictly positive away from $o$.
Use $x$ as coordinates near the north pole and write $r=|x|$. Since $\rho=r^2/(1+z)$,
we have $c r^4\le F_{\bar g}\le C r^4$ for some $C\ge c>0$.
Moreover, $W_{\bar g}\equiv0$, so $\mathrm{scal}_{\bar g}(o)=0$.
By $O(n)$ symmetry about the polar axis, all planes at $o$ have the same sectional curvature. Thus $R_{\bar g}(o)=0$.

Using the first $n$ coordinate functions, define a symmetric tensor and a metric on the entire sphere by
\begin{equation}\label{bw:prescribe}
 h=-\frac13\sum_{i,j,k,l=1}^n A_{ikjl}x^kx^l\,dx^i\otimes dx^j,\qquad
 g_\varepsilon=\bar g+\varepsilon h .
\end{equation}
By compactness, $g_\varepsilon$ is positive definite for sufficiently small $\varepsilon>0$.
The metrics $\bar g$ and $g_\varepsilon$ are both invariant under the reflection $(x,z)\mapsto(-x,z)$. In the coordinates $x$, their matrices are the identity at $o$ and their first derivatives vanish there.
Take any orthonormal pair $X,Y$ and set $K=A(X,Y,X,Y)$. On the plane $x=sX+tY$,
the components in \eqref{bw:prescribe} are $h_{ss}=-Kt^2/3$, $h_{tt}=-Ks^2/3$, and $h_{st}=Kst/3$.
The change in sectional curvature of this plane at $o$ is therefore
\[
 \varepsilon\left(\partial_s\partial_t h_{st}
 -\tfrac12\partial_t^2 h_{ss}-\tfrac12\partial_s^2 h_{tt}\right)(0)
 =\varepsilon K .
\]
By polarization, $R_{g_\varepsilon}(o)=\varepsilon A$.

We next eliminate the quadratic term of $F_{g_\varepsilon}$ at $o$.
In a fixed local frame near $o$, the components of $W_{g_\varepsilon}$
depend smoothly on $(x,\varepsilon)$ and vanish at $\varepsilon=0$ since
$W_{\bar g}\equiv0$. Thus the quotient
$\widetilde W_\varepsilon=W_{g_\varepsilon}/\varepsilon$ extends smoothly
to $\varepsilon=0$, with $\widetilde W_0(o)=W(A)\ne0$. On a fixed small
neighborhood of $o$, the function
$\N{W_{g_\varepsilon}}=\varepsilon\N{\widetilde W_\varepsilon}$ is therefore
smooth in $x$ and in $\varepsilon\ge0$ up to zero from the right.
On a smaller closed coordinate ball the mixed derivatives of
$F_{g_\varepsilon}$ of order one in $\varepsilon$ and up to four in $x$
are therefore uniformly bounded. Integration in $\varepsilon$ gives
$\N{F_{g_\varepsilon}-F_{\bar g}}_{C^4}=O(\varepsilon)$.
The difference vanishes at $o$ because $F(\varepsilon A)=0$, and the
reflection symmetry makes its linear and cubic Taylor terms vanish.
Diagonalizing the quadratic term by an orthogonal change of coordinates,
we obtain
\begin{equation}\label{bw:sphere-expansion}
 F_{g_\varepsilon}=F_{\bar g}+\sum_{i=1}^n b_i y_i^2+O(\varepsilon r^4),
 \qquad y=Px,\quad P\in O(n),\quad b_i=O(\varepsilon).
\end{equation}
The remainder estimate is uniform in $\varepsilon$, and $P$ need not depend smoothly on $\varepsilon$.
In view of $\Delta_{\mathbb R^n}y_i^4=12y_i^2$, we set on the entire sphere
\begin{equation}\label{bw:sphere-quartic}
 u=1+\frac1{12\alpha_n}\sum_{i=1}^n b_i y_i^4,\qquad
 g=u^{4/(n-2)}g_\varepsilon .
\end{equation}
Orthogonality of $P$ bounds the $C^2$ norms of the $y_i$ uniformly on the sphere.
Since $b_i=O(\varepsilon)$, we have $u\to1$ in $C^2$. In particular, $u>0$ for sufficiently small $\varepsilon$.
Near $o$, we have $g_\varepsilon^{ij}-\delta^{ij}=O(r^2)$ and the Christoffel symbols are $O(r)$, so
\[
 (\Delta_{g_\varepsilon}-\Delta_{\mathbb R^n})u
 =O(r^2)O(\varepsilon r^2)+O(r)O(\varepsilon r^3)=O(\varepsilon r^4).
\]
Since $u-1=O(\varepsilon r^4)$, equations~\eqref{bw:sphere-expansion} and \eqref{bw:sphere-quartic} give
\begin{equation}\label{bw:sphere-cancel}
 u F_{g_\varepsilon}-\alpha_n\Delta_{g_\varepsilon}u
 = F_{\bar g}+O(\varepsilon r^4).
\end{equation}
Indeed, $\alpha_n\Delta_{\mathbb R^n}u=\sum_i b_i y_i^2$ cancels the
quadratic term in \eqref{bw:sphere-expansion}, and the product
$(u-1)F_{g_\varepsilon}$ is $O(\varepsilon r^4)$.
By the quartic lower bound and \eqref{bw:conf-defect}, $F_g$ is strictly positive throughout this neighborhood except at $o$ and is $O(r^4)$ as $r$ tends to zero.
On the complement, $F_{\bar g}$ has a positive lower bound and $g$ converges to $\bar g$ in $C^2$, so $F_g>0$ there as well by continuity.
Since $u-1$ vanishes to fourth order, $R_g(o)=\varepsilon A$.
The reflection acts on $T_oS^n$ as $-\id$, so it changes the sign of the covariant five-tensor $\nabla R_g(o)$. By invariance, this tensor vanishes.
Moreover, $F_g$ is smooth near $o$ and is $O(r^4)$, so $\Delta_g F_g(o)=0$. This proves \eqref{bw:sphere-jet}.

Let $g(t)$ be the Ricci flow starting at $g$, with $\partial_tg=-2\mathrm{Ric}$.
In an orthonormal frame satisfying $\partial_t e_i=\mathrm{Ric}^{\sharp}e_i$,
we have $(\partial_t-\Delta)R=2Q(R)$, as in \cite{Hamilton82,Hamilton}.
Here $\Delta R$ is the connection Laplacian applied to $R$. Since $W_g(o)\ne0$, $F$ is smooth near $R_g(o)$.
It is invariant under parallel transport. Differentiating in parallel frames along geodesics through $o$ and using the chain rule and \eqref{bw:sphere-jet} at $o$, we obtain
\[
 0=\Delta_g F_g=\mathrm D F(R_g)[\Delta_g R_g]
   +\sum_i\mathrm D^2 F(R_g)[\nabla_iR_g,\nabla_iR_g]
   =\mathrm D F(R_g)[\Delta_g R_g].
\]
Thus the differential of $F$ annihilates the diffusion term. Since $F$ is positively homogeneous of degree one and $Q$ is homogeneous of degree two, we have
\begin{equation}\label{bw:sphere-derivative}
 \left.\partial_t F_{g(t)}(o)\right|_{t=0}
 =2\,\mathrm D F(\varepsilon A)[Q(\varepsilon A)]
 =2\varepsilon^2\,\mathrm D F(A)[Q(A)] .
\end{equation}
If this derivative is negative, fix a sufficiently small $t_*>0$ strictly
inside the existence interval of $g(t)$ such that $F_{g(t_*)}(o)<0$.
Then set $g_\eta=(1-\eta\rho)^{4/(n-2)}g$ for $0<\eta<1/2$. By \eqref{bw:conf-defect},
\[
 (1-\eta\rho)^{(n+2)/(n-2)}F_{g_\eta}
 =(1-\eta\rho)F_g+\alpha_n\eta\Delta_g\rho .
\]
Since $\Delta_g\rho(o)=n$, the right-hand side is strictly positive in a fixed neighborhood of $o$.
On the complement, $F_g$ has a positive lower bound. For sufficiently
small $\eta$, it follows that $F_{g_\eta}>0$ everywhere.
As $\eta\downarrow0$, the metrics $g_\eta$ converge smoothly to $g$,
hence also in the little H\"older space $h^{4,\alpha}$ for any fixed
$0<\alpha<1$. Apply the continuous dependence theorem of Bahuaud,
Guenther, and Isenberg \cite[Theorem~A]{BGI} with $k=2$ on a slightly
longer compact time interval contained in the existence interval of $g(t)$.
For all sufficiently small $\eta$, the perturbed flows exist on $[0,t_*]$
and converge there to $g(t)$ uniformly in the spatial $C^2$ norm.
In particular, their curvature at $o$ at time $t_*$ still satisfies $F<0$.
\end{proof}

\begin{proof}[Necessity of $\mathrm{(iii)}$ in Theorem~\ref{bw:cone-thm}]
If $\mathrm{(iii)}$ fails, we will find an operator on $\partial\mathcal C_d$ satisfying the strict outward condition
of Lemma~\ref{bw:sphere-realization}. The orthogonal decomposition and Hamilton's ODE in the form \eqref{bw:ode} hold for every $n\ge4$.
Choose a unit Weyl curvature operator $U$ and any trace-free symmetric matrix $S$.
Let $A$ be the curvature operator on the boundary of $\mathcal C_d$ determined by $\lambda=d$, $W=U$, and trace-free Ricci tensor $S$.
By \eqref{bw:ode} and \eqref{bw:defect},
\begin{equation}\label{bw:normal-reaction}
 \mathrm D F(A)[Q(A)]=d\big(d-\Phi(U)\big)+\frac{\N S^2}{n}
                    -\frac d{n-2}\ip U{V_S}.
\end{equation}
Taking $S=0$ makes the vector $Q(A)$ point strictly outward whenever $\Phi(U)>d$.

For the restriction at the other endpoint, take $U=U_*$ and, with respect to the splitting of the balanced product, set
$S=s\id_p\oplus t\id_q$ with $ps+qt=0$.
Write $s_i$ for the eigenvalues of $S$. Summing the sectional curvatures in \eqref{intro:unit} separately over each factor
and using $\sum_{i<j}s_i s_j=-\N S^2/2$, we obtain
\[
 \ip{U_*}{V_S}
 =\theta_n\left(\frac{ps^2+qt^2}{2}+\frac{\N S^2}{2(n-1)}\right)
 =\frac{n\theta_n}{2(n-1)}\N S^2 .
\]
Using \eqref{a:model} and substituting into \eqref{bw:normal-reaction}, we find
\begin{equation}\label{bw:outward}
 \mathrm D F(A)[Q(A)]
 =d(d-\theta_n)+\frac1n\left(1-\frac{d\theta_n}{L_n^2}\right)\N S^2 .
\end{equation}
If $d>L_n^2/\theta_n$, take $(s,t)=b(q,-p)$. The expression above is strictly negative for sufficiently large $b$.
In both cases $\N{W(A)}=1$, so Lemma~\ref{bw:sphere-realization} applies directly.
Thus both invariance under Hamilton's ODE and preservation under Ricci flow on closed manifolds require
\begin{equation}\label{bw:needed}
 \Phi(U)\le d\le D_n\quad (U\in\W_n,\ \N U=1),\qquad D_n=\frac{L_n^2}{\theta_n}.
\end{equation}

For $n\ge12$, the choice $U=U_*$ forces $d\ge\theta_n$. This and \eqref{bw:needed} establish $\mathrm{(iii)}$.
For $4\le n\le11$, the four-dimensional model $U_0$ preceding \eqref{intro:cutoff} satisfies $\Phi(U_0)=\sqrt{3/2}$.
It suffices to show that $D_n^2<3/2$. Since
$D_n^2-L_n^2=L_n^2(L_n^2/\theta_n^2-1)$, the first difference below
follows from \eqref{intro:threshold}. For the second we use \eqref{intro:cutoff}.
\begin{equation}\label{bw:low-dim}
 \begin{aligned}
 n^2(n-3)(D_n^2-L_n^2)&=
 \begin{cases}
  0,& n\text{ even},\\
  4L_n^2,& n\text{ odd},
 \end{cases}\\
 n^2(n-3)\left(\tfrac32-L_n^2\right)
 &=12+\tfrac12 n(n-4)(11-n).
 \end{aligned}
\end{equation}
The first scaled difference is at most $4L_n^2<8$, whereas the second is at least $12$. Thus $D_n^2<3/2=\Phi(U_0)^2$.
Consequently, \eqref{bw:needed} has no solution in dimensions four through eleven.
Explicitly, for $d<\sqrt{3/2}$ we take $U=U_0$ and $S=0$, and in the remaining cases we use \eqref{bw:outward}.
By Lemma~\ref{bw:sphere-realization}, we can realize all these counterexamples on the sphere with the strict inequality at time zero.
This completes the proof.
\end{proof}

\section{Ricci flow pinching and rigidity of the second-best Einstein metric}\label{sec:flow-proof}

We now prove Theorem~\ref{bw:ein-thm}. Theorem~\ref{bw:cone-thm} gives
invariance of $\mathcal C_{\theta_n}$ under the Ricci flow. Under the
additional hypotheses of Proposition~\ref{flow:round}, we show that a flow
starting in the interior of this cone enters a region where the convergence
theorem applies. A positive Einstein metric is stationary under the
volume-normalized Ricci flow and satisfies both hypotheses. This rules out
positive angles strictly below that of the balanced product.
We first prove a moving parameter lemma on the space of normalized curvature operators and then verify its hypotheses
using the classification of boundary tangencies in Section~\ref{sec:cones}.
For an Einstein metric at the critical angle, the strong maximum principle implies that contact at a single point forces the curvature to be parallel.

\subsection{The normalized vector field and the moving parameter lemma}

On a closed connected manifold $M$, consider the volume-normalized Ricci flow
\[
 \partial_t g=-2\mathrm{Ric}+2\rho(t)g,\qquad
 \lambda=\mathrm{scal}/n>0,\qquad \rho(t)=\frac{\int_M\lambda\,dV_g}{\mathrm{Vol}_g M}.
\]
To separate radial changes in the cone from pinching, we take the affine slice
$\Sigma=\{X\in\mathcal R_n:\mathrm{scal}(X)=n\}$.
As before, write $S=\mathrm{Ric}-\lambda g$ and let $W$ denote the Weyl part. We normalize $R,W,S$ by $\lambda$ and set
\begin{equation}\label{flow:slice}
 X=R/\lambda,\qquad U=W/\lambda,\qquad H=S/\lambda,\qquad
 \mathrm{Ric}(X)=\id+H .
\end{equation}
On $\Sigma$, set $z(X)=\N U^2$ and $\Psi_d(X)=d^2z(X)-1$ for every $d>0$.
Then $X\in\mathcal C_d$ if and only if $\Psi_d(X)\le0$.
Choose an evolving orthonormal frame satisfying $\partial_t e_i=(\mathrm{Ric}^{\sharp}-\rho\,\id)e_i$
and use the convention $\Delta=\tr_g\nabla^2$. Hamilton's curvature evolution equation
\cite{Hamilton82,Hamilton} and \eqref{bw:ode} give
\begin{equation}\label{flow:evolution}
 (\partial_t-\Delta)R=2Q(R)-2\rho R,\qquad
 (\partial_t-\Delta)\lambda=\tfrac2n\N{\mathrm{Ric}}^2-2\rho\lambda .
\end{equation}
Substitute $R=\lambda X$ into \eqref{flow:evolution} and expand $\Delta(\lambda X)$.
The two terms involving $\rho$ cancel, and the cross term becomes a first-order drift. Thus
\begin{equation}\label{flow:normalized}
 \mathcal D X=2\lambda P(X),\quad
 \mathcal D=\partial_t-\Delta-2\nabla_{\nabla\log\lambda},\quad
 P(X)=Q(X)-\frac{\N{\mathrm{Ric}(X)}^2}{n}X .
\end{equation}
Since $\mathrm{scal}(Q(X))=\N{\mathrm{Ric}(X)}^2$, the vector $P(X)$ is tangent to $\Sigma$.
If $B$ is a differentiable homogeneous defining function for a cone, Euler's identity gives $\mathrm D B(X)[X]=0$ wherever $B(X)=0$, and hence
$\mathrm D B(X)[P(X)]=\mathrm D B(X)[Q(X)]$.
Thus the tangency estimates for $Q$ in Section~\ref{sec:cones} also apply to $P$ in \eqref{flow:normalized}.

Chow and Lu \cite[Theorems~3 and~4]{ChowLu} proved a maximum principle for time-dependent convex sets
both with and without an avoidance set. For the case without an avoidance set, see also
B\"ohm and Wilking \cite[Theorem~1.1]{BW2007}.
The next lemma shows how fast the parameter can vary and when it reaches its target value in finite time.
We need only a compact set containing all possible contact points.

\begin{lem}[Moving parameter]\label{flow:moving}
Suppose that on $[t_0,T)$ the flow satisfies
\begin{equation}\label{flow:time}
 \lambda_{\min}(t):=\min_M\lambda(\cdot,t)>0,\qquad
 \int_{t_0}^{T}\lambda_{\min}(t)\,dt=\infty .
\end{equation}
Let $\{F_s\}_{s_0\le s\le s_1}$ be a family of $O(n)$-invariant convex functions on $\Sigma$,
of class $C^1$ in $s$ and $C^2$ in $X$, with the indicated derivatives jointly continuous and $\partial_sF_s\ge0$.
Suppose there is a compact set $K\subset[s_0,s_1]\times\Sigma$ containing all pairs $(s,X(x,t))$
with $F_s(X(x,t))=0$, and suppose that throughout $K$ we have
\begin{equation}\label{flow:strict}
 \mathrm D F_s(X)[P(X)]<0 .
\end{equation}
If $F_{s_0}(X)<0$ everywhere at time $t_0$, then $F_{s_1}(X)<0$ everywhere at some finite time $t_1<T$.
\end{lem}
\begin{proof}
By \eqref{flow:strict} and compactness, we can choose $\eta>0$ independent of the contact point so that
$2\mathrm D F_s(X)[P(X)]+\eta\,\partial_s F_s(X)<0$ throughout $K$.
Set $s(t)=s_0+\eta\int_{t_0}^t\lambda_{\min}(\xi)\,d\xi$.
Since $M$ is compact, $\lambda_{\min}$ is continuous, so $s$ is of class $C^1$.
By \eqref{flow:time}, there is a finite time $t_1<T$ such that $s(t_1)=s_1$.

On $[t_0,t_1]$, consider $f(x,t)=F_{s(t)}(X(x,t))$.
Orthogonal invariance makes $f$ independent of the choice of frame. By \eqref{flow:normalized} and convexity,
\begin{equation}\label{flow:chain}
 \begin{aligned}
 \mathcal D f
 &=2\lambda\,\mathrm D F_s(X)[P(X)]+s'(t)\partial_s F_s(X)
   -\sum_i\mathrm D^2 F_s(X)[\nabla_i X,\nabla_i X]\\
 &\le 2\lambda\,\mathrm D F_s(X)[P(X)]+s'(t)\partial_s F_s(X).
 \end{aligned}
\end{equation}
Suppose that $f$ first reaches zero. At the point of contact, $\nabla f=0$, $\Delta f\le0$, and the left time derivative is nonnegative,
so $\mathcal D f\ge0$. On the other hand, $s'(t)=\eta\lambda_{\min}\le\eta\lambda$ and $\partial_s F_s\ge0$,
so the right-hand side of \eqref{flow:chain} is strictly negative, a contradiction.
Since we used only the left time derivative, this argument also rules out first contact at $t_1$.
\end{proof}

\subsection{From the enlarged cone to a round metric}

Two obstacles may arise as the parameter varies. In odd dimensions the initial curvature may lie outside the original endpoint cone.
Once the curvature enters the original family of cones, Hamilton's vector
field may be tangent to the boundary at certain round cylinders.
The next proposition addresses these two issues using the enlarged cone
and a uniform Ricci pinching condition along the flow, respectively.

\begin{prop}[Convergence to a round metric under uniform Ricci pinching along the flow]\label{flow:round}
Let $n\ge12$ and suppose the normalized Ricci flow on $[0,T)$ satisfies \eqref{flow:time} with $t_0=0$.
Assume that there is a constant $\varepsilon>0$ such that
\begin{equation}\label{flow:ricci}
 \mathrm{Ric}(g(t))\ge\varepsilon\lambda g(t)\qquad(0\le t<T).
\end{equation}
If $\lambda>\theta_n\N W$ everywhere initially, then there is a time $t_1<T$ at which the curvature of $g(t_1)$ lies everywhere
in the interior of $\Omega(n/4-1/n)$ and hence in the interior of $\Omega((n-2)/4)$.
In this case $T=\infty$, and the normalized Ricci flow converges to a metric of constant positive sectional curvature.
\end{prop}

Conditions \eqref{flow:time} and \eqref{flow:ricci} are hypotheses along the flow.
Initial curvature in the interior of $\Omega(0)$ alone does not guarantee convergence to a round metric.
For example, the standard product metric on $S^{n-1}\times S^1$ satisfies
$\N R^2/\N{\mathrm{Ric}}^2=1/(2(n-2))<1/(n-2)$, so its initial curvature lies strictly inside $\Omega(0)$.
However, the Ricci curvature vanishes in the circle direction, violating \eqref{flow:ricci},
and the flow preserves the product structure, so the mixed sectional curvatures remain zero.

\begin{proof}
Before varying the parameter in the original family of cones,
we show that there exists $t_*<T$ such that $\lambda>L_n\N W$ everywhere at time $t_*$.
In even dimensions $\theta_n=L_n$, so we can take $t_*=0$.
Now suppose that $n$ is odd. By \eqref{intro:odd-angle} and \eqref{intro:gain}, the balanced product lies outside $\Omega(0)$.
Indeed, matching the right-hand side of \eqref{intro:aperture} with the squared tangent of the balanced product angle
would require $\delta=4a=-2/(n^2-2n-1)<0$. Zero extension cannot produce a negative parameter either.
By \eqref{bw:shift}, a nonnegative parameter $\delta'$ in the higher dimension corresponds to $\delta'+j$ in the original dimension.
We therefore first vary the parameter in the enlarged family of cones of Theorem~\ref{bw:cone-thm}.

By compactness, choose $\theta_n<d_0<L_n$ so that $d_0\max_M\N{U(\cdot,0)}<1$.
We now restrict $d$ to $[d_0,L_n]$ to apply Lemma~\ref{flow:moving}.
The function $\Psi_d$ is convex on $\Sigma$, and its derivatives satisfy
\begin{equation}\label{flow:psi}
 \partial_d\Psi_d(X)=2d z(X)\ge0,\qquad
 \mathrm D\Psi_d(X)=d^2\mathrm D z(X)\qquad(d>0).
\end{equation}
By \eqref{flow:ricci} and $\tr\mathrm{Ric}(X)=n$,
the eigenvalues of $\mathrm{Ric}(X)$ all lie in $[\varepsilon,n-(n-1)\varepsilon]$.
Thus $H$ is bounded. Since $\N U=1/d$ on the boundary, the pairs $(d,X)$ on the boundary
that satisfy this bound on $\mathrm{Ric}(X)$ over the given parameter interval form a closed and bounded set, which is compact.

On $\Sigma$, the function $\Psi_d$ is the restriction of the homogeneous function $d^2\N W^2-\lambda^2$.
At a contact point, $\lambda(X)=d\N U=1$. Factoring the difference of squares, we see that the differential
of this function is $-2$ times that of $\lambda-d\N W$. By \eqref{bw:in},
\begin{equation}\label{flow:odd-in}
 \mathrm D\Psi_d(X)[P(X)]
 \le -2\left(\frac{d-\theta_n}{d}+
       \frac{1-d\theta_n/L_n^2}{n}\N H^2\right)<0 .
\end{equation}
Since $d>\theta_n$ and $d\theta_n\le L_n\theta_n<L_n^2$, Lemma~\ref{flow:moving} applies.
In fact, \eqref{flow:odd-in} allows the explicit choice
\begin{equation}\label{flow:speed}
 d(t)=\theta_n+(d_0-\theta_n)
       \exp\left(\int_0^t\lambda_{\min}(\xi)\,d\xi\right)
\end{equation}
until $d(t)$ reaches $L_n$. The required time integral of $\lambda_{\min}$ is
$\log((L_n-\theta_n)/(d_0-\theta_n))$, which is attained before $T$ by \eqref{flow:time}.
At a contact point, $\partial_d\Psi_d=2/d$. Substituting $d'=(d-\theta_n)\lambda_{\min}$ into \eqref{flow:chain}
bounds the right-hand side from above by
\[
 -\frac{4\lambda(d-\theta_n)}d+\frac{2\lambda_{\min}(d-\theta_n)}d
 \le-\frac{2\lambda(d-\theta_n)}d<0 .
\]
Thus no first contact can occur along \eqref{flow:speed}. Let $t_*$ be the time when $d(t)$ reaches $L_n$.
At this time the strict inequality for the moving parameter reads $\lambda>L_n\N W$.

In both even and odd dimensions, the curvature now lies in the interior of the original endpoint cone.
We next vary the parameter within the original family, using \eqref{flow:ricci} to rule out tangency at cylinders.
On the slice $\Sigma$, the condition \eqref{bw:closed} for the original family becomes
\begin{equation}\label{flow:original}
 \begin{aligned}
 G_\delta(X)&=(n-2+\delta)\N X^2-\N{\mathrm{Ric}(X)}^2\\
 &=(n-2+\delta)\N U^2+\frac{\delta}{n-2}\N H^2
   -\frac{n(n-\delta)}{2(n-1)}\le0 .
 \end{aligned}
\end{equation}
Set $\delta_1=n-4/n$, so $n-2<\delta_1<n$ and $\delta_1/4=n/4-1/n$.
At time $t_*$ we have $G_0<0$ everywhere. By compactness we may choose $0<\delta_0<\delta_1$
so that $G_{\delta_0}<0$ still holds everywhere.
For $\delta\in[\delta_0,\delta_1]$, the function $G_\delta$ is convex and $\partial_\delta G_\delta=\N X^2>0$.
Both coefficients of the squared norms in the second line of \eqref{flow:original} have uniform positive lower bounds.
This proves compactness of the set
\[
 \{(\delta,X)\in[\delta_0,\delta_1]\times\Sigma:
       G_\delta(X)=0,\ \mathrm{Ric}(X)\ge\varepsilon\id\}.
\]
The Ricci pinching condition \eqref{flow:ricci} excludes the cylinders in Corollary~\ref{bw:cylinder}, so $\mathrm D G_\delta(X)[P(X)]<0$ on this compact set.
Since $\int_0^{t_*}\lambda_{\min}\,dt<\infty$, condition \eqref{flow:time} still holds with initial time $t_*$.
By Lemma~\ref{flow:moving}, at some time $t_1<T$ we have $G_{\delta_1}<0$ everywhere.
By monotonicity, $G_{n-2}<0$ at this time as well.

By \eqref{flow:original}, the inequality $G_{\delta_1}<0$ at time $t_1$ is precisely the interior condition
for $n\ge11$ in the author's earlier work \cite[Theorem~1.2]{Xu}.
That theorem uses the pinching family method of B\"ohm and Wilking \cite{BW2008}.
Thus the normalized Ricci flow starting at $g(t_1)$ exists for all future time and converges to a metric of constant sectional curvature.
By uniqueness of the normalized Ricci flow on closed manifolds \cite{Hamilton82}, the flow restarted at time $t_1$ agrees with the original solution on $[t_1,T)$.
If $T<\infty$, smooth continuation would imply that $\lambda_{\min}$ is bounded on $[0,T]$, contradicting \eqref{flow:time}.
Since the scalar curvature is positive along the flow, the limiting curvature is nonnegative.
At any fixed time, the Ricci curvature has a positive lower bound by compactness and \eqref{flow:ricci}.
By the Bonnet--Myers theorem, $M$ has finite fundamental group. Since $M$ is closed, it cannot admit a flat metric. The limiting curvature is therefore positive.
\end{proof}

\subsection{Angles below and at the critical value}

\begin{proof}[Proof of Theorem~\ref{bw:ein-thm}]
Let $(M^n,g)$ be closed and connected with $n\ge12$, $\mathrm{Ric}=\lambda g$, and $\lambda>0$.
Since the volume-normalized flow is stationary, $g(t)\equiv g$,
both \eqref{flow:time} and \eqref{flow:ricci} hold with $T=\infty$ and $\varepsilon=1$.

If $\mathcal A(g)<\mathcal A(g_{\rm prod})$, then \eqref{intro:angle} and \eqref{intro:theta} give
$\lambda>\theta_n\N W$. By Proposition~\ref{flow:round}, the flow converges to a metric of constant positive sectional curvature.
Since the flow is stationary, $g$ itself has constant positive sectional curvature, and hence $W\equiv0$.
Since $W\not\equiv0$ for metrics in $\mathcal E_n$, this proves \eqref{bw:angle}.

Now suppose that $\mathcal A(g)=\mathcal A(g_{\rm prod})$. The strict initial condition in Proposition~\ref{flow:round} no longer holds.
Following Ludewig \cite[Theorem~2.3]{Ludewig}, we use the maximum principle to prove that the curvature is parallel.
The classification of boundary tangencies and the enlarged cone in odd dimensions determine the range in which the normalized vector field $P$ points strictly inward.
Here $H=0$ by the Einstein condition, and equality of the angles implies
that $z$ attains its maximum $\theta_n^{-2}$ on $M$. We claim that
\begin{equation}\label{flow:z}
 \mathrm D z(X)[P(X)]\le0,\qquad
 \mathrm D z(X)[P(X)]<0\quad\text{if }0<z<\theta_n^{-2}.
\end{equation}
If $0<z<L_n^{-2}$, then $G_0<0<G_n$ by \eqref{flow:original}.
Since $G_\delta$ is strictly increasing in $\delta$, there is a unique $\delta\in(0,n)$ for which $G_\delta(X)=0$.
At $H=0$ we have $\mathrm D G_\delta=(n-2+\delta)\mathrm D z$.
Moreover, $\mathrm{Ric}(X)=\id$ excludes tangency at cylinders, so the strict inequality follows from Corollary~\ref{bw:cylinder}.

If $L_n^{-2}\le z<\theta_n^{-2}$, then $n$ is odd.
Take $d=z(X)^{-1/2}\in(\theta_n,L_n]$, so that $\Psi_d(X)=0$.
With this $d$ held fixed, \eqref{flow:psi} gives
$\mathrm D\Psi_d(X)=d^2\mathrm D z(X)$. The derivation of \eqref{flow:odd-in}
applies to every $\theta_n<d\le L_n$, so the inequality is again strict.
At $z=0$ we have $\mathrm D z=0$. At $z=\theta_n^{-2}$ we apply
\eqref{bw:in} with $d=\theta_n$ to obtain the non-strict inequality.
This proves \eqref{flow:z}.

Since the flow is stationary and $\lambda$ is constant, we can project \eqref{flow:normalized} onto the Weyl subspace and apply \eqref{flow:z} to obtain
\begin{equation}\label{flow:rigidity}
 -\Delta z=-2\N{\nabla U}^2+2\lambda\,\mathrm D z(X)[P(X)]
 \le -2\N{\nabla U}^2 .
\end{equation}
Thus $z$ is subharmonic. By compactness, connectedness, and the strong maximum principle, $z\equiv\theta_n^{-2}$.
Substituting into \eqref{flow:rigidity}, we see that both nonpositive terms on the right must vanish,
so $\nabla U=0$ and $\mathrm D z(X)[P(X)]=0$.
Thus $\nabla R=0$, and $\mathrm D\Psi_{\theta_n}(X)[P(X)]=0$ by
\eqref{flow:psi}. Hence $P(X)$ is tangent to $\partial\mathcal C_{\theta_n}$
at $X$. Since $\mathrm{Ric}(X)=\id$, \eqref{flow:normalized} gives
$Q(X)=P(X)+X$. The radial vector $X$ is tangent to the same boundary,
so $Q(X)$ is tangent there as well.

Since the curvature is parallel, it suffices to identify the curvature model at a single point of tangency.
In even dimensions $\theta_n=L_n$, so tangency occurs on the part of the boundary of the original endpoint cone where the scalar curvature is positive.
By Lemma~\ref{bw:endpoint-contact}, $X$ is the curvature operator of a
product of two $m$-dimensional space forms, where $m=n/2$.
Since $\mathrm{Ric}(X)=\id$, both factors have sectional curvature
$1/(m-1)$. Returning to $R=\lambda X$, we obtain sectional curvature
$\lambda/(m-1)$ on each factor.

In odd dimensions $\theta_n<L_n$, and tangency occurs on the boundary of the enlarged cone, so Lemma~\ref{bw:endpoint-contact} does not apply directly.
Since $H=0$, equation~\eqref{bw:ode} shows that the Weyl part of $P(X)$ is $Q(U)-U$.
Setting $V=U/\N U$ and using cubic homogeneity, we obtain
\begin{equation}\label{flow:contact-orbit}
 0=\mathrm D z(X)[P(X)]=2\big(\Phi(U)-z\big)
   =2\theta_n^{-3}\big(\Phi(V)-\theta_n\big).
\end{equation}
Thus $\Phi(V)=\theta_n$, so $V\in O(n)\cdot U_*$ by Theorem~\ref{thm:main}.
Since $\N U=1/\theta_n$, we can choose an orthonormal frame in which
$U=U_*/\theta_n$.
In either case, \eqref{intro:unit} gives $X=P_*$ in a suitable frame at the
chosen point. Hence
\begin{equation}\label{bw:match}
 R=\frac{\lambda}{n-1} I+\frac{\lambda}{\theta_n}U_*=\lambda P_* .
\end{equation}
By \eqref{bw:match}, the curvature model agrees with that of the balanced
product. For the local rigidity of this model, see Tricerri and Vanhecke
\cite[Corollary~3.9]{TV}. Both the universal cover and the balanced product
are complete, simply connected, and locally symmetric. By the Cartan--Ambrose--Hicks theorem, a linear
isometry between their tangent spaces at a pair of points that preserves
the curvature tensors extends to a global isometry.
The two sphere factors have sectional curvatures $\lambda/(p-1)$ and $\lambda/(q-1)$, respectively.

Conversely, by \eqref{intro:theta}, the balanced product and all its closed isometric quotients attain the critical angle. Thus
\begin{equation}\label{bw:min-angle}
 \tan\alpha_n^*=\min_{(M,g)\in\mathcal E_n}\tan\mathcal A(g)
  =\sqrt{\frac{2(n-1)}n}\,\frac1{\theta_n}
  =\sqrt{\frac{pq(n-2)}{n(p-1)(q-1)}}\, .
\end{equation}
Uniqueness holds up to passage to the universal cover and overall rescaling.
\end{proof}

\begin{remark}[The enlarged cone in odd dimensions and the sharp estimate for the cubic form]
In even dimensions the proof uses only the original family of cones and the classification of tangencies in Section~\ref{sec:cones}.
In odd dimensions we also need the bound on Hamilton's vector field along the boundary of the enlarged cone and the equality cases in Theorem~\ref{thm:main}.
Conversely, we can deduce the sharp estimate for the cubic form from invariance of the enlarged endpoint cone.
For any unit $V\in\W_n$, take $X=I/(n-1)+V/\theta_n$.
Then $X\in\partial\mathcal C_{\theta_n}$. By invariance under Hamilton's ODE and the derivative calculation in \eqref{flow:contact-orbit},
\[
 0\ge\mathrm D\Psi_{\theta_n}(X)[P(X)]
 =\theta_n^2\,\mathrm D z(X)[P(X)]=\frac2{\theta_n}\big(\Phi(V)-\theta_n\big).
\]
Thus invariance of the enlarged endpoint cone under Hamilton's ODE alone implies the sharp estimate for the cubic form,
whereas in odd dimensions the original family leaves the angular gap in \eqref{intro:odd-angle}.

For a positive Einstein metric, \eqref{bw:ode} and \eqref{intro:sharp}
also give a direct check of \eqref{flow:z} when $z\le\theta_n^{-2}$.
Indeed, the Weyl part of $P(X)$ is $Q(U)-U$, so
\[
 \mathrm D z(X)[P(X)]=2\big(\Phi(U)-z\big)
 \le 2z\big(\theta_n\sqrt z-1\big).
\]
If $\max_M z<\theta_n^{-2}$, the strong maximum principle applied to
\eqref{flow:rigidity} shows that $z$ is constant. The strict inequality
for $0<z<\theta_n^{-2}$ then forces $z\equiv0$.
\end{remark}

\begin{remark}[Integral proof]\label{rem:ein-integral}
For rigidity results characterizing constant curvature on closed positive Einstein manifolds
in terms of the $L^{n/2}$ norm of the Weyl curvature, see the work of Singer \cite{Singer} and of Itoh and Satoh \cite{ItohSatoh}.
Following the reduction in Poljsak \cite{Poljsak} and the rigidity arguments of
Ludewig \cite[Theorems~2.3 and~2.4]{Ludewig}, we can derive
Theorem~\ref{bw:ein-thm} directly from Theorem~\ref{thm:main} and
strengthen \eqref{bw:angle} to an integral inequality.
Let $n\ge12$ and $(M,g)\in\mathcal E_n$, and set $u=\N W$.
Since $g$ has positive scalar curvature, the Yamabe constant
$Y(M,[g])$ of its conformal class is positive.
Under our norm convention, the full tensor norm and cubic contraction in
Branca, Catino, Dameno, and Mastrolia \cite[Theorem~1.1]{BCDM} are $2u$ and $4\Phi(W)$, respectively.
That theorem and \eqref{intro:sharp} give
\begin{equation}\label{bw:conformal}
 Y(M,[g])\le n\left(\int_M\frac{|\Phi(W)|^{n/2}}{u^n}\,dV_g\right)^{2/n}
 \le n\theta_n\N W_{L^{n/2}} ,
\end{equation}
where the integrand is set equal to zero wherever $u=0$.
Since $n\ge12$ and $W\not\equiv0$, Aubin's theorem \cite{Aubin1976} ensures that
$[g]$ contains a Yamabe minimizer. By Obata's rigidity theorem \cite{Obata},
$Y(M,[g])=n\lambda(\mathrm{Vol}_g M)^{2/n}$, so
\begin{equation}\label{bw:integral}
 \frac1{\theta_n}
 \le\frac1\lambda\left(\frac{\int_M u^{n/2}\,dV_g}{\mathrm{Vol}_g M}\right)^{2/n}
 \le\frac{\max_M u}{\lambda}.
\end{equation}
If either the middle term or the right-hand side of \eqref{bw:integral} equals $1/\theta_n$, equality holds in both inequalities in \eqref{bw:conformal}.
By the equality case of \cite[Theorem~1.1]{BCDM}, $\nabla W=0$ and thus $u\equiv\lambda/\theta_n$.
The Einstein curvature equation $\nabla^*\nabla W+2\lambda W=2Q(W)$
follows by taking the Weyl part of Hamilton's curvature evolution equation
\cite{Hamilton82} (see also \cite{Ludewig}). As the Weyl tensor is parallel, we conclude that
$\Phi(W/u)=\lambda/u=\theta_n$.
By the characterization of maximizers in Theorem~\ref{thm:main}, we recover \eqref{bw:match} and can identify the universal cover as above.
Conversely, the balanced product and its closed isometric quotients attain equality in both inequalities in \eqref{bw:integral}.
\end{remark}
\providecommand{\MRhref}[2]{#2}
\renewcommand{\MRhref}[2]{\href{https://mathscinet.ams.org/mathscinet/article?mr=#1}{#2}}
\renewcommand{\bibliofont}{\small}
\let\amsbibliography\thebibliography
\renewcommand{\thebibliography}[1]{%
  \amsbibliography{#1}%
  \setlength{\itemsep}{2pt plus 1pt minus 1pt}%
  \rightskip=0pt plus 1.25em\relax
  \interlinepenalty=10000
  \urlstyle{same}}
\bibliographystyle{amsplain}
\bibliography{Weyl-Cubic-and-Boehm-Wilking}

\end{document}